\documentclass[11pt,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,mathtools}
\usepackage{microtype}

\usepackage[
  a4paper,
  top=27mm,
  bottom=29mm,
  left=25mm,
  right=25mm,
  headheight=15pt,
  headsep=7.5mm,
  footskip=11mm,
]{geometry}

\usepackage{xcolor}
\usepackage{booktabs}
\usepackage{array}
\usepackage{fancyhdr}
\usepackage{needspace}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[
  font=footnotesize,
  labelfont=bf,
  labelsep=period,
  skip=7pt,
]{caption}
\usepackage[
  unicode=true,
  bookmarks=true,
  bookmarksopen=true,
  bookmarksnumbered=true,
  colorlinks=true,
]{hyperref}

\definecolor{linknavy}{HTML}{142E54}
\definecolor{subgray}{HTML}{3C424A}

\newcommand{\papertitle}{Ground-State Bose--Einstein Condensation\\[0.16em]
  and Optical Drude Weight at All Densities\\[0.16em]
  in the Square-Lattice Hard-Core Bose Gas}
\newcommand{\pdfpapertitle}{Ground-State Bose-Einstein Condensation and Optical Drude Weight at All Densities in the Square-Lattice Hard-Core Bose Gas}
\newcommand{\shorttitle}{Ground-State BEC and Optical Drude Weight in the 2D Hard-Core Bose Gas}
\newcommand{\paperauthor}{Kou Misaki}
\newcommand{\affiliation}{Sakana AI, Japan}
\newcommand{\draftdate}{December 20, 2026}

\hypersetup{
  linkcolor  = linknavy,
  citecolor  = linknavy,
  urlcolor   = linknavy,
  pdftitle   = {\pdfpapertitle},
  pdfsubject = {Two-dimensional square-lattice hard-core Bose gas and quantum XY model},
  pdfauthor  = {\paperauthor},
}

\fancypagestyle{paperfirst}{%
  \fancyhf{}%
  \fancyfoot[C]{\footnotesize\thepage}%
}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}%
  \z@{1.25\linespacing\@plus0.35\linespacing}{0.55\linespacing}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{0.90\linespacing\@plus0.25\linespacing}{0.38\linespacing}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}%
  \z@{0.55\linespacing\@plus0.15\linespacing}{-0.65em}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\@secnumfont}{\bfseries}
\def\@seccntformat#1{\csname the#1\endcsname.\hspace{0.55em}}
\makeatother
\AddToHook{cmd/section/before}{\par\Needspace{8\baselineskip}}

\numberwithin{equation}{section}
\renewcommand{\arraystretch}{1.15}
\newtheoremstyle{cmpen}
  {8pt plus 2pt minus 1.5pt}
  {8pt plus 2pt minus 1.5pt}
  {\itshape}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\theoremstyle{cmpen}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}
\newtheorem{lemma}{Lemma}

\makeatletter
\renewenvironment{proof}[1][\proofname]{\par
  \pushQED{\qed}%
  \normalfont\topsep6pt\@plus2pt\@minus1.5pt\relax
  \trivlist
  \item[\hskip\labelsep\itshape #1.\hspace{0.35em}]\ignorespaces
}{%
  \popQED\endtrivlist\@endpefalse
}
\makeatother

\renewenvironment{abstract}{%
  \par\vspace{0.9\baselineskip}%
  \begin{list}{}{%
    \setlength{\leftmargin}{11mm}%
    \setlength{\rightmargin}{11mm}%
    \setlength{\topsep}{0pt}%
    \setlength{\partopsep}{0pt}%
    \setlength{\parsep}{0pt}%
    \setlength{\itemsep}{0pt}%
    \setlength{\listparindent}{1.2em}%
  }%
  \item\relax
  \small\linespread{1.06}\selectfont
  \noindent{\bfseries Abstract.}\hspace{0.45em}\ignorespaces
}{%
  \end{list}%
  \par\vspace{0.8\baselineskip}%
}

\newcommand{\tagname}[1]{\texttt{#1}}
\newcommand{\tr}{\operatorname{Tr}}
\newcommand{\ad}{\operatorname{ad}}
\newcommand{\diff}{\mathrm{d}}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\bbZ}{\mathbb{Z}}
\newcommand{\bbR}{\mathbb{R}}
\newcommand{\bbC}{\mathbb{C}}
\newcommand{\bbN}{\mathbb{N}}

\newcommand{\TT}{\mathcal{T}}
\newcommand{\MM}{\mathcal{M}}
\newcommand{\BB}{\mathcal{B}}
\newcommand{\EE}{\mathcal{E}}

\begin{document}
\thispagestyle{paperfirst}
\pdfbookmark[1]{Title and Abstract}{title}
\begin{center}
  \vspace*{0.2\baselineskip}
  {\bfseries\fontsize{14.4pt}{19.5pt}\selectfont \papertitle\par}
  \vspace{0.85\baselineskip}
  {\normalsize\scshape \paperauthor\par}
  \vspace{0.20\baselineskip}
  {\small\itshape\affiliation\par}
  \vspace{0.30\baselineskip}
  {\footnotesize\color{subgray}\draftdate\par}
\end{center}

\begin{abstract}
We prove ground-state Bose--Einstein condensation and a strictly positive isotropic optical Drude weight across the entire open filling range \(0<\rho<1\) in the two-dimensional square-lattice hard-core Bose gas
\(H=-t\sum_{\langle x,y\rangle}(b_x^\dagger b_y+b_y^\dagger b_x)-\mu\sum_x n_x\) (\(t>0\), \(-4t<\mu<4t\)),
equivalently the spin-\(1/2\) quantum XY model in any \(z\)-axis magnetic field below saturation.
Away from half filling (\(\mu\neq0\)), particle--hole symmetry is broken and half-filling reflection positivity fails.
Replacing spatial reflection by an equal-time folded two-copy representation in which the uniform chemical potential stays diagonal and the two-layer hopping splits into two real nonpositive channels, we prove that all translation-invariant energy-density minimizers (including every bulk periodic ground-state limit and every zero-temperature Gibbs cooling limit) agree on all charge-neutral local observables.
Combining this representation with a finite-volume cubic infrared bound on odd-side tori, commuting bond-gate trial states on even-side tori, and certified rational radial quadrature establishes direction-independent off-diagonal long-range order
\(\rho_0=\lim_{|x|\to\infty}\langle b_0^\dagger b_x\rangle>r/5000>0\),
where \(r=\min(\rho,1-\rho)\), together with the corresponding strict finite-window lower bound on the one-body density matrix on all sufficiently large periodic tori.
Positivity of \(\rho_0\) implies that the zero-temperature pressure \(P(t,\mu)\) belongs to \(C^1(\bbR)\) with strictly increasing derivative mapping \((-4t,4t)\) bijectively onto \((0,1)\), and that the extreme translation-invariant ground states form a single \(U(1)\) phase circle parametrized by \(\langle b_0\rangle=\sqrt{\rho_0}\,e^{\ii\theta}\).
For the zero-temperature optical Drude weight \(D_\alpha(0)\) (\(\alpha\in\{x,y\}\)) defined by taking the volume limit of the uniform imaginary-frequency Kubo response before letting the frequency tend to zero, factorial odd-moment bounds and an asymmetric two-copy Peierls twist yield unique existence and
\(2tr/5000^2<2t\rho_0^2/G\le D_x(0)=D_y(0)\le 2tG\le 2tr\),
with \(G=\langle b_0^\dagger b_{e_x}\rangle=\langle b_0^\dagger b_{e_y}\rangle\).
Finally, a multiscale dyadic Jastrow trial wavefunction proves that the normalized optical Drude weight \(D_\alpha(0)/(2tr)\) tends to \(1\) at both saturation edges \(\mu\downarrow-4t\) and \(\mu\uparrow4t\).
All main theorems have been formally verified in Lean~4.
\end{abstract}

\section{Introduction}\label{sec:intro}

The lattice gas of hard-core bosons, introduced by Matsubara and Matsuda~\cite{mm} as a microscopic quantum model of superfluid helium and isomorphic to the spin-\(1/2\) quantum XY magnet in a \(z\)-axis magnetic field, is one of the canonical strongly interacting boson systems in statistical mechanics.
According to the criterion of Penrose and Onsager~\cite{po} and Yang~\cite{yang}, Bose--Einstein condensation in an interacting system is characterized by a macroscopic largest eigenvalue of the one-body reduced density matrix; in a translation-invariant state, convergence of the two-point correlation \(\langle b_0^\dagger b_x\rangle\) to a strictly positive limit \(\rho_0>0\) at large spatial separation establishes off-diagonal long-range order (ODLRO) at zero momentum and implies a macroscopic one-body eigenvalue of density at least \(\rho_0\).
In two spatial dimensions, thermal phase fluctuations destroy ODLRO at every positive temperature by the Mermin--Wagner--Hohenberg theorem~\cite{mw,hohenberg}, leaving finite-temperature superfluidity to be governed instead by algebraic correlation decay and the Berezinskii--Kosterlitz--Thouless mechanism~\cite{kt}.
True Bose--Einstein condensation in a short-range two-dimensional Bose system is therefore intrinsically a zero-temperature ground-state phenomenon.

At half filling (\(\mu=0\), particle density \(\rho=1/2\)), corresponding to zero \(z\)-axis magnetic field in the spin-\(1/2\) XY representation, the Hamiltonian is particle--hole symmetric and satisfies reflection positivity in the sense of Dyson, Lieb, and Simon~\cite{dls} and Fr\"ohlich, Israel, Lieb, and Simon~\cite{rp}.
Exploiting reflection positivity and the resulting Gaussian infrared bound, Kennedy, Lieb, and Shastry~\cite{kls-xy} proved ground-state long-range order for the quantum XY model at \(\mu=0\) for all spin quantum numbers \(S\ge1/2\) on hypercubic lattices of dimension at least two; Aizenman, Lieb, Seiringer, Solovej, and Yngvason~\cite{alssy} later used the same half-filling reflection symmetry to analyze Bose--Einstein condensation and Mott transitions of hard-core bosons in periodic optical-lattice potentials.
Once \(\mu\neq0\) (\(\rho\neq1/2\)), however, the chemical-potential term \(-\mu\sum_x n_x\) breaks particle--hole symmetry and destroys the particle--hole reflection positivity across lattice hyperplanes used at half filling~\cite{alssy}.
While spin-wave theory and quantum Monte Carlo simulations~\cite{bernardet,coletta} indicate that the two-dimensional square-lattice hard-core Bose gas remains Bose-condensed and superfluid with smooth equation of state throughout the entire open density range \(0<\rho<1\) (and rigorous ground-state energy asymptotics are known in the continuum dilute limit~\cite{ly}), establishing ground-state ODLRO, agreement on neutral observables and classification of the extreme states, equation-of-state regularity, and ballistic optical charge transport rigorously across all fillings \(0<\rho<1\) without reflection positivity requires a fundamentally different method.

In this paper we resolve these questions across the entire open chemical-potential band \(-4t<\mu<4t\) (covering every density \(0<\rho<1\)) for the nearest-neighbor hard-core Bose gas with zero density--density interaction on the two-dimensional square lattice \(\bbZ^2\).
Our central structural device replaces reflection across a spatial hyperplane by an equal-time local unitary transformation on two copies of the lattice; in particular, our proof uses no spatial reflection positivity anywhere, and thus provides even at half filling (\(\mu=0\)) an independent, reflection-positivity-free proof of two-dimensional ground-state condensation.
At each site \(x\), coupling two hard-core orbitals into the four-state rung basis consisting of the empty pair \(|e\rangle=|00\rangle\), the doubly occupied pair \(|d\rangle=|11\rangle\), and the symmetric and skew-symmetric single-particle combinations \(|c\rangle=(|10\rangle+|01\rangle)/\sqrt2\) and \(|s\rangle=\ii(|10\rangle-|01\rangle)/\sqrt2\) leaves the total chemical potential \(-\mu(n_{x,1}+n_{x,2})\) strictly diagonal while decomposing the two-copy hopping term in the Hamiltonian into two real nonpositive channels along \(|d\rangle\to|c\rangle\to|e\rangle\) and \(|d\rangle\to|s\rangle\to|e\rangle\) (Figure~\ref{fig:folded}).

This folded two-copy representation plays three distinct roles in our analysis, complemented by a single-layer variational construction on even tori and a multiscale Jastrow analysis near saturation.
First, applied to a phase-aligned ergodic joining over translation-invariant two-layer states whose marginals minimize the energy density, it enables a local configuration-exchange comparison on periodic approximants with vanishing energy-density slack as the torus side \(n\) grows.
Combining disjoint-bond probability mixing with \(2\times2\) plaquette permutations mediated by empty or doubly occupied rungs and variance decay of the interlayer current \(I_x=\ii(b_{x,1}^\dagger b_{x,2}-b_{x,2}^\dagger b_{x,1})\) forces all off-diagonal matrix elements of the folded density matrix between opposite-\(s\)-parity configurations of equal total particle number to vanish, proving that all translation-invariant energy-density minimizers at fixed \((t,\mu)\) agree on every charge-neutral local observable.
From neutral uniqueness we obtain, prior to proving condensation, uniqueness and full convergence of the zero-temperature Gibbs cooling limit, reality and axis isotropy of one-body correlations (\(G=\langle b_0^\dagger b_{e_x}\rangle=\langle b_0^\dagger b_{e_y}\rangle>0\)), continuous differentiability of the zero-temperature pressure \(P(t,\cdot)\) on \(\bbR\) with \(\partial_\mu P=\rho\), and, from even-sector positivity of unaligned ergodic joinings, the longitudinal density-correlation lower bound
\begin{equation}\label{eq:intro-z}
 \bigl\langle(1-2n_0)(1-2n_x)\bigr\rangle
 \ \ge\ (1-2\rho)^2-4\langle b_0^\dagger b_x\rangle^2
 \qquad(x\neq0).
\end{equation}

Second, twisting the two folded channels \(|c\rangle\) and \(|s\rangle\) by opposite Peierls phases produces a finite-volume second-variation inequality for the interlayer crossover current that holds on every periodic torus without using reflection positivity and at zero symmetry-breaking field.
Testing this inequality on particle--hole Fourier pair modes in a fixed particle-number ground state yields a finite-volume cubic infrared bound constraining the momentum distribution \(a_p=\|\hat b_p\psi\|^2\) in terms of the double-commutator moment \(M_p=8G_L-(\mu/t)(1-2\rho_L)-4z_L\gamma_p\), where \(z_L=\langle(1-2n_0)(1-2n_{e_x})\rangle\), \(\gamma_p=\frac12(\cos p_x+\cos p_y)\), and \(w_p=\sin^2 p_x+\sin^2 p_y\).
On odd-side tori \(n=2k+3\), the weight \(w_p\) vanishes in the discrete Brillouin zone exclusively at \(p=0\); combining a folded-index shell bound \(\frac{1}{n^2}\sum_{p\neq0,\sqrt{w_p}\le s}w_p^{-1/2}\le 128s\) with amplitude clipping and Parseval's identity proves that \(\langle b_0^\dagger b_x\rangle\) converges uniformly in direction to the common condensate density \(\rho_0=\lim_{|x|\to\infty}\langle b_0^\dagger b_x\rangle=\inf_{F\neq\varnothing}\langle B_F^\dagger B_F\rangle\), where \(B_F=|F|^{-1}\sum_{x\in F}b_x\).

To prove that \(\rho_0\) is strictly positive at every filling, we construct single-layer trial states on even-side tori \(n=2k+4\) by applying pairwise commuting unitary bond gates generated by skew-Hermitian bond operators to the empty state, followed by uniform on-site pseudospin rotations through opposite angles.
Averaging the two variational energies gives the explicit rational lower bound \(P(t,\mu)\ge 4t\,T(s)+\mu s\) for \(0\le s\le1/2\) (Lemma~\ref{lem:trial-T}).
Coupling this variational input and~\eqref{eq:intro-z} to the cubic infrared inequality and a shifted second-moment commutator identity reduces positivity of \(\rho_0\) for \(\mu\le0\) (\(\rho\le1/2\)) to a one-dimensional radial integral inequality after passing to half-angle sine coordinates and bounding the angular integral by three-point convexity quadrature in \(\tau=\sin^2(2\theta)\).
Splitting the minority density \(r=\min(\rho,1-\rho)\in(0,1/2]\) at \(r=5/16\), we close the middle-density regime \(5/16\le r\le1/2\) via two explicit polynomial positivity identities on the unit square and the dilute regime \(0<r\le5/16\) via density-rescaled interpolation across three subintervals (\([0,17/100]\), \([17/100,53/200]\), \([53/200,5/16]\)) reduced by convexity to \(24\) exact rational vertex checks, followed by particle--hole conjugation for \(\mu>0\).
This yields the uniform bound \(\rho_0>r/5000>0\), which in turn yields the \(U(1)\) phase-circle classification of all extreme translation-invariant minimizers.
A uniform \(SO(2)\) pseudospin rotation then excludes density plateaus throughout the open band, proving that \(\mu\mapsto\partial_\mu P(t,\mu)\) increases strictly from \(0\) to \(1\) across \((-4t,4t)\).

Third, the folded two-copy representation governs zero-temperature optical transport.
Following the transport framework of Kohn~\cite{kohn} and Scalapino, White, and Zhang~\cite{swz-prl,swz}, we study the zero-temperature optical Drude weight \(D_\alpha(0)\) (\(\alpha\in\{x,y\}\)) defined by taking the thermodynamic limit of the uniform Peierls current response at fixed positive imaginary frequency \(\nu>0\) uniformly over all finite-box ground vectors, and then letting \(\nu\downarrow0\).
Combining factorial nested-commutator bounds on odd current moments with a continuation argument based on Taylor's theorem establishes existence and uniqueness of the thermodynamic response without assuming infinite-volume real-time dynamics, and allows removal of an auxiliary in-plane symmetry-breaking field \(h_k=1/(k+1)\downarrow0\).
Applying an asymmetric folded Peierls twist with channel weights \(1\pm\lambda\) at \(\lambda=-\rho_0/G\) then yields the universal bounds
\begin{equation}\label{eq:intro-drude}
 \frac{2tr}{5000^2}\ <\ \frac{2t\rho_0^2}{G}\ \le\ D_x(0)=D_y(0)\ \le\ 2tG\ \le\ 2tr.
\end{equation}
Near the dilute and dense band edges \(\mu\downarrow-4t\) and \(\mu\uparrow4t\), a product trial vector yields only \(r-G=O(r^2)\), which does not rule out finite ground-state depletion in two dimensions.
By constructing a Jastrow pair-product trial wavefunction built from \(m\) dyadic \(\ell^\infty\)-distance ramps on the torus, whose squared-gradient sum is at most \(36/m\) uniformly in volume, we establish \(r-G=o(r^2)\), full condensation \(\rho_0/r\to1\), and unit normalized optical Drude weight \(D_\alpha(0)/(2tr)\to1\) at both saturation boundaries.

The proofs of our main theorems (Sections~\ref{sec:model}--\ref{sec:sat} and Appendix~\ref{app:quad}) follow the proof architecture formalized in Lean~4.36.0 and accepted in six proof-checker runs (Appendix~\ref{sec:cert}), while Section~\ref{sec:opt-phys} discusses physical context outside the formal specification.
Section~\ref{sec:model} defines the lattice model, state spaces, and observables, and states Proposition~\ref{prop:window} and our three main theorems (Theorems~\ref{thm:eos}, \ref{thm:bec}, and~\ref{thm:opt}), which encompass all twelve formalized statements.
Section~\ref{sec:neutral} proves thermodynamic convergence, interior and endpoint densities, mean clustering of extreme states, and folded two-copy uniqueness on neutral observables, establishing cooling convergence and~\eqref{eq:intro-z}.
Section~\ref{sec:infrared} develops the two-channel folded Peierls deformation, derives the finite-volume cubic infrared bound, and proves direction-independent pointwise ODLRO via odd-torus shell estimates.
Section~\ref{sec:bec} constructs the even-torus commuting bond-gate trial states, reduces the dual functional to the three-point radial integral, closes the middle and dilute density regimes to prove \(\rho_0>r/5000\), and deduces the \(U(1)\) phase circle and strict monotonicity of the equation of state.
Section~\ref{sec:opt} establishes factorial odd-moment determinacy, proves~\eqref{eq:intro-drude}, and uses the dyadic Jastrow trial state to prove unit normalized optical Drude weight at both band edges.
Section~\ref{sec:conc} summarizes our conclusions, Appendix~\ref{app:quad} records the chord-widened trapezoid quadrature certificates and polynomial identities, and Appendix~\ref{sec:cert} documents the Lean~4 module correspondence and verification record.

\section{Setting and Main Results}\label{sec:model}

\subsection{Hamiltonian and equilibrium states}
We work in units where the lattice spacing and \(\hbar\) are equal to unity.
For each index \(L\in\bbN=\{0,1,2,\dots\}\), let \(n=L+3\ge3\) and denote by \(\Lambda_L=(\bbZ/n\bbZ)^2\) the two-dimensional periodic square torus of side \(n\) and volume \(V_L=|\Lambda_L|=(L+3)^2\), equipped with canonical periodic projection \(\pi_L\colon\bbZ^2\to\Lambda_L\) reducing both coordinates modulo \(n\).
Because \(n\ge3\), one has \(1\not\equiv0\) and \(1\not\equiv-1\pmod n\), so no nearest-neighbor step is a self-loop or coincides with its reverse.
Write \(e_x=(1,0)\) and \(e_y=(0,1)\) for the positive unit lattice vectors of \(\bbZ^2\), and \(|x|=|x_1|+|x_2|\) for \(x=(x_1,x_2)\in\bbZ^2\) (any norm on \(\bbZ^2\) yields the same limit \(|x|\to\infty\)).

The single-site occupation basis consists of the empty state \(|0\rangle\) and the occupied state \(|1\rangle\); on any finite site set \(X\), their tensor products form the occupation basis of the many-body Hilbert space \(\bbC^{\{0,1\}^X}\) indexed by configurations \(\{0,1\}^X\).
At site \(x\in X\), the annihilation and creation operators act as \(b_x=|0\rangle\langle1|_x\otimes I_{X\setminus\{x\}}\) and \(b_x^\dagger=|1\rangle\langle0|_x\otimes I_{X\setminus\{x\}}\), with particle-number operator \(n_x=b_x^\dagger b_x=|1\rangle\langle1|_x\otimes I_{X\setminus\{x\}}\).
Operators at distinct sites commute, while on the same site \(b_x^2=(b_x^\dagger)^2=0\) and \(b_xb_x^\dagger+b_x^\dagger b_x=I\).
Under the Matsubara--Matsuda correspondence~\cite{mm}, \(S_x^-=b_x\), \(S_x^+=b_x^\dagger\), and \(S_x^z=n_x-\frac12=\frac12(2n_x-I)\) identify the hard-core Bose gas on \(\Lambda_L\) with a spin-\(1/2\) system.
For hopping amplitude \(t\in\bbR\) and chemical potential \(\mu\in\bbR\), the grand-canonical Hamiltonian on \(\mathcal H_L=\bbC^{\{0,1\}^{\Lambda_L}}\) (counting each undirected nearest-neighbor bond once, with zero density--density interaction) is
\begin{equation}\label{eq:H}
 H_{t,\mu,L}
 =-t\sum_{v\in\Lambda_L}\sum_{\alpha\in\{x,y\}}
  \bigl(b_v^\dagger b_{v+\pi_L(e_\alpha)}+b_{v+\pi_L(e_\alpha)}^\dagger b_v\bigr)
  -\mu\sum_{v\in\Lambda_L}n_v.
\end{equation}
We focus on positive hopping \(t>0\) and the open chemical-potential band
\[
 \mathcal I_t=(-4t,4t),
\]
bounded by the empty saturation threshold \(\mu=-4t\) and the full saturation threshold \(\mu=4t\).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=.92,>={Stealth[length=5.4pt,width=3.9pt]}]
 \begin{scope}
  \foreach \i in {0,...,3}{
   \draw[black!45,line width=.6pt] (\i,-0.25)--(\i,3.25);
   \draw[black!45,line width=.6pt] (-0.25,\i)--(3.25,\i);
  }
  \draw[->,black,line width=1.05pt] (1,1)--(1.92,1);
  \node[below=2pt,black] at (1.52,1) {\footnotesize \(e_x\)};
  \draw[->,black,line width=1.05pt] (1,1)--(1,1.92);
  \node[left=2pt,black] at (1,1.52) {\footnotesize \(e_y\)};
  \foreach \i/\j/\occ in {
    0/0/0, 1/0/0, 2/0/1, 3/0/0,
    0/1/0, 1/1/1, 2/1/0, 3/1/0,
    0/2/1, 1/2/0, 2/2/0, 3/2/1,
    0/3/1, 1/3/0, 2/3/1, 3/3/0}{
   \ifnum\occ=1
    \fill[black] (\i,\j) circle(2.8pt);
   \else
    \filldraw[draw=black,fill=white,line width=.8pt] (\i,\j) circle(2.8pt);
   \fi
  }
  \node[below left=2pt,black] at (1,1) {\footnotesize \(0\)};
  \node[align=center,font=\footnotesize] at (1.5,-0.88)
    {Square torus \(\Lambda_L=(\bbZ/n\bbZ)^2\)\\[1pt]
     filled: \(n_x=1\), open: \(n_x=0\)};
 \end{scope}

 \begin{scope}[xshift=6.45cm,yshift=0.15cm]
  \node[draw=black!80,rounded corners=3pt,fill=black!4,font=\footnotesize,
        minimum width=2.45cm,minimum height=6.8mm] (d) at (2.70,2.55)
        {\(|d\rangle=|11\rangle\) (\(N=2\))};
  \node[draw=black!80,rounded corners=3pt,fill=black!3,font=\footnotesize,
        minimum width=2.65cm,minimum height=7.6mm] (c) at (0.45,1.25)
        {\(|c\rangle=\tfrac{|10\rangle+|01\rangle}{\sqrt2}\)};
  \node[draw=black!80,rounded corners=3pt,fill=black!8,font=\footnotesize,
        minimum width=2.65cm,minimum height=7.6mm] (s) at (4.95,1.25)
        {\(|s\rangle=\ii\,\tfrac{|10\rangle-|01\rangle}{\sqrt2}\)};
  \node[draw=black!80,rounded corners=3pt,fill=black!4,font=\footnotesize,
        minimum width=2.45cm,minimum height=6.8mm] (e) at (2.70,-0.05)
        {\(|e\rangle=|00\rangle\) (\(N=0\))};

  \draw[->,black!85,line width=.85pt] (d.south west) -- node[above left=-1pt,font=\scriptsize]{\(P_{x,c}\)} (c.north);
  \draw[->,black!85,line width=.85pt] (c.south) -- node[below left=-1pt,font=\scriptsize]{\(P_{x,c}\)} (e.north west);
  \draw[->,black!85,line width=.85pt] (d.south east) -- node[above right=-1pt,font=\scriptsize]{\(P_{x,s}\)} (s.north);
  \draw[->,black!85,line width=.85pt] (s.south) -- node[below right=-1pt,font=\scriptsize]{\(P_{x,s}\)} (e.north east);
  \draw[<->,black!70,densely dashed,line width=.75pt] (c.east) -- node[above=2pt,font=\scriptsize]{\(I_x,\ \Delta_x\)} (s.west);

  \node[align=center,font=\footnotesize] at (2.70,-1.03)
    {Folded two-copy rung basis (\(\sigma_s=+1\) on \(e,c,d\); \(-1\) on \(s\))\\[1pt]
     \(\sum_{j=1,2}b_{x,j}^\dagger b_{y,j}\mapsto P_{x,c}^\dagger P_{y,c}+P_{x,s}^\dagger P_{y,s}\)};
 \end{scope}
\end{tikzpicture}
\caption{Left: square-lattice hard-core boson configuration (\(n_x\in\{0,1\}\), nearest-neighbor hopping \(t>0\) along \(e_x,e_y\), chemical potential \(\mu\)). Right: equal-time folded two-copy rung basis \(\{|e\rangle,|c\rangle,|s\rangle,|d\rangle\}\). The uniform chemical potential \(-\mu(n_{x,1}+n_{x,2})\) remains diagonal with total rung occupation \(N\in\{0,1,2\}\), while the two-layer hopping splits into two real nonnegative ladder operators \(P_{x,c}\) and \(P_{x,s}\), and the interlayer current \(I_x\) and occupation difference \(\Delta_x=n_{x,1}-n_{x,2}\) couple \(|c\rangle\) and \(|s\rangle\).}\label{fig:folded}
\end{figure}

Write \(\langle\varphi,\chi\rangle=\sum_\sigma\overline{\varphi(\sigma)}\chi(\sigma)\) for the Hilbert-space inner product on \(\mathcal H_L\) (conjugate-linear in the first argument).
A vector \(\psi\in\mathcal H_L\) is a normalized ground vector of \(H_{t,\mu,L}\) if \(\|\psi\|^2=1\) and \(\langle\psi,H_{t,\mu,L}\psi\rangle\le\langle\varphi,H_{t,\mu,L}\varphi\rangle\) for every \(\varphi\in\mathcal H_L\) with \(\|\varphi\|^2=1\), minimizing energy across all particle-number sectors simultaneously.
The finite-volume ground-state pressure is
\begin{equation}\label{eq:box-pressure}
 P_L(t,\mu)=\sup_{\|\psi\|^2=1}\left(-\frac{\langle\psi,H_{t,\mu,L}\psi\rangle}{V_L}\right).
\end{equation}

To describe infinite-volume states on \(\bbZ^2\) without invoking infinite-dimensional operator-algebra machinery, define an operator word on a site set \(X\) to be any finite ordered list \(w=((x_1,c_1),\dots,(x_m,c_m))\) of site-labelled ladder symbols \(c_k\in\{-1,+1\}\), represented on a finite set \(X\) by the ordered matrix product \(O_X(w)=b_{x_1}^{(c_1)}\cdots b_{x_m}^{(c_m)}\) (with \(b_x^{(-1)}=b_x\), \(b_x^{(+1)}=b_x^\dagger\), and the empty word equal to the identity \(I\)).
The net \(U(1)\) charge of a word is \(q(w)=\sum_{k=1}^m c_k\in\bbZ\) (creation factors minus annihilation factors).
Because the four single-site matrix units \(|0\rangle\langle1|=b_x\), \(|1\rangle\langle0|=b_x^\dagger\), \(|1\rangle\langle1|=b_x^\dagger b_x\), and \(|0\rangle\langle0|=b_x b_x^\dagger\) are all products of ladder operators, operator words span the full finite-dimensional matrix algebra on every finite subset of \(\bbZ^2\).

A state on \(\bbZ^2\) is a complex moment functional \(\omega\colon\mathrm{Word}(\bbZ^2)\to\bbC\) that is locally consistent, meaning that for every finite index set \(X\) and every injective site map \(f\colon X\hookrightarrow\bbZ^2\), the pulled-back moment functional \(w\mapsto\omega(f_*w)\) (where \(f_*w=((f(x_1),c_1),\dots,(f(x_m),c_m))\)) belongs to the closed convex hull in \(\bbC^{\mathrm{Word}(X)}\) of pure normalized vector states
\[
 \bigl\{w\mapsto\langle\psi,O_X(w)\psi\rangle : \psi\in\bbC^{\{0,1\}^X},\ \|\psi\|^2=1\bigr\}
\]
(equivalently, as proved in Section~\ref{sec:thermo-prelim}, is given by a positive-semidefinite trace-one density matrix \(\rho_X\) on \(\bbC^{\{0,1\}^X}\), with automatic consistency across overlapping finite subsets).
We extend any locally consistent state \(\omega\) by linearity to all local operators via \(\omega(A)=\tr(\rho_X A)\), identifying each word \(w\) with the monomial \(b_{x_1}^{(c_1)}\cdots b_{x_m}^{(c_m)}\).
Any normalized vector \(\psi\in\mathcal H_L\) induces a periodic moment functional
\[
 \omega_{L,\psi}(w)=\langle\psi,O_{\Lambda_L}((\pi_L)_*w)\psi\rangle,
\]
and a bulk ground-state accumulation point \(\omega\in\BB(t,\mu)\) is any pointwise limit \(\omega(w)=\lim_{k\to\infty}\omega_{L_k,\psi_k}(w)\) along a sequence of growing boxes \(L_k\to\infty\) and normalized ground vectors \(\psi_k\) of \(H_{t,\mu,L_k}\).
At inverse temperature \(\beta\in\bbR\), the periodic grand-canonical Gibbs functional is
\begin{equation}\label{eq:gibbs}
 \gamma_{t,\mu,\beta,L}(w)
 =\frac{\tr\bigl(e^{-\beta H_{t,\mu,L}}O_{\Lambda_L}((\pi_L)_*w)\bigr)}{\tr\bigl(e^{-\beta H_{t,\mu,L}}\bigr)}.
\end{equation}

Let \(\TT\) denote the convex set of locally consistent states \(\omega\) that are invariant under all lattice translations (\(\omega((x+\cdot)_*w)=\omega(w)\) for all \(x\in\bbZ^2\) and all words \(w\)).
For any moment functional \(\omega\), write
\[
 \begin{aligned}
  \rho(\omega)&=\operatorname{Re}\omega(b_0^\dagger b_0),&\qquad
  r(\omega)&=\min\bigl(\rho(\omega),\,1-\rho(\omega)\bigr),\\
  C_\omega(x,y)&=\omega(b_x^\dagger b_y),&\qquad
  G(\omega)&=\operatorname{Re}C_\omega(0,e_x)
 \end{aligned}
\]
for the particle density, the minority carrier density, the complex one-body density matrix, and the real nearest-neighbor hopping correlation along \(e_x\).
The energy-density functional of a moment functional \(\omega\) and the infinite-volume variational pressure are
\begin{equation}\label{eq:var-pressure}
 \begin{aligned}
  e_{t,\mu}(\omega)&=-2t\sum_{\alpha\in\{x,y\}}\operatorname{Re}C_\omega(0,e_\alpha)-\mu\,\rho(\omega),\\
  P(t,\mu)&=\sup_{\omega\in\TT}\bigl(-e_{t,\mu}(\omega)\bigr).
 \end{aligned}
\end{equation}
We denote by \(\MM(t,\mu)=\{\omega\in\TT : e_{t,\mu}(\omega)\le e_{t,\mu}(\eta)\ \forall\eta\in\TT\}\) the set of translation-invariant energy-density minimizers, by \(\EE(t,\mu)\) the set of extreme points of \(\MM(t,\mu)\) (defined by the midpoint criterion \(\omega=\frac12(\eta+\xi)\) with \(\eta,\xi\in\MM(t,\mu)\implies\eta=\xi\)), and call \(\omega\) \(U(1)\)-symmetric if \(\omega(w)=0\) whenever \(q(w)\neq0\).

\subsection{Order parameter and optical response}
For any nonempty finite window \(F\subset\bbZ^2\), let \(B_F=|F|^{-1}\sum_{x\in F}b_x\) be the window-averaged annihilation operator, and define the real window second moment and bulk condensate density of a state \(\omega\) by
\begin{equation}\label{eq:condensate-def}
 W_F(\omega)=\frac{1}{|F|^2}\sum_{x,y\in F}\operatorname{Re}C_\omega(x,y),\qquad
 \rho_0(\omega)=\inf_{\substack{F\subset\bbZ^2\\ 0<|F|<\infty}}W_F(\omega).
\end{equation}
For any locally consistent state \(\omega\), \(C_\omega(y,x)=\overline{C_\omega(x,y)}\) ensures \(W_F(\omega)=\omega(B_F^\dagger B_F)\ge|\omega(B_F)|^2\ge0\), and testing the finite-window one-body density matrix \(C_F=(C_\omega(x,y))_{x,y\in F}\) against the uniform unit vector \(|F|^{-1/2}(1,\dots,1)\) gives
\[
 \lambda_{\max}(C_F)\ \ge\ |F|\,W_F(\omega)\ \ge\ |F|\,\rho_0(\omega).
\]
On a finite box \(\Lambda_L\) with vector \(\psi\), we write \(\rho_L(\psi)=\rho(\omega_{L,\psi})\), \(r_L(\psi)=r(\omega_{L,\psi})\), and \(W_{F,L}(\psi)=W_F(\omega_{L,\psi})\).

\begin{proposition}[Extremal order parameter and finite-window transfer]\label{prop:window}
\leavevmode
\begin{enumerate}
\item For every \(\omega\in\TT\) and every nonempty finite set \(F\subset\bbZ^2\), one has \(|\omega(b_0)|^2\le\rho_0(\omega)\le W_F(\omega)\), and for every extreme minimizer \(\eta\in\EE(t,\mu)\) (\(t,\mu\in\bbR\)), mean clustering along growing square windows gives the identity
\begin{equation}\label{eq:extremal-amp}
 \rho_0(\eta)=|\eta(b_0)|^2.
\end{equation}
\item If \(t>0\), \(\mu\in\mathcal I_t=(-4t,4t)\), and the bulk strict bound \(\rho_0(\omega)>r(\omega)/5000\) holds for every \(\omega\in\MM(t,\mu)\), then for each fixed nonempty finite window \(F\subset\bbZ^2\) there exists \(L_0(t,\mu,F)\in\bbN\) such that for every \(L\ge L_0(t,\mu,F)\) and every normalized ground vector \(\psi\) of \(H_{t,\mu,L}\) (with no parity condition on \(L+3\)),
\begin{equation}\label{eq:box-window}
 0\ <\ \frac{r_L(\psi)}{5000}\ <\ W_{F,L}(\psi).
\end{equation}
\end{enumerate}
\end{proposition}

Proposition~\ref{prop:window}(1) is proved in Section~\ref{sec:clustering} and Proposition~\ref{prop:window}(2) in Section~\ref{sec:two-regimes}: once Section~\ref{sec:neutral} establishes neutral uniqueness across \(\MM(t,\mu)\) and Section~\ref{sec:infrared} establishes pointwise convergence \(\lim_{|x|\to\infty}C_\omega(0,x)=\rho_0(\omega)\), the infimum in~\eqref{eq:condensate-def}, the squared one-point amplitude~\eqref{eq:extremal-amp} of extreme states, and the pointwise spatial limit all coincide across the entire minimizing set \(\MM(t,\mu)\).

Anticipating the differentiability of \(P(t,\cdot)\) proved in Theorem~\ref{thm:eos}(3), denote the equilibrium filling function by \(\bar\rho_t(\mu)=\frac{\partial P}{\partial\mu}(t,\mu)\).
On \(\Lambda_L\), the uniform Peierls current operator along axis \(\alpha\in\{x,y\}\) is
\begin{equation}\label{eq:current}
 J_{\alpha,L}=\ii t\sum_{v\in\Lambda_L}
  \bigl(b_v^\dagger b_{v+\pi_L(e_\alpha)}-b_{v+\pi_L(e_\alpha)}^\dagger b_v\bigr).
\end{equation}
For any normalized vector \(\psi\in\mathcal H_L\) with energy \(E_L(\psi)=\langle\psi,H_{t,\mu,L}\psi\rangle\), set \(\widehat H_L=H_{t,\mu,L}-E_L(\psi)I\) and define for each imaginary frequency \(\nu>0\) the per-site Kubo current response (diamagnetic contact term minus imaginary-frequency paramagnetic response)
\begin{equation}\label{eq:kubo}
 K_{\alpha,L}(\nu;\psi)
 =\frac{1}{V_L}\left[
   2t\,\operatorname{Re}\Bigl\langle\psi,\sum_{v\in\Lambda_L}b_v^\dagger b_{v+\pi_L(e_\alpha)}\psi\Bigr\rangle
   -2\,\Bigl\langle J_{\alpha,L}\psi,\widehat H_L(\widehat H_L^2+\nu^2 I)^{-1}J_{\alpha,L}\psi\Bigr\rangle
  \right].
\end{equation}
Because \(\widehat H_L^2+\nu^2 I\) is strictly positive definite for \(\nu>0\) and \(\widehat H_L(\widehat H_L^2+\nu^2 I)^{-1}\) annihilates \(\ker\widehat H_L\), the response~\eqref{eq:kubo} is regular on the full Hilbert space without assuming nondegeneracy of the ground-state level.
We say that \(D\in\bbR\) is an optical limit along axis \(\alpha\) if there exists a response profile \(k_\alpha\colon(0,\infty)\to\bbR\) such that:
\begin{equation}\label{eq:optical-order}
 \begin{aligned}
  &\text{(i) for every \(\nu>0\) and \(\varepsilon>0\), for all sufficiently large \(L\), }\bigl|K_{\alpha,L}(\nu;\psi)-k_\alpha(\nu)\bigr|<\varepsilon\\
  &\quad\ \text{for every normalized ground vector \(\psi\) of \(H_{t,\mu,L}\); and}\\
  &\text{(ii) }\lim_{\nu\downarrow0}k_\alpha(\nu)=D.
 \end{aligned}
\end{equation}
Whenever a unique \(D\in\bbR\) satisfies~\eqref{eq:optical-order}, we denote it by \(D_\alpha(t,\mu)\) (abbreviated \(D_\alpha(0)\) when \((t,\mu)\) are fixed, indicating zero temperature and zero frequency).
Theorem~\ref{thm:opt} proves that this optical limit exists uniquely in \(\mathcal I_t\), is equal along both axes, and determines the normalized optical Drude weight (ratio to the ideal effective-mass value \(2tr=r/m^*\) with band mass \(m^*=1/(2t)\))
\begin{equation}\label{eq:fraction}
 f_\alpha(t,\mu)=\frac{D_\alpha(t,\mu)}{2t\,\min\bigl(\bar\rho_t(\mu),\,1-\bar\rho_t(\mu)\bigr)}.
\end{equation}

\subsection{Main results}\label{sec:results}

Our three main theorems below incorporate all twelve public specification theorems of the Lean~4 formalization (mapped individually in Table~\ref{tab:lean} in Appendix~\ref{sec:cert}).

\begin{theorem}[Equilibrium uniqueness and equation of state]\label{thm:eos}
\leavevmode
\begin{enumerate}
\item \emph{Existence and variational pressure.}
For all \(t,\mu\in\bbR\), normalized ground vectors of \(H_{t,\mu,L}\) exist for every \(L\in\bbN\), bulk ground-state accumulation points exist (\(\BB(t,\mu)\neq\varnothing\)), \(\lim_{L\to\infty}P_L(t,\mu)=P(t,\mu)\), \(\MM(t,\mu)\) is nonempty, and every \(\omega\in\MM(t,\mu)\) satisfies \(e_{t,\mu}(\omega)=-P(t,\mu)\).
Whenever \(t>0\) and \(\mu\in\bbR\), every bulk accumulation point minimizes the energy density: \(\BB(t,\mu)\subseteq\MM(t,\mu)\).

\item \emph{Interior densities, neutral agreement, and cooling.}
Let \(t>0\) and \(\mu\in\mathcal I_t=(-4t,4t)\).
Every finite-volume ground vector \(\psi\) of \(H_{t,\mu,L}\) (\(L\in\bbN\)) satisfies \(0<\rho_L(\psi)<1\) and \(r_L(\psi)>0\), and every \(\omega\in\MM(t,\mu)\) satisfies \(0<\rho(\omega)<1\) and \(r(\omega)>0\).
All minimizers agree on neutral observables: for every word \(w\) with \(q(w)=0\), every \(\eta\in\MM(t,\mu)\) obeys \(\eta(w)=\omega(w)\), and \(\sup_\psi|\omega_{L,\psi}(w)-\omega(w)|\to0\) as \(L\to\infty\) (taking the supremum over all normalized ground vectors \(\psi\) of \(H_{t,\mu,L}\)).
Consequently, there exists a unique \(U(1)\)-symmetric minimizer \(\omega_{\mathrm{sym}}\in\MM(t,\mu)\), to which the Gibbs state~\eqref{eq:gibbs} converges both jointly as \((\beta,L)\to(\infty,\infty)\) and iteratively via the fixed-box ground-space limits \(g_L=\lim_{\beta\to\infty}\gamma_{t,\mu,\beta,L}\) followed by \(\lim_{L\to\infty}g_L=\omega_{\mathrm{sym}}\).

\item \emph{Continuously differentiable pressure and plateau-free equation of state.}
For every \(t>0\), the function \(\mu\mapsto P(t,\mu)\) belongs to \(C^1(\bbR)\), and \(\frac{\partial P}{\partial\mu}(t,\mu)=\rho(\omega)\) holds for every \(\mu\in\bbR\) and every \(\omega\in\MM(t,\mu)\).
The filling \(\bar\rho_t(\mu)=\frac{\partial P}{\partial\mu}(t,\mu)\) is continuous on \(\bbR\), strictly increasing on \(\mathcal I_t=(-4t,4t)\), and maps \(\mathcal I_t\) bijectively onto \((0,1)\).
\end{enumerate}
\end{theorem}

\begin{theorem}[Bose--Einstein condensation at all densities]\label{thm:bec}
Let \(t>0\) and \(\mu\in\mathcal I_t=(-4t,4t)\) (covering every equilibrium density \(\rho\in(0,1)\) by Theorem~\ref{thm:eos}(3)).
\begin{enumerate}
\item \emph{Bulk ODLRO and finite-window lower bound.}
For every \(\omega\in\MM(t,\mu)\), the complex one-body correlation \(C_\omega(0,x)=\omega(b_0^\dagger b_x)\) converges as \(|x|\to\infty\) (equivalently, as \(x\) leaves finite subsets of \(\bbZ^2\)) to the real condensate density \(\rho_0(\omega)\) of~\eqref{eq:condensate-def}, and obeys
\begin{equation}\label{eq:bec-bound}
 0\ <\ \frac{r(\omega)}{5000}\ <\ \rho_0(\omega)\ \le\ W_F(\omega)
\end{equation}
for every nonempty finite window \(F\subset\bbZ^2\), where \(r(\omega)=\min(\rho(\omega),1-\rho(\omega))\).
Moreover, by Proposition~\ref{prop:window}(2), for every fixed nonempty finite window \(F\subset\bbZ^2\) the strict inequality~\eqref{eq:box-window} holds for all sufficiently large \(L\) and all normalized ground vectors \(\psi\) of \(H_{t,\mu,L}\).

\item \emph{Equivariant circle classification of extreme ground states.}
For any \(\omega\in\MM(t,\mu)\), the one-point amplitude map \(\eta\mapsto\eta(b_0)\) is a bijection from the extreme minimizers \(\EE(t,\mu)\) onto the circle \(\{z\in\bbC : |z|=\sqrt{\rho_0(\omega)}\}\), equivariant under the global \(U(1)\) gauge rotation \((\mathcal R_\zeta\eta)(w)=\zeta^{-q(w)}\eta(w)\) (\(|\zeta|=1\)): for every \(\eta\in\EE(t,\mu)\) and \(|\zeta|=1\), one has \(\mathcal R_\zeta\eta\in\EE(t,\mu)\) and \((\mathcal R_\zeta\eta)(b_0)=\zeta\,\eta(b_0)\).
\end{enumerate}
\end{theorem}

\begin{theorem}[Optical Drude weight and saturation limits]\label{thm:opt}
Let \(t>0\).
\begin{enumerate}
\item \emph{Unique isotropic Drude weight and two-sided bounds.}
For every \(\mu\in\mathcal I_t=(-4t,4t)\) and every \(\omega\in\MM(t,\mu)\), the nearest-neighbor one-body correlations along both lattice axes are real and equal, \(C_\omega(0,e_x)=C_\omega(0,e_y)=G(\omega)\in\bbR\), with \(0<G(\omega)\le r(\omega)\).
Along each axis \(\alpha\in\{x,y\}\), there exists a unique real number \(D\) satisfying the ordered imaginary-frequency optical definition~\eqref{eq:optical-order}, namely \(D=D_\alpha(t,\mu)\), and the two directional weights coincide and obey
\begin{equation}\label{eq:drude-chain}
 0\ <\ \frac{2t\,r(\omega)}{5000^2}\ <\ \frac{2t\,\rho_0(\omega)^2}{G(\omega)}
 \ \le\ D_x(t,\mu)=D_y(t,\mu)\ \le\ 2t\,G(\omega)\ \le\ 2t\,r(\omega).
\end{equation}

\item \emph{Particle and hole saturation limits.}
As \(\mu\) approaches the empty or full band edge from within \(\mathcal I_t\), the filling \(\bar\rho_t(\mu)\) and the normalized optical Drude weight \(f_\alpha(t,\mu)\) of~\eqref{eq:fraction} satisfy for both axes \(\alpha\in\{x,y\}\):
\begin{equation}\label{eq:sat-limits}
 \lim_{\mu\downarrow-4t}\bar\rho_t(\mu)=0,\qquad
 \lim_{\mu\uparrow4t}\bar\rho_t(\mu)=1,\qquad
 \lim_{\mu\downarrow-4t}f_\alpha(t,\mu)=\lim_{\mu\uparrow4t}f_\alpha(t,\mu)=1.
\end{equation}
\end{enumerate}
\end{theorem}

The main logical dependencies among Sections~\ref{sec:neutral}--\ref{sec:opt} are shown in Figure~\ref{fig:roadmap}.
Neutral uniqueness (Section~\ref{sec:neutral}) supplies both the longitudinal lower bound~\eqref{eq:intro-z} used for quantitative condensation and the state-independence of odd current moments used for optical uniqueness, while quantitative positivity \(\rho_0>r/5000>0\) (Section~\ref{sec:bec}) yields the \(U(1)\) phase circle, strict monotonicity of \(\bar\rho_t\) on \((-4t,4t)\), and an extreme state with positive order parameter for the optical lower bound.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  box/.style={draw=black!75,rounded corners=3pt,fill=black!3,align=center,
              font=\footnotesize,inner sep=4.0pt,minimum height=11.0mm},
  thm/.style={draw=black,line width=.9pt,rounded corners=3pt,fill=black!7,align=center,
              font=\footnotesize\bfseries,inner sep=4.0pt,minimum height=11.0mm},
  arr/.style={->,black!80,line width=.75pt,>=Stealth}
]
\node[box,text width=4.35cm] (thermo) at (0.00,2.25)
  {Sec.~3.1--3.2: \(P_L\to P\), \(0<\rho<1\)\\[-1pt]Extreme-state mean clustering};
\node[box,text width=4.55cm] (fold)   at (5.35,2.25)
  {Sec.~3.3--3.4: Folded two-copy\\[-1pt]Plaquette paths \(\Rightarrow\) neutral agreement};
\node[thm,text width=4.15cm] (t1ab)   at (10.65,2.25)
  {Thm.~1(1)--(2), Eq.~\eqref{eq:intro-z}\\[-1pt]Neutral \& cooling limits};

\node[box,text width=4.35cm] (ir)     at (0.00,0.00)
  {Sec.~4: Folded Peierls twist\\[-1pt]Cubic IR \& odd-torus shells};
\node[box,text width=4.55cm] (quant)  at (5.35,0.00)
  {Sec.~5.1--5.3: Even-torus gates\\[-1pt]Radial cut at \(r=\tfrac{5}{16}\) (App.~A)};
\node[thm,text width=4.15cm] (t2)     at (10.65,0.00)
  {Thm.~2 \& Thm.~1(3)\\[-1pt]\(\rho_0>r/5000\), \(\mathbb S^1\) phase circle\\[-1pt]\(P\in C^1\), strictly incr.\ \(\bar\rho_t\)};

\node[box,text width=4.35cm] (rig)    at (0.00,-2.25)
  {Sec.~6.1--6.2: \(m!\) odd moments\\[-1pt]Taylor continuation \& \(h_k\downarrow0\)};
\node[box,text width=4.55cm] (jas)    at (5.35,-2.25)
  {Sec.~6.3: Dyadic Jastrow ramps\\[-1pt]\(r-G=o(r^2)\), 3-region depletion};
\node[thm,text width=4.15cm] (t3)     at (10.65,-2.25)
  {Theorem~3\\[-1pt]\(D_\alpha\ge 2t\rho_0^2/G\), \(f_\alpha\to1\)};

\draw[arr] (thermo.east) -- (fold.west);
\draw[arr] (fold.east)   -- (t1ab.west);
\draw[arr] ($(fold.south)+(-1.15,0)$) |- (0.00,1.22) -- (ir.north);
\draw[arr] ($(t1ab.south)+(-0.90,0)$) |- (6.30,1.22) -- ($(quant.north)+(0.95,0)$);
\draw[arr] ($(fold.south)+(-1.75,0)$) |- (2.63,0.96) -- (2.63,-0.92) -| ($(rig.north)+(0.65,0)$);
\draw[arr] (ir.east)     -- (quant.west);
\draw[arr] (quant.east)  -- (t2.west);
\draw[arr] ($(ir.south)+(-0.75,0)$) -- ($(rig.north)+(-0.75,0)$);
\draw[arr] ($(ir.south)+(0.95,0)$)  |- (4.20,-1.14) -- ($(jas.north)+(-1.15,0)$);
\draw[arr] ($(t2.south)+(-0.95,0)$) |- (1.35,-1.34) -- ($(rig.north)+(1.35,0)$);
\draw[arr] (rig.east)    -- (jas.west);
\draw[arr] (jas.east)    -- (t3.west);
\draw[arr] (t2.east)     -- (13.18,0.00) |- (t3.east);
\end{tikzpicture}
\caption{Logical dependency graph of the proofs. Top row: compactness, interior density bounds, and folded two-copy configuration comparisons establish neutral uniqueness, joint and iterated cooling limits, and the longitudinal bound~\eqref{eq:intro-z} without assuming condensation. Middle row: the folded Peierls twist yields the cubic infrared bound and odd-torus pointwise ODLRO, while even-torus commuting bond gates and exact radial quadrature across \([5/16,1/2]\) and \([0,5/16]\) prove \(\rho_0>r/5000>0\), unlocking the \(U(1)\) phase circle and strict monotonicity of \(\bar\rho_t\) on \((-4t,4t)\). Bottom row: factorial odd-moment Taylor continuation, vanishing in-plane field \(h_k=1/(k+1)\), and dyadic-ramp Jastrow trial states establish the optical Drude bounds and unit normalized optical Drude weight at both band edges.}\label{fig:roadmap}
\end{figure}

\section{Neutral Uniqueness via Two-Copy Folding}\label{sec:neutral}

In this section we establish the thermodynamic foundation of the model, prove mean clustering for extreme translation-invariant states, and develop the equal-time folded two-copy comparison that proves uniqueness of all translation-invariant energy-density minimizers on charge-neutral local observables.
No lower bound on the condensate density is used here; instead, the results of this section provide the state-independence and longitudinal density-correlation lower bound~\eqref{eq:intro-z} required in Sections~\ref{sec:infrared}--\ref{sec:opt}.

\subsection{Thermodynamic limit and interior densities}\label{sec:thermo-prelim}

Let \(X\) be any finite site set.
For any finite family of unnormalized vectors \(\{\psi_i\}_{i=1}^k\subset\bbC^{\{0,1\}^X}\), writing \(M\) for the \(k\times 2^{|X|}\) matrix with rows \(\psi_i^\dagger\) expresses the summed moment functional \(m(w)=\sum_{i=1}^k\langle\psi_i,O_X(w)\psi_i\rangle\) as \(\tr(M^\dagger M\,O_X(w))\).
Factoring the positive-semidefinite \(2^{|X|}\times 2^{|X|}\) matrix \(M^\dagger M=A^\dagger A\) compresses any finite convex combination of vector states into a family of at most \(2^{|X|}\) vectors indexed by \(\{0,1\}^X\) itself.
Because the continuous image of the compact set \(\{A\in\bbC^{2^{|X|}\times 2^{|X|}} : \tr(A^\dagger A)=1\}\) is already closed, every locally consistent moment functional \(\omega\) admits on each finite subset \(X\hookrightarrow\bbZ^2\) an exact finite density-matrix representation \(\rho_X\succeq0\) (\(\tr\rho_X=1\)) satisfying \(\omega(w)=\tr(\rho_X O_X(w))\) across all words supported in \(X\).
Since each ladder factor \(b_x,b_x^\dagger\) has operator norm \(1\), every word satisfies \(\|O_X(w)\|\le1\), placing all locally consistent states inside the compact product \(\prod_w\{z\in\bbC : |z|\le1\}\).

For arbitrary \(t,\mu\in\bbR\), compactness of the unit sphere of \(\mathcal H_L\) guarantees at least one normalized ground vector \(\psi_L\) on each periodic torus \(\Lambda_L=(\bbZ/(L+3)\bbZ)^2\), and sequential compactness of the moment space extracts bulk accumulation points \(\omega\in\BB(t,\mu)\) as \(L\to\infty\).
Because every fixed finite subset \(X\subset\bbZ^2\) embeds injectively into \(\Lambda_L\) via \(\pi_L\) once \(L+3\) exceeds the coordinate diameter of \(X\), closedness of the local state space on \(X\) guarantees local consistency of every pointwise accumulation point of \(\omega_{L,\psi}\), torus averages \(\bar\omega_{L,\psi}\), or Gibbs functionals \(\gamma_{t,\mu,\beta,L}\) as \(L\to\infty\).
To compare finite-volume and infinite-volume energies, identify \(\Lambda_L\) with the square block \(\{0,\dots,L+2\}^2\subset\bbZ^2\).
Every interior directed nearest-neighbor bond agrees with its periodic counterpart on \(\Lambda_L\), whereas along each of the two coordinate axes exactly \(L+3\) boundary seam bonds wrap across opposite faces; since \(|\operatorname{Re}C_\omega(u,v)|\le1\), each seam bond alters \(-2t\operatorname{Re}C_\omega(u,v)\) by at most \(4|t|\), yielding a total surface discrepancy of at most \(8|t|(L+3)\).
For \(u\in\Lambda_L\), define the torus translation operator \((\tau_u\psi)(\sigma)=\psi(\sigma(\cdot+u))\) on \(\mathcal H_L\).
Dividing by \(V_L=(L+3)^2\) shows that for every \(L\in\bbN\), every normalized ground vector \(\psi\) of \(H_{t,\mu,L}\), and every \(\omega\in\TT\), the torus-averaged state \(\bar\omega_{L,\psi}=V_L^{-1}\sum_{u\in\Lambda_L}\omega_{L,\tau_u\psi}\) obeys
\begin{equation}\label{eq:seam-bound}
 -P_L(t,\mu)=e_{t,\mu}(\bar\omega_{L,\psi})\ \le\ e_{t,\mu}(\omega)+\frac{8|t|}{L+3}.
\end{equation}
Any subsequential limit of \(\bar\omega_{L,\psi_L}\) lies in \(\TT\) and has energy density at most \(\inf_{\eta\in\TT}e_{t,\mu}(\eta)\), proving \(\lim_{L\to\infty}P_L(t,\mu)=P(t,\mu)\), attainment of \(\MM(t,\mu)\), and \(e_{t,\mu}(\omega)=-P(t,\mu)\) on \(\MM(t,\mu)\) for all \(t,\mu\in\bbR\).

\begin{lemma}[Symmetry of finite-box ground vectors]\label{lem:box-sym}
Let \(t>0\), \(\mu\in\bbR\), and \(L\in\bbN\).
Every normalized ground vector \(\psi\) of \(H_{t,\mu,L}\) (across the full grand-canonical Hilbert space \(\mathcal H_L\), without assuming ground-state nondegeneracy) is invariant under all torus translations \(\tau_u\) (\(u\in\Lambda_L\)) and under coordinate axis transposition \(\varsigma(x_1,x_2)=(x_2,x_1)\).
In particular, \(\omega_{L,\psi}=\bar\omega_{L,\psi}\) and \(\BB(t,\mu)\subseteq\MM(t,\mu)\).
\end{lemma}
\begin{proof}
In the occupation basis \(\sigma\in\{0,1\}^{\Lambda_L}\), replacing any vector \(\varphi\) entrywise by \(|\varphi|\) leaves diagonal number expectations unchanged and cannot decrease \(\operatorname{Re}(\overline{\varphi(\sigma)}\varphi(\sigma_{x\leftrightarrow y}))\le|\varphi(\sigma)|\,|\varphi(\sigma_{x\leftrightarrow y})|\) on each hopping bond.
Writing \(E_{0,L}=-V_L P_L(t,\mu)\) for the ground energy of \(H_{t,\mu,L}\), for \(t>0\) we therefore have
\[
 \bigl\langle|\varphi|,H_{t,\mu,L}|\varphi|\bigr\rangle
 \ \le\ \langle\varphi,H_{t,\mu,L}\varphi\rangle,
\]
so every ground-energy eigenvector \(\varphi\in\ker(H_{t,\mu,L}-E_{0,L}I)\) satisfies \(|\varphi|\in\ker(H_{t,\mu,L}-E_{0,L}I)\).
If \(\varphi(\sigma)=0\) for such an eigenvector, evaluating \(((H_{t,\mu,L}-E_{0,L}I)|\varphi|)(\sigma)=0\) gives
\[
 -t\sum_{\langle x,y\rangle,\,\sigma_x\neq\sigma_y}|\varphi(\sigma_{x\leftrightarrow y})|=0;
\]
because \(t>0\) and \(|\varphi|\ge0\), every nearest-neighbor site transposition preserves zeros of \(\varphi\), and since nearest-neighbor transpositions generate the full symmetric group on \(\Lambda_L\), \(\varphi(\sigma)=0\) implies \(\varphi(\sigma\circ\pi)=0\) for every site permutation \(\pi\) of \(\Lambda_L\).

Given any normalized ground vector \(\psi\), the nonnegative vector \(\Phi=\sum_{v\in\Lambda_L}\tau_v|\psi|\) also belongs to \(\ker(H_{t,\mu,L}-E_{0,L}I)\), satisfies \(\tau_u\Phi=\Phi\), and obeys \(\Phi(\sigma)>0\) whenever \(\psi(\sigma)\neq0\).
For any fixed configuration \(\sigma\), the linear combination \(\eta=\Phi(\sigma)\psi-\psi(\sigma)\Phi\) lies in \(\ker(H_{t,\mu,L}-E_{0,L}I)\) and vanishes at \(\sigma\), hence vanishes at \(\sigma\circ(\cdot+u)\); thus \(\Phi(\sigma)(\tau_u\psi)(\sigma)=\psi(\sigma)\Phi(\sigma)\), which implies \((\tau_u\psi)(\sigma)=\psi(\sigma)\) both when \(\psi(\sigma)\neq0\) (where \(\Phi(\sigma)>0\)) and when \(\psi(\sigma)=0\) (by zero propagation).
Similarly, for the involution \(\varsigma(x_1,x_2)=(x_2,x_1)\), the vector \(v=\psi\circ\varsigma-\psi\) satisfies \(v\in\ker(H_{t,\mu,L}-E_{0,L}I)\) and \(v(\sigma\circ\varsigma)=-v(\sigma)\); applying zero propagation under \(\varsigma\) to \(|v(\sigma)|v-v(\sigma)|v|\) at \(\sigma\) yields \(-2|v(\sigma)|v(\sigma)=0\), hence \(v=0\).
Because \(\omega_{L,\psi}=\bar\omega_{L,\psi}\), passing~\eqref{eq:seam-bound} to the limit along any bulk sequence proves \(\BB(t,\mu)\subseteq\MM(t,\mu)\).
\end{proof}

\begin{lemma}[Density bounds and Gibbs energy excess]\label{lem:interior-gibbs}
Let \(t>0\).
\begin{enumerate}
\item For every \(\mu\in\mathcal I_t=(-4t,4t)\), one has \(P_L(t,\mu)>\max(0,\mu)\) (\(L\in\bbN\)) and \(P(t,\mu)>\max(0,\mu)\).
Every finite-box ground vector \(\psi\) of \(H_{t,\mu,L}\) satisfies \(0<\rho_L(\psi)<1\) and \(0<G(\omega_{L,\psi})\le r_L(\psi)\), and every \(\omega\in\MM(t,\mu)\) satisfies \(0<\rho(\omega)<1\) and \(r(\omega)>0\).
\item For every \(\omega\in\TT\) and any \(N\) distinct sites \(x_1,\dots,x_N\in\bbZ^2\),
\begin{equation}\label{eq:pair-ceiling}
 \sum_{i,j=1}^N\operatorname{Re}C_\omega(x_i,x_j)\ \le\ N^2\rho(\omega)\bigl(1-\rho(\omega)\bigr)+N\rho(\omega).
\end{equation}
Consequently, \(\rho(\omega)=0\) for all \(\omega\in\MM(t,\mu)\) when \(\mu\le-4t\), and \(\rho(\omega)=1\) when \(\mu\ge4t\).
\item For all \(t,\mu\in\bbR\), \(L\in\bbN\), and \(\beta>0\), the Gibbs state~\eqref{eq:gibbs} is translation-invariant, \(U(1)\)-symmetric, and satisfies
\begin{equation}\label{eq:gibbs-excess}
 -P_L(t,\mu)\ \le\ e_{t,\mu}(\gamma_{t,\mu,\beta,L})\ \le\ -P_L(t,\mu)+\frac{1}{\beta}.
\end{equation}
In particular, \(\MM(t,\mu)\) contains at least one \(U(1)\)-symmetric minimizer for all \(t,\mu\in\bbR\).
\end{enumerate}
\end{lemma}
\begin{proof}
(1) For any \(s\in[0,1]\), the normalized product vector \(\bigotimes_{x\in\Lambda_L}(\sqrt{1-s}\,|0\rangle_x+\sqrt{s}\,|1\rangle_x)\) has particle density \(s\) and nearest-neighbor correlation \(s(1-s)\), giving \(P_L(t,\mu)\ge 4ts(1-s)+\mu s\) (and \(P(t,\mu)\ge 4ts(1-s)+\mu s\) as \(L\to\infty\)).
When \(\mu\in(-4t,4t)\), setting \(s=(4t+\mu)/(8t)\in(0,1)\) gives \(4ts(1-s)+\mu s=4ts^2>0\) and \(4ts(1-s)+\mu s=\mu+4t(1-s)^2>\mu\).
Meanwhile, for any locally consistent state and distinct sites \(x\neq y\), expanding \(\langle(b_x-b_y)^\dagger(b_x-b_y)\rangle\ge0\) and \(\langle(b_x-b_y)(b_x-b_y)^\dagger\rangle\ge0\) with \(b_xb_x^\dagger=I-n_x\) gives
\[
 2\operatorname{Re}\langle b_x^\dagger b_y\rangle
 \ \le\ \min\bigl(\langle n_x\rangle+\langle n_y\rangle,\,2-\langle n_x\rangle-\langle n_y\rangle\bigr),
\]
so \(\operatorname{Re}C_\omega(0,y)\le r(\omega)\) for all \(\omega\in\TT\) and \(y\neq0\).
Combined with Lemma~\ref{lem:box-sym}, any ground vector \(\psi\) has \(-e_{t,\mu}(\omega_{L,\psi})=4t\,G(\omega_{L,\psi})+\mu\rho_L(\psi)=P_L(t,\mu)>\max(0,\mu)\); if \(\rho_L(\psi)=0\) then \(r_L(\psi)=0\ge G(\omega_{L,\psi})\) would force \(P_L(t,\mu)\le0\), and if \(\rho_L(\psi)=1\) it would force \(P_L(t,\mu)\le\mu\), so \(0<\rho_L(\psi)<1\) and \(G(\omega_{L,\psi})>0\).
The identical contradiction gives \(0<\rho(\omega)<1\) and \(r(\omega)>0\) for every \(\omega\in\MM(t,\mu)\).

(2) On a pure state \(\psi\) supported on \(X=\{x_1,\dots,x_N\}\), write \(n(\sigma)=\sum_{i=1}^N\sigma_{x_i}\) for the configuration occupancy.
Since \(\operatorname{Re}(\overline{\psi(\sigma)}\psi(\sigma_{x_i\leftrightarrow x_j}))\le\frac12(|\psi(\sigma)|^2+|\psi(\sigma_{x_i\leftrightarrow x_j})|^2)\) when \(\sigma_{x_i}\neq\sigma_{x_j}\), summing over all ordered pairs \((i,j)\) gives
\[
 \sum_{i,j=1}^N\operatorname{Re}\langle\psi,b_{x_i}^\dagger b_{x_j}\psi\rangle
 \ \le\ \sum_\sigma|\psi(\sigma)|^2\bigl[(N+1)n(\sigma)-n(\sigma)^2\bigr].
\]
Applying \((n(\sigma)-c)^2\ge0\) linearizes \(-n(\sigma)^2\le c^2-2cn(\sigma)\) so the bound extends immediately to all density matrices on \(X\); choosing \(c=N\rho(\omega)\) for \(\omega\in\TT\) yields~\eqref{eq:pair-ceiling}.
When \(\mu\le-4t\) and \(\omega\in\MM(t,\mu)\), comparing against the vacuum state gives
\[
 0\ \le\ P(t,\mu)=2t\sum_{\alpha\in\{x,y\}}\operatorname{Re}C_\omega(0,e_\alpha)+\mu\rho(\omega)
 \ \le\ 2t\sum_{\alpha\in\{x,y\}}\bigl(\operatorname{Re}C_\omega(0,e_\alpha)-\rho(\omega)\bigr)\ \le\ 0,
\]
forcing \(\operatorname{Re}C_\omega(0,e_x)=\rho(\omega)\).
Because \(\ell(x,y)=\langle(b_x-b_y)^\dagger(b_x-b_y)\rangle=2(\rho(\omega)-\operatorname{Re}C_\omega(x,y))\) satisfies \(\ell(x,z)\le 2(\ell(x,y)+\ell(y,z))\), induction along the horizontal ray \(x_k=(k,0)\) forces \(\operatorname{Re}C_\omega(x_i,x_j)=\rho(\omega)\) for all \(1\le i,j\le N\).
Substituting this into~\eqref{eq:pair-ceiling} gives \(N^2\rho(\omega)\le N^2\rho(\omega)(1-\rho(\omega))+N\rho(\omega)\), whence \(N\rho(\omega)^2\le\rho(\omega)\) for every \(N\in\bbN\), forcing \(\rho(\omega)=0\).
Applying the particle--hole transformation \(b_x\leftrightarrow b_x^\dagger\) (\(\mu\mapsto-\mu\), \(\rho\mapsto 1-\rho\)) proves \(\rho(\omega)=1\) for \(\mu\ge4t\).

(3) Because \(H_{t,\mu,L}\) commutes with all torus translations and with \(\sum_{x\in\Lambda_L}n_x\), cyclicity of the trace implies that \(\gamma_{t,\mu,\beta,L}\) is torus-translation invariant and \(U(1)\)-symmetric.
Write \(\{E_i\}_{i=1}^{2^{V_L}}\) for the eigenvalues of \(H_{t,\mu,L}\) with minimum \(E_{0,L}=-V_L P_L(t,\mu)\), and set \(\Delta_i=E_i-E_{0,L}\ge0\).
The elementary inequality \(1+(\beta\Delta_i-V_L)\le e^{\beta\Delta_i-V_L}\) gives \(e^{-\beta\Delta_i}(\beta\Delta_i-V_L+1)\le e^{-V_L}\); summing over all \(2^{V_L}\le e^{V_L}\) eigenstates (using \(2\le e\)) and noting \(Z_\beta=\sum_i e^{-\beta\Delta_i}\ge1\) yields \(\sum_i(e^{-\beta\Delta_i}/Z_\beta)\Delta_i\le V_L/\beta\).
Dividing by \(V_L\) proves~\eqref{eq:gibbs-excess}, and any subsequential limit of \(\gamma_{t,\mu,k,k}\) as \(k\to\infty\) provides a \(U(1)\)-symmetric minimizer in \(\MM(t,\mu)\).
\end{proof}

\subsection{Mean clustering of extreme states}\label{sec:clustering}

Let \(\mathcal X\) be a countable site space equipped with a free \(\bbZ^2\)-shift action \((\tau_x)_{x\in\bbZ^2}\) (either the single lattice \(\bbZ^2\) or the two-layer lattice \(\bbZ^2\times\{1,2\}\)), and call a shift-invariant state \(m\) on \(\mathcal X\) ergodic if it is an extreme point (equivalently, satisfies the midpoint criterion) in the compact convex set of all shift-invariant states on \(\mathcal X\).
Note that when \(\mathcal X=\bbZ^2\), every \(\eta\in\EE(t,\mu)\) is ergodic across \(\TT\) as well, because \(e_{t,\mu}\ge-P(t,\mu)\) on \(\TT\) forces both halves of any midpoint decomposition \(\eta=\frac12(u+v)\) (\(u,v\in\TT\)) to lie in \(\MM(t,\mu)\).
For any bounded function \(f\colon\bbZ^2\to\bbC\), define the difference-averaged square Ces\`aro mean at scale \(L\in\bbN\) by
\[
 \mathcal A_L(f)=\frac{1}{V_L^2}\sum_{u,v\in\Lambda_L}f(\tilde v-\tilde u),
\]
where \(\tilde u\in\{0,\dots,L+2\}^2\) denotes the canonical integer representative of \(u\in\Lambda_L\).

\begin{lemma}[Mean clustering of local observables]\label{lem:cluster}
For every ergodic shift-invariant state \(m\) on \(\mathcal X\) and every pair of words \(v,w\) on \(\mathcal X\),
\begin{equation}\label{eq:mean-cluster}
 \lim_{L\to\infty}\mathcal A_L\bigl(x\mapsto m(v\,(\tau_x)_*w)\bigr)=m(v)\,m(w).
\end{equation}
\end{lemma}
\begin{proof}
Fix a word \(v\), a complex scalar \(z\) with \(|z|\le1\), and set \(c=\operatorname{Re}(z\,m(v))\in[-1,1]\).
On the finite support \(S_v\subset\mathcal X\) of \(v\), because \(\|O_{S_v}(v)\|\le1\) gives \(|\operatorname{Re}(z\langle\psi,O_{S_v}(v)\psi\rangle)|\le\|\psi\|^2\), the Hermitian tilt operator
\[
 K_z=\Bigl(1-\frac{c}{2}\Bigr)I+\frac14\bigl(z\,O_{S_v}(v)+\bar z\,O_{S_v}(v)^\dagger\bigr)
\]
is positive semidefinite and satisfies \(\tr(\rho_{S_v}K_z)=1\).
Conditioning \(m\) by \(K_z^{1/2}(\cdot)K_z^{1/2}\) defines a locally consistent state \(m_z\) such that whenever the support of a word \(u\) is disjoint from \(S_v\) (so \(O(u)\) commutes with \(K_z\)),
\[
 m_z(u)=m(u)+\frac14\Bigl[z\bigl(m(v\,u)-m(v)m(u)\bigr)+\bar z\bigl(m(v^\dagger u)-m(v^\dagger)m(u)\bigr)\Bigr],
\]
where \(v^\dagger\) reverses \(v\) and interchanges creation and annihilation operators.
Notice that \(\frac12(m_z(u)+m_{-z}(u))=m(u)\) whenever \(\operatorname{supp}(u)\cap S_v=\varnothing\), while because \(\tau\) acts freely, \(\operatorname{supp}((\tau_x)_*w)\cap S_v\neq\varnothing\) occurs for only finitely many \(x\in\bbZ^2\), contributing \(O(1/V_L)\) to \(\mathcal A_L\).
Since shifting \(x\mapsto x+e_\alpha\) alters \(\mathcal A_L\) by at most \(2/(L+3)\to0\), any subsequential limit \((u_+,u_-)\) of the Ces\`aro-averaged pair \(\bigl(\mathcal A_L(x\mapsto m_z\circ(\tau_x)_*),\,\mathcal A_L(x\mapsto m_{-z}\circ(\tau_x)_*)\bigr)\) consists of two shift-invariant states satisfying \(\frac12(u_++u_-)=m\).
Ergodicity forces \(u_+=u_-=m\), whence \(\lim_{L\to\infty}\mathcal A_L(x\mapsto m_z((\tau_x)_*w))=m(w)\) without passing to subsequences.
Evaluating at \(z=1\) and \(z=\ii\) isolates both linear combinations of \(\mathcal A_L(x\mapsto m(v\,(\tau_x)_*w))-m(v)m(w)\) and its \(v^\dagger\) counterpart, proving~\eqref{eq:mean-cluster}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:window}(1)]
For any \(\omega\in\TT\) and nonempty finite \(F\subset\bbZ^2\), Cauchy--Schwarz on the local density matrix gives \(W_F(\omega)=\omega(B_F^\dagger B_F)\ge|\omega(B_F)|^2=|\omega(b_0)|^2\), so \(\rho_0(\omega)\ge|\omega(b_0)|^2\).
When \(\eta\in\EE(t,\mu)\), applying Lemma~\ref{lem:cluster} on \(\mathcal X=\bbZ^2\) with \(v=b_0^\dagger\) and \(w=b_0\) gives \(W_{\{0,\dots,L+2\}^2}(\eta)=\operatorname{Re}\mathcal A_L(x\mapsto C_\eta(0,x))\to|\eta(b_0)|^2\) as \(L\to\infty\), proving \(\rho_0(\eta)=|\eta(b_0)|^2\) (\eqref{eq:extremal-amp}).
\end{proof}

\subsection{Equal-time folded basis and bond blending}\label{sec:folded-exchange}

Let \(t>0\) and \(\mu\in\mathcal I_t=(-4t,4t)\), and denote by \(\mathcal J(t,\mu)\) the compact convex set of all shift-invariant locally consistent two-layer states \(\varpi\) on \(\bbZ^2\times\{1,2\}\) whose layer marginals \(\varpi_1,\varpi_2\) belong to \(\MM(t,\mu)\).
Because \(e_{t,\mu}(\varpi_1)+e_{t,\mu}(\varpi_2)\ge-2P(t,\mu)\) on all shift-invariant two-layer states, \(\mathcal J(t,\mu)\) is an extreme face of the compact convex set of all shift-invariant two-layer states, so every extreme point of \(\mathcal J(t,\mu)\) is ergodic on \(\bbZ^2\times\{1,2\}\).
With \(I_x=\ii(b_{x,1}^\dagger b_{x,2}-b_{x,2}^\dagger b_{x,1})\), we call \(\varpi\in\mathcal J(t,\mu)\) phase-aligned if \(\operatorname{Im}\varpi(b_{0,1}^\dagger b_{0,2})=0\), equivalently \(\varpi(I_0)=0\); whenever an ergodic joining \(\varpi\in\mathcal J(t,\mu)\) is phase-aligned, Lemma~\ref{lem:cluster} on \(\bbZ^2\times\{1,2\}\) yields
\begin{equation}\label{eq:flux-cluster}
 \lim_{L\to\infty}\mathcal A_L\bigl(x\mapsto \varpi(I_0 I_x)\bigr)=\varpi(I_0)^2=0.
\end{equation}

At each site \(x\), define the local unitary \(U_{\mathrm{rung}}\) on \(\bbC^{\{0,1\}^2}\) mapping the folded rung labels \(\Sigma=\{e,c,s,d\}\) to the two-layer occupation basis \(\{|00\rangle,|10\rangle,|01\rangle,|11\rangle\}\) via Figure~\ref{fig:folded}:
\begin{equation}\label{eq:folded-basis}
 |e\rangle=|00\rangle,\qquad
 |c\rangle=\frac{|10\rangle+|01\rangle}{\sqrt2},\qquad
 |s\rangle=\ii\,\frac{|10\rangle-|01\rangle}{\sqrt2},\qquad
 |d\rangle=|11\rangle.
\end{equation}
On each rung, assign total particle count \(N(e)=0,\ N(c)=N(s)=1,\ N(d)=2\) and \(s\)-parity sign \(\sigma_s(e)=\sigma_s(c)=\sigma_s(d)=+1,\ \sigma_s(s)=-1\), and for a folded configuration \(\sigma\in\Sigma^X\) set \(N_{\mathrm{tot}}(\sigma)=\sum_{x\in X}N(\sigma_x)\) and \(\Pi_s(\sigma)=\prod_{x\in X}\sigma_s(\sigma_x)\in\{\pm1\}\).
Conjugating single-layer annihilation operators and interlayer bilinear operators by \(U_X=\bigotimes_{x\in X}U_{\mathrm{rung},x}\) gives
\begin{equation}\label{eq:folded-ops}
 \begin{aligned}
  U_X^\dagger b_{x,1}U_X&=\frac{1}{\sqrt2}\bigl(P_{x,c}+\ii\,P_{x,s}\bigr),\qquad
  U_X^\dagger b_{x,2}U_X=\frac{1}{\sqrt2}\bigl(P_{x,c}-\ii\,P_{x,s}\bigr),\\
  U_X^\dagger I_x U_X&=|c\rangle\langle s|_x+|s\rangle\langle c|_x,\qquad
  U_X^\dagger(n_{x,1}-n_{x,2})U_X=\ii\bigl(|c\rangle\langle s|_x-|s\rangle\langle c|_x\bigr),
 \end{aligned}
\end{equation}
where \(P_{x,a}=|e\rangle\langle a|_x+|a\rangle\langle d|_x\) (\(a\in\{c,s\}\)) has nonnegative entries \(0\) and \(1\).
Crucially, summing over the two layers cancels the \(\pm\ii\) cross terms identically:
\begin{equation}\label{eq:folded-duplex}
 U_X^\dagger\Bigl(\sum_{j=1,2}b_{x,j}^\dagger b_{y,j}\Bigr)U_X
 =P_{x,c}^\dagger P_{y,c}+P_{x,s}^\dagger P_{y,s},\qquad
 U_X^\dagger(n_{x,1}+n_{x,2})U_X
 =|c\rangle\langle c|_x+|s\rangle\langle s|_x+2|d\rangle\langle d|_x.
\end{equation}
Expanding \(\sum_{a\in\{c,s\}}(P_{x,a}^\dagger P_{y,a}+P_{y,a}^\dagger P_{x,a})\) decomposes each bond's hopping operator into \(8\) real nonnegative particle- and parity-conserving two-site transitions \(u\in\mathcal U_8\) between distinct ordered pairs \(u_-\leftrightarrow u_+\) in \(\Sigma^2\):
\[
 (a,e)\leftrightarrow(e,a),\qquad
 (d,a)\leftrightarrow(a,d),\qquad
 (d,e)\leftrightarrow(a,a),\qquad
 (a,a)\leftrightarrow(e,d)
 \qquad(a\in\{c,s\}).
\]

For any joining \(\varpi\in\mathcal J(t,\mu)\), restrict \(\varpi\) to \(\{0,\dots,L+2\}^2\times\{1,2\}\), fold by \(U_{\Lambda_L}^\dagger\), and average over all \(V_L\) torus translations on \(\Lambda_L\) to obtain a torus-invariant folded density matrix \(\rho_L^{\mathrm{fold}}\) on \(\Sigma^{\Lambda_L}\).
Because a fixed finite window \(W\subset\bbZ^2\) crosses the block seam under only \(O_W(1/(L+3))\) of the \(V_L\) torus shifts, the local marginals of \(\rho_L^{\mathrm{fold}}\) converge to the folded marginals \(\rho_W^{\mathrm{fold}}\) of \(\varpi\) as \(L\to\infty\).
Write \(p_L(\sigma)=\langle\sigma|\rho_L^{\mathrm{fold}}|\sigma\rangle\ge0\) (\(\sum_\sigma p_L(\sigma)=1\)) for its diagonal probability law and \(|\Psi_{\sqrt{p_L}}\rangle=\sum_\sigma\sqrt{p_L(\sigma)}\,|\sigma\rangle\) for the nonnegative comparison vector, which has the same expected total particle number \(\sum_\sigma N_{\mathrm{tot}}(\sigma)p_L(\sigma)\).
For each directed bond \(f=e_{v,\alpha}=(v,v+\pi_L(e_\alpha))\) and move \(u\in\mathcal U_8\), let \(T_{f,u}\) denote the involution on \(\Sigma^{\Lambda_L}\) exchanging \(u_-\leftrightarrow u_+\) on \(f\) while fixing all other configurations, and define
\[
 J_{f,u}(\varrho)=\sum_{\xi\in\Sigma^{\Lambda_L\setminus f}}\operatorname{Re}\langle u_-,\xi|\varrho|u_+,\xi\rangle,\qquad
 J_{f,u}(q)=\sum_{\xi\in\Sigma^{\Lambda_L\setminus f}}\sqrt{q(u_-,\xi)\,q(u_+,\xi)}
\]
for a folded density matrix \(\varrho\) and a probability law \(q\), so that \(J_{f,u}(|\Psi_{\sqrt{q}}\rangle\langle\Psi_{\sqrt{q}}|)=J_{f,u}(q)\) and the folded two-layer energy of \(|\Psi_{\sqrt{q}}\rangle\) is
\[
 -2t\sum_{v\in\Lambda_L}\sum_{\alpha\in\{x,y\}}\sum_{u\in\mathcal U_8}J_{e_{v,\alpha},u}(q)
 -\mu\sum_\sigma N_{\mathrm{tot}}(\sigma)q(\sigma).
\]
By Cauchy--Schwarz on \(\rho_L^{\mathrm{fold}}\succeq0\), every bond-move channel satisfies \(J_{f,u}(p_L)-J_{f,u}(\rho_L^{\mathrm{fold}})\ge0\).
Comparing the two-layer energy of \(\rho_L^{\mathrm{fold}}\) (at most \(-2V_L P(t,\mu)+16t(L+3)\) by~\eqref{eq:seam-bound}) against the ground-state lower bound \(-2V_L P_L(t,\mu)\) on \(|\Psi_{\sqrt{p_L}}\rangle\) bounds the summed gain \(\sum_{v,\alpha,u}(J_{e_{v,\alpha},u}(p_L)-J_{e_{v,\alpha},u}(\rho_L^{\mathrm{fold}}))\) by \(V_L\varepsilon_L\), where
\begin{equation}\label{eq:slack-L}
 \varepsilon_L=\frac{P_L(t,\mu)-P(t,\mu)+8t/(L+3)}{t}\ \xrightarrow[L\to\infty]{}\ 0
\end{equation}
since \(P_L(t,\mu)\to P(t,\mu)\).
By torus translation invariance of \(\rho_L^{\mathrm{fold}}\), the \(V_L\) translates of any fixed \((\alpha,u)\) contribute equally, so every single channel obeys
\[
 0\ \le\ J_{e_{v,\alpha},u}(p_L)-J_{e_{v,\alpha},u}(\rho_L^{\mathrm{fold}})\ \le\ \varepsilon_L.
\]

Factoring \(\rho_L^{\mathrm{fold}}=\sum_i|\psi_i\rangle\langle\psi_i|\), define the unit-ball Gram vectors \(\phi_\sigma\) by \((\phi_\sigma)_i=\psi_i(\sigma)/\sqrt{p_L(\sigma)}\) when \(p_L(\sigma)>0\) and \(\phi_\sigma=0\) when \(p_L(\sigma)=0\) (\(\|\phi_\sigma\|\le1\)).
The phase deviation \(d_L(\sigma,\tau)=1-\operatorname{Re}\langle \phi_\sigma,\phi_\tau\rangle\in[0,2]\) then satisfies
\[
 \sqrt{p_L(\sigma)p_L(\tau)}\,d_L(\sigma,\tau)
 =\sqrt{p_L(\sigma)p_L(\tau)}-\operatorname{Re}\langle\sigma|\rho_L^{\mathrm{fold}}|\tau\rangle,
 \qquad
 d_L(\sigma,\upsilon)\ \le\ 2\bigl(d_L(\sigma,\tau)+d_L(\tau,\upsilon)\bigr)
\]
for all \(\sigma,\tau,\upsilon\in\Sigma^{\Lambda_L}\) (the second inequality following from \(\|\phi_\sigma-2\phi_\tau+\phi_\upsilon\|^2\ge0\)).

\begin{lemma}[Disjoint-bond blending and exchange propagation]\label{lem:comparison}
Let \(t>0\), \(\mu\in\mathcal I_t\), and \(\varpi\in\mathcal J(t,\mu)\).
For every bond \(e_{y,\alpha}\) on \(\Lambda_L\), every move \(u\in\mathcal U_8\) with involution \(T=T_{e_{y,\alpha},u}\), every \(\delta\in[0,1/2]\), and every test function \(k\colon\Sigma^{\Lambda_L}\to[0,2]\), the diagonal law \(p_L\) of \(\rho_L^{\mathrm{fold}}\) satisfies
\begin{equation}\label{eq:blend-bound}
 \frac{\delta}{2}\sum_\sigma p_L(\sigma)k(\sigma)
 \ \le\ \sum_\sigma\sqrt{p_L(\sigma)p_L(T\sigma)}\,k(\sigma)+258\delta^2+16\varepsilon_L.
\end{equation}
Consequently, along any sequence of single-move involutions \(T_L=T_{e_{y_L,\alpha},u}\), any sequence of test functions \(k_L\colon\Sigma^{\Lambda_L}\to[0,2]\) with \(\sum_\sigma p_L(\sigma)k_L(\sigma)\to0\) also satisfies \(\sum_\sigma p_L(\sigma)k_L(T_L\sigma)\to0\).
Moreover, \(\sum_\sigma p_L(\sigma)d_L(\sigma,T_L\sigma)\to0\), and both properties remain valid under any finite composition of bond moves.
\end{lemma}
\begin{proof}
For \(\lambda=\delta^2\in[0,1/4]\), blending \(p_L\mapsto p_L^{(\lambda)}=(1-\lambda)p_L+\lambda(p_L\circ T)\) on a single bond \(f=e_{y,\alpha}\) preserves expected particle number, changes \(J_{f,u}\) by \(\Delta_{f,u}(\lambda):=J_{f,u}(p_L^{(\lambda)})-J_{f,u}(p_L)\ge0\) (concavity of \((a,b)\mapsto\sqrt{ab}\)), does not decrease \(J_{g,u'}\) on any vertex-disjoint bond \(g\), and decreases \(J_{g,u'}\) on an overlapping bond \(g\) by at most \(\lambda\,c(f,g)\), where \(c(f,g)\in\{0,1,2\}\) counts shared endpoints.
Choose a maximal family \(S\subset\Lambda_L\) of origins giving pairwise vertex-disjoint direction-\(\alpha\) bonds; since \(\sum_{z\in\Lambda_L}c(e_{v,\alpha},e_{z,\beta})=4\) for each \(\beta\in\{x,y\}\), one has \(|S|\ge V_L/4\).
Because involutions on pairwise disjoint bonds act on disjoint coordinate pairs, their \(\lambda\)-blends commute: placing any bond of \(S\) first shows that the combined \(|S|\)-bond blend increases \(J_{e_{z,\alpha},u}\) on each \(z\in S\) by at least \(\Delta_{e_{y,\alpha},u}(\lambda)\), while the total loss over the remaining channels across \(\Lambda_L\) is at most \(|S|\cdot(4\times2\times8)\lambda=64|S|\lambda\).
Comparing against the total hopping slack \(V_L\varepsilon_L\le 4|S|\varepsilon_L\) and dividing by \(|S|>0\) yields \(\Delta_{e_{y,\alpha},u}(\delta^2)\le 64\delta^2+4\varepsilon_L\).

Write \(w(\sigma)=\sqrt{p_L(\sigma)p_L(T\sigma)}\) and \(v(\sigma)=\sqrt{p_L^{(\delta^2)}(\sigma)p_L^{(\delta^2)}(T\sigma)}\).
For \(\delta\in[0,1/2]\), \(p_L^{(\delta^2)}(\sigma)\ge\frac34 p_L(\sigma)\ge\frac14 p_L(\sigma)\) and \(p_L^{(\delta^2)}(T\sigma)\ge\delta^2 p_L(\sigma)\) give \(v(\sigma)\ge\frac{\delta}{2}p_L(\sigma)\), while concavity gives \(v(\sigma)\ge(1-\delta^2)w(\sigma)\).
For \(0\le k(\sigma)\le2\), combining \(\frac{\delta}{2}p_L(\sigma)k(\sigma)\le v(\sigma)k(\sigma)\) with \((2-k(\sigma))(v(\sigma)-(1-\delta^2)w(\sigma))\ge0\) yields
\[
 \frac{\delta}{2}p_L(\sigma)k(\sigma)\ \le\ w(\sigma)k(\sigma)+2\bigl(v(\sigma)-w(\sigma)\bigr)+2\delta^2 w(\sigma).
\]
Configurations fixed by \(T\) satisfy \(v(\sigma)=w(\sigma)\), whereas active configurations pair up as \((u_-,\xi)\) and \((u_+,\xi)\) to give \(\sum_\sigma(v(\sigma)-w(\sigma))=2\Delta_{e_{y,\alpha},u}(\delta^2)\le 128\delta^2+8\varepsilon_L\); using \(\sum_\sigma w(\sigma)\le1\) gives \(2(128\delta^2+8\varepsilon_L)+2\delta^2=258\delta^2+16\varepsilon_L\), proving~\eqref{eq:blend-bound}.

Sending \(L\to\infty\) (\(\varepsilon_L\to0\)) first and \(\delta\downarrow0\) second shows that \(\sum_\sigma w(\sigma)k_L(\sigma)\to0\) implies \(\sum_\sigma p_L(\sigma)k_L(\sigma)\to0\).
Combining Cauchy--Schwarz \(\sum_\sigma w(\sigma)(k_L\circ T_L)(\sigma)=\sum_\sigma w(\sigma)k_L(\sigma)\le\sqrt{2\sum_\sigma p_L(\sigma)k_L(\sigma)}\) with the active-pair identity
\[
 \sum_\sigma w(\sigma)d_L(\sigma,T_L\sigma)
 =2\bigl(J_{e_{y_L,\alpha},u}(p_L)-J_{e_{y_L,\alpha},u}(\rho_L^{\mathrm{fold}})\bigr)
 \ \le\ 2\varepsilon_L\ \xrightarrow[L\to\infty]{}\ 0
\]
and \(d_L(\sigma,\upsilon)\le 2(d_L(\sigma,\tau)+d_L(\tau,\upsilon))\) propagates both properties along arbitrary finite products of moves.
\end{proof}

\subsection{Plaquette connectivity and neutral agreement}\label{sec:parity-agree}

Call a rung symbol in \(\Sigma=\{e,c,s,d\}\) blank if it belongs to \(\{e,d\}\) (acting as a sliding tile that swaps freely with any neighbor), and call a finite-window configuration \(\sigma\in\Sigma^W\) mobile if at least one site of \(W\) carries a blank symbol.

\begin{lemma}[Plaquette connectivity and parity-sector amplitudes]\label{lem:sectors}
Let \(t>0\), \(\mu\in\mathcal I_t\), and let \(\varpi\in\mathcal J(t,\mu)\) be an ergodic joining on \(\bbZ^2\times\{1,2\}\).
On every finite subset \(X\subset\bbZ^2\), let \(\rho_X^{\mathrm{fold}}\) denote the folded marginal density matrix of \(\varpi\) on \(\Sigma^X\), and along a subsequence \(L_k\to\infty\) let \(g\) denote a local weak limit of the nonnegative comparison states \(|\Psi_{\sqrt{p_{L_k}}}\rangle\langle\Psi_{\sqrt{p_{L_k}}}|\).
Then for all \(\sigma,\tau\in\Sigma^X\) satisfying \(N_{\mathrm{tot}}(\sigma)=N_{\mathrm{tot}}(\tau)\):
\begin{enumerate}
\item If \(\Pi_s(\sigma)=\Pi_s(\tau)\), then \(\operatorname{Re}\langle\sigma|\rho_X^{\mathrm{fold}}|\tau\rangle=\langle\sigma|g_X|\tau\rangle\ge0\).
\item If in addition \(\varpi\) is phase-aligned (\(\varpi(I_0)=0\)) and \(\Pi_s(\sigma)\neq\Pi_s(\tau)\), then \(\langle\sigma|\rho_X^{\mathrm{fold}}|\tau\rangle=0\).
\end{enumerate}
\end{lemma}
\begin{proof}
First consider any translated square grid \(W=x_0+\{0,\dots,m+1\}^2\subset\bbZ^2\) (\(x_0\in\bbZ^2,\ m\in\bbN\)).
Across any nearest-neighbor bond of \(W\), a blank symbol swaps with any symbol in \(1\) or \(2\) moves from \(\mathcal U_8\) (\((e,a)\leftrightarrow(a,e)\), \((d,a)\leftrightarrow(a,d)\), and \((d,e)\leftrightarrow(c,c)\leftrightarrow(e,d)\)).
For any adjacent pair \(\{x,y\}\subset W\), choose a parallel adjacent pair \(\{z,w\}\subset W\) forming a \(2\times2\) plaquette \((x,y,w,z)\); when \(z\) carries a blank, sliding that blank around \(z\to x\to y\to w\to z\) executes the \(3\)-cycle \((x,y,w)\mapsto(\sigma_y,\sigma_w,\sigma_x)\) while restoring \(\sigma_z\).
To transpose \(x\) and \(y\): if \(\sigma_x\) or \(\sigma_y\) is blank, swap \((x,y)\) directly; if \(\sigma_w\) is blank, apply the \(3\)-cycle once and swap \((y,w)\); if \(\sigma_x=\sigma_y\), no move is required; otherwise \(\sigma_x,\sigma_y,\sigma_w\in\{c,s\}\) with \(\sigma_x\neq\sigma_y\), so \(\sigma_w\) matches either \(\sigma_x\) or \(\sigma_y\), and either the \(3\)-cycle or its inverse transposes \((x,y)\) while fixing \(w\) and \(z\).

For a general mobile configuration on \(W\), since \(W\setminus\{x,y\}\) is connected, routing any distant blank along \(W\setminus\{x,y\}\) to \(z\), transposing \((x,y)\), and reversing the blank path transposes any nearest-neighbor pair \((x,y)\), generating all site permutations of \(W\).
Bringing pairs of identical non-blank symbols adjacent and applying \((c,c)\to(e,d)\) or \((s,s)\to(e,d)\) reduces every mobile configuration on \(W\) to a canonical form containing at most one \(c\) and at most one \(s\), uniquely determined by \((N_{\mathrm{tot}},\Pi_s)\).
Thus any two mobile configurations \(a,b\in\Sigma^W\) sharing \((N_{\mathrm{tot}},\Pi_s)\) are connected by a finite \(\mathcal U_8\)-walk acting inside \(W\).
Writing \(p_{L,a}(\xi)=p_L(a,\xi)\) (\(\xi\in\Sigma^{\Lambda_L\setminus W}\)), Cauchy--Schwarz and \(d_L\le2\) give
\[
 \sum_\xi\sqrt{p_{L,a}(\xi)p_{L,b}(\xi)}\,d_L\bigl((a,\xi),(b,\xi)\bigr)
 \ \le\ \biggl(2\sum_\xi p_{L,a}(\xi)d_L\bigl((a,\xi),(b,\xi)\bigr)\biggr)^{1/2}
 \ \xrightarrow[L\to\infty]{}\ 0
\]
by Lemma~\ref{lem:comparison}, proving \(\operatorname{Re}\langle a|\rho_W^{\mathrm{fold}}|b\rangle=\langle a|g_W|b\rangle\).

To remove mobility and pass to an arbitrary finite subset \(X\subset\bbZ^2\), note from Lemma~\ref{lem:interior-gibbs}(1) that \(2t\sum_\alpha\operatorname{Re}C_{\varpi_1}(0,e_\alpha)=P(t,\mu)-\mu\rho(\varpi_1)>0\).
Because every move in \(\mathcal U_8\) has \(e\) or \(d\) at one of its endpoints, at least one blank symbol \(b_\star\in\{e,d\}\) has strictly positive single-site probability \(p_\star=\langle b_\star|\rho_{\{0\}}^{\mathrm{fold}}|b_\star\rangle>0\).
On even-sector pairs (\(\Pi_s(\sigma)=\Pi_s(\tau)\)), the nonnegative residual \(R_X(\sigma,\tau)=\langle\sigma|g_X|\tau\rangle-\operatorname{Re}\langle\sigma|\rho_X^{\mathrm{fold}}|\tau\rangle\ge0\) satisfies the universal bound \(R_X(\sigma,\tau)\le M(\langle\sigma|\rho_X^{\mathrm{fold}}|\sigma\rangle+\langle\tau|\rho_X^{\mathrm{fold}}|\tau\rangle)\) across all finite \(X\subset\bbZ^2\) at \(M=1\).
For any \(z\notin X\), embedding \(X\cup\{z\}\) into a translated square grid \(W\) makes every \(W\)-extension with \(\sigma_z=b_\star\) mobile (so its \(W\)-residual vanishes), while summing the \(\sigma_z\neq b_\star\) extensions back to \(X\cup\{z\}\) bounds \(R_X(\sigma,\tau)\) by \(M\) times the probability of \(\{\sigma|_X,\sigma_z\neq b_\star\}\) plus that of \(\{\tau|_X,\sigma_z\neq b_\star\}\).
Averaging \(z\) via \(\mathcal A_L\) and applying Lemma~\ref{lem:cluster} to the diagonal projections replaces \(M\) by \(M(1-p_\star)\) across all finite \(X\); iterating \(k\to\infty\) gives \((1-p_\star)^k\to0\), proving (1).

Now assume \(\varpi(I_0)=0\) and set \(F_x=U_X^\dagger I_x U_X=|c\rangle\langle s|_x+|s\rangle\langle c|_x\).
For \(x=y\), \(F_x^2=|c\rangle\langle c|_x+|s\rangle\langle s|_x\) is diagonal (where \(\rho^{\mathrm{fold}}\) and \(g\) have identical probabilities), while for \(x\neq y\) all four transitions of \(F_x F_y\) (\(|cc\rangle\leftrightarrow|ss\rangle\) and \(|cs\rangle\leftrightarrow|sc\rangle\)) change the \(s\)-count by \(0\) or \(\pm2\) and hence preserve \(\Pi_s\).
By part (1) and~\eqref{eq:flux-cluster}, Cauchy--Schwarz (nonnegativity of the variance of \(V_L^{-1}\sum_{x\in\{0,\dots,L+2\}^2}F_x\) in \(g\)) yields
\[
 0\ \le\ \bigl(2\langle s|g_{\{0\}}|c\rangle\bigr)^2
 \ \le\ \mathcal A_L\bigl(x\mapsto\langle F_0 F_x\rangle_g\bigr)
 =\mathcal A_L\bigl(x\mapsto \varpi(I_0 I_x)\bigr)\ \xrightarrow[L\to\infty]{}\ 0,
\]
forcing \(\langle s|g_{\{0\}}|c\rangle=0\).

For any mobile odd-sector pair \(a,b\in\Sigma^W\) on a translated square \(W\) (\(N_{\mathrm{tot}}(a)=N_{\mathrm{tot}}(b)\), \(\Pi_s(a)=-\Pi_s(b)\)), assume \(\Pi_s(a)=-1\) (exchanging \(a,b\) if needed), pick a site \(x_0\in W\) with \(a_{x_0}=s\), and replace \(a_{x_0}\) by \(c\) to form \(a'\in\Sigma^W\).
Entrywise nonnegativity of \(g\) gives \(0\le\langle a|g_W|a'\rangle\le\langle s|g_{\{x_0\}}|c\rangle=0\), so \(A_{L_k}(a,a'):=\sum_\xi\sqrt{p_{L_k,a}(\xi)p_{L_k,a'}(\xi)}\to0\).
Setting \(E_L=\{\xi\in\Sigma^{\Lambda_L\setminus W} : p_{L,a'}(\xi)\le p_{L,a}(\xi)\}\), one has \(\sum_{\xi\in E_L}p_{L,a'}(\xi)+\sum_{\xi\notin E_L}p_{L,a}(\xi)\le A_L(a,a')\).
Because \(a'\) remains mobile on \(W\) with \(N_{\mathrm{tot}}(a')=N_{\mathrm{tot}}(b)\) and \(\Pi_s(a')=\Pi_s(b)\), a finite \(\mathcal U_8\)-walk inside \(W\) connects \((a',\xi)\mapsto(b,\xi)\), so Lemma~\ref{lem:comparison} applied to \(\mathbf 1_{\sigma|_W=a',\,\sigma|_{\Lambda_L\setminus W}\in E_L}\) yields \(\sum_{\xi\in E_{L_k}}p_{L_k,b}(\xi)\to0\).
By Cauchy--Schwarz on \(E_L\) and \(E_L^c\),
\[
 A_{L_k}(a,b)
 \ \le\ \biggl(\sum_{\xi\in E_{L_k}}p_{L_k,b}(\xi)\biggr)^{1/2}
      +\biggl(\sum_{\xi\notin E_{L_k}}p_{L_k,a}(\xi)\biggr)^{1/2}
 \ \xrightarrow[k\to\infty]{}\ 0,
\]
giving \(\langle a|g_W|b\rangle=0\) for all mobile odd-sector pairs on \(W\).
The same \((1-p_\star)^k\to0\) auxiliary-site contraction transfers \(\langle\sigma|g_X|\tau\rangle=0\) to every finite \(X\subset\bbZ^2\), and \(|\langle\sigma|\rho_X^{\mathrm{fold}}|\tau\rangle|\le\langle\sigma|g_X|\tau\rangle\) proves (2).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:eos}(1)--(2) and the longitudinal bound~\eqref{eq:intro-z}]
Theorem~\ref{thm:eos}(1) and the interior density statements of Theorem~\ref{thm:eos}(2) were proved in Section~\ref{sec:thermo-prelim} and Lemmas~\ref{lem:box-sym}--\ref{lem:interior-gibbs}.
Let \(t>0\) and \(\mu\in\mathcal I_t\), and suppose toward a contradiction that \(\omega^{(1)},\omega^{(2)}\in\MM(t,\mu)\) satisfy \(\Delta_w=\omega^{(1)}(w)-\omega^{(2)}(w)\neq0\) for some neutral word \(w\) (\(q(w)=0\)) supported on a finite set \(X\subset\bbZ^2\).
Maximizing \(\operatorname{Re}(\overline{\Delta_w}(\varpi_1(w)-\varpi_2(w)))\) over \(\mathcal J(t,\mu)\) (where \(\omega^{(1)}\otimes\omega^{(2)}\in\mathcal J(t,\mu)\) achieves \(|\Delta_w|^2>0\)) and choosing an extreme point of the maximizing face by the Krein--Milman theorem yields an ergodic joining \(\varpi\in\mathcal J(t,\mu)\) with \(\varpi_1(w)\neq\varpi_2(w)\); rotating layer \(2\) alone by a uniform phase \(|\zeta|=1\) preserves \(\mathcal J(t,\mu)\), ergodicity, and \(\varpi_1(w)-\varpi_2(w)\) (since \(q(w)=0\)), allowing us to make \(\varpi\) phase-aligned (\(\varpi(I_0)=0\)).

In the folded basis~\eqref{eq:folded-ops}, conjugation by the diagonal parity operator \(\sigma\mapsto\Pi_s(\sigma)\) flips \(+\ii P_{x,s}\leftrightarrow-\ii P_{x,s}\), intertwining \(A_1=U_X^\dagger O_{X,1}(w)U_X\) with \(A_2=U_X^\dagger O_{X,2}(w)U_X\) via \(\Pi_s(\sigma)(A_1)_{\sigma,\tau}=(A_2)_{\sigma,\tau}\Pi_s(\tau)\).
Because \(q(w)=0\), both \(A_1\) and \(A_2\) vanish when \(N_{\mathrm{tot}}(\sigma)\neq N_{\mathrm{tot}}(\tau)\); when \(N_{\mathrm{tot}}(\sigma)=N_{\mathrm{tot}}(\tau)\), \((A_1)_{\sigma,\tau}=(A_2)_{\sigma,\tau}\) holds if \(\Pi_s(\sigma)=\Pi_s(\tau)\), whereas Lemma~\ref{lem:sectors}(2) gives \(\langle\tau|\rho_X^{\mathrm{fold}}|\sigma\rangle=0\) if \(\Pi_s(\sigma)\neq\Pi_s(\tau)\).
Hence \(\varpi_1(w)-\varpi_2(w)=\tr(\rho_X^{\mathrm{fold}}(A_1-A_2))=0\), a contradiction, proving \(\omega^{(1)}(w)=\omega^{(2)}(w)\) across all \(\omega^{(1)},\omega^{(2)}\in\MM(t,\mu)\).

If uniform convergence over finite-box ground vectors failed for some neutral word \(w\) and \(\varepsilon>0\), extracting a bulk subsequential limit from counterexample ground vectors \(\psi_{L_k}\) via Lemma~\ref{lem:box-sym} would produce a state in \(\BB(t,\mu)\subseteq\MM(t,\mu)\) differing from \(\omega(w)\) by at least \(\varepsilon\), a contradiction.
Furthermore, any two \(U(1)\)-symmetric minimizers agree on neutral words and vanish on charged words, so \(\MM(t,\mu)\) contains a unique symmetric minimizer \(\omega_{\mathrm{sym}}\).
By Lemma~\ref{lem:interior-gibbs}(3) and compactness, every subsequential limit of \(\gamma_{t,\mu,\beta,L}\) as \((\beta,L)\to(\infty,\infty)\) equals \(\omega_{\mathrm{sym}}\), proving full joint convergence; at each fixed \(L\), \(\lim_{\beta\to\infty}\gamma_{t,\mu,\beta,L}=g_L\) exists as the normalized trace over the ground-state subspace of \(H_{t,\mu,L}\), and choosing \(\beta_L\ge L\) large enough that \(|\gamma_{t,\mu,\beta_L,L}(w)-g_L(w)|<1/(L+1)\) gives \(\lim_{L\to\infty}g_L(w)=\omega_{\mathrm{sym}}(w)\).

Finally, for any \(\omega\in\MM(t,\mu)\), spatial inversion \(x\mapsto-x\) and coordinate swap \((x_1,x_2)\mapsto(x_2,x_1)\) preserve \(\MM(t,\mu)\), so neutral uniqueness yields \(C_\omega(0,x)=C_\omega(0,-x)=\overline{C_\omega(0,x)}\in\bbR\) for all \(x\in\bbZ^2\) and \(C_\omega(0,e_y)=C_\omega(0,e_x)=G(\omega)\), whence \(P(t,\mu)=4tG(\omega)+\mu\rho(\omega)\) and \(G(\omega)>0\).
To prove~\eqref{eq:intro-z} for \(x\neq0\), observe from~\eqref{eq:folded-ops} that on \(\{0,x\}\),
\[
 U_{\{0,x\}}^\dagger\bigl(I_0 I_x+(n_{0,1}-n_{0,2})(n_{x,1}-n_{x,2})\bigr)U_{\{0,x\}}
 =2\bigl(|c,s\rangle\langle s,c|+|s,c\rangle\langle c,s|\bigr).
\]
Both configurations \((c,s)\) and \((s,c)\) on \(\{0,x\}\) have \(N_{\mathrm{tot}}=2\) and the same \(s\)-parity \(\Pi_s(c,s)=\Pi_s(s,c)=-1\).
Minimizing the continuous affine functional \(\varpi\mapsto\operatorname{Re}\langle c,s|\rho_{\{0,x\}}^{\mathrm{fold}}|s,c\rangle\) over \(\mathcal J(t,\mu)\) and selecting an extreme point of the minimizing face by the Krein--Milman theorem yields an ergodic joining \(\varpi_\star\in\mathcal J(t,\mu)\).
Applying Lemma~\ref{lem:sectors}(1) to \(\varpi_\star\) gives \(\operatorname{Re}\langle c,s|\rho_{\{0,x\}}^{\mathrm{fold}}|s,c\rangle=\langle c,s|g_{\{0,x\}}|s,c\rangle\ge0\), so \(\operatorname{Re}\langle c,s|\rho_{\{0,x\}}^{\mathrm{fold}}|s,c\rangle\ge0\) holds across all \(\mathcal J(t,\mu)\).
Evaluating on the product joining \(\omega_{\mathrm{sym}}\otimes\omega_{\mathrm{sym}}\in\mathcal J(t,\mu)\), where \(\omega_{\mathrm{sym}}(b_0^\dagger b_x^\dagger)=\omega_{\mathrm{sym}}(b_0 b_x)=0\) by \(U(1)\) symmetry and \(|\omega_{\mathrm{sym}}(b_0^\dagger b_x)|^2=C_{\omega_{\mathrm{sym}}}(0,x)^2\) by reality, yields \(2C_{\omega_{\mathrm{sym}}}(0,x)^2+2(\langle n_0 n_x\rangle_{\omega_{\mathrm{sym}}}-\rho^2)\ge0\).
Rewriting \(1-4\rho+4\langle n_0 n_x\rangle=\langle(1-2n_0)(1-2n_x)\rangle\) and transferring all three neutral expectations from \(\omega_{\mathrm{sym}}\) to \(\omega\) gives~\eqref{eq:intro-z}.
\end{proof}

\section{Infrared Bound and Pointwise Condensation}\label{sec:infrared}

Because the uniform chemical potential breaks the particle--hole reflection positivity used at half filling when \(\mu\neq0\), we derive our infrared and optical inequalities from a second-variation principle in the folded two-copy basis~\eqref{eq:folded-basis}, twisting the two nonnegative hopping channels \(P_{x,c}\) and \(P_{x,s}\) by independent Peierls phases.
We formulate this variation in the presence of an optional nonnegative in-plane symmetry-breaking field \(h\ge0\) so that it serves both the zero-field cubic infrared bound of this section (\(h=0\)) and the symmetry-breaking optical selection of Section~\ref{sec:opt} (\(h_k=1/(k+1)\downarrow0\)).

\subsection{Folded Peierls variation}\label{sec:variation}

For \(h\ge0\), consider on \(\Lambda_L\) the symmetry-breaking Hamiltonian
\begin{equation}\label{eq:H-field}
 H_{t,\mu,h,L}=H_{t,\mu,L}-h\sum_{v\in\Lambda_L}(b_v+b_v^\dagger),
\end{equation}
and suppose \(\psi\in\mathcal H_L\) is a translation-invariant normalized ground vector of \(H_{t,\mu,h,L}\) with ground energy \(E\) (\(\widehat H_{h,L}=H_{t,\mu,h,L}-EI\succeq0\), \(\widehat H_{h,L}\psi=0\); at \(h=0\) and \(t>0\) every normalized ground vector is automatically translation-invariant by Lemma~\ref{lem:box-sym}, whereas for \(h>0\) translation-averaging \(|\psi_{\min}|\) provides such a vector).
On the two-copy Hilbert space \(\mathcal H_L\otimes\mathcal H_L\), write \(\mathcal L_2(A)=A\otimes I+I\otimes A\) for the additive two-copy lift and define along axis \(\alpha\in\{x,y\}\) the interlayer crossover hopping and auxiliary current
\[
 C_{x,y}^{\times}=b_{x,1}^\dagger b_{y,2}+b_{x,2}^\dagger b_{y,1},\qquad
 J_{\alpha,L}^{\mathrm{aux}}=\ii t\sum_{v\in\Lambda_L}
  \bigl(C_{v,v+\pi_L(e_\alpha)}^{\times}-(C_{v,v+\pi_L(e_\alpha)}^{\times})^\dagger\bigr).
\]

\begin{lemma}[Master two-copy current inequality]\label{lem:master-var}
Let \(t\ge0\), \(\mu\in\bbR\), \(h\ge0\), and let \(\psi\in\mathcal H_L\) be a translation-invariant normalized ground vector of \(H_{t,\mu,h,L}\) with energy \(E\), nearest-neighbor hopping \(G_{\alpha,L}=\operatorname{Re}\langle\psi,b_0^\dagger b_{\pi_L(e_\alpha)}\psi\rangle\), and one-point amplitude \(m_L=\langle\psi,b_0\psi\rangle\).
For all \(a,d\in\bbR\) and every two-copy vector \(v\in\mathcal H_L\otimes\mathcal H_L\),
\begin{equation}\label{eq:master-var}
 \begin{aligned}
 &2\Bigl(a\,\operatorname{Re}\bigl\langle v,\mathcal L_2(J_{\alpha,L})(\psi\otimes\psi)\bigr\rangle
  +d\,\operatorname{Re}\bigl\langle v,J_{\alpha,L}^{\mathrm{aux}}(\psi\otimes\psi)\bigr\rangle\Bigr)
  -\bigl\langle v,\mathcal L_2(\widehat H_{h,L})v\bigr\rangle\\
 &\qquad\le\ 2tV_L\Bigl((a^2+d^2)G_{\alpha,L}+2ad\,|m_L|^2\Bigr).
 \end{aligned}
\end{equation}
In particular:
\begin{enumerate}
\item Setting \(h=0\), \(a=0\), and \(d=1\) (with \(G_{\alpha,L}=G_L=G(\omega_{L,\psi})\) for \(t>0\)) gives for every \(v\in\mathcal H_L\otimes\mathcal H_L\)
\begin{equation}\label{eq:aux-var}
 2\,\operatorname{Re}\bigl\langle v,J_{\alpha,L}^{\mathrm{aux}}(\psi\otimes\psi)\bigr\rangle
 -\bigl\langle v,\mathcal L_2(\widehat H_{0,L})v\bigr\rangle
 \ \le\ 2tV_L G_L.
\end{equation}
\item Setting \(a=1\), leaving \(d\in\bbR\) and \(h\ge0\) arbitrary, and testing on \(v=\chi\otimes\psi+\psi\otimes\chi\) for any single-copy vector \(\chi\in\mathcal H_L\) orthogonal to \(\psi\) (\(\langle\chi,\psi\rangle=0\)) gives
\begin{equation}\label{eq:opt-var}
 2\,\operatorname{Re}\langle\chi,J_{\alpha,L}\psi\rangle
 -\langle\chi,\widehat H_{h,L}\chi\rangle
 \ \le\ tV_L\Bigl((1+d^2)G_{\alpha,L}+2d\,|m_L|^2\Bigr).
\end{equation}
\end{enumerate}
\end{lemma}
\begin{proof}
Set \(\beta(s)=\frac12(1+|s|)s^2\).
For any fixed \(q\in\bbR\), once \(|s|<1\) and \(|s|q^2<1\), one has \(\beta(s)q^2\le s^2 q^2\), so \((\beta(s)q^2)^2\le(|s|q^2)\,|s|s^2 q^2\le|s|s^2 q^2\) and \((1-\beta(s)q^2)^2+s^2 q^2=1-|s|s^2 q^2+(\beta(s)q^2)^2\le1\); hence the complex phase approximation \(\Phi_q(s)=1+\ii sq-\beta(s)q^2\) lies inside the closed unit disk.
Whenever an operator \(A\) on the folded basis \(\Sigma^{\Lambda_L}\) has real nonnegative matrix entries, \(\operatorname{Re}(\Phi_q(s)\langle u,Au\rangle)\le|\langle u,Au\rangle|\le\operatorname{Re}\langle|u|,A|u|\rangle\), i.e.,
\[
 \operatorname{Re}\langle|u|,-A|u|\rangle\ \le\ \operatorname{Re}\langle u,-Au\rangle-s\,\operatorname{Re}\langle u,\ii q Au\rangle+\beta(s)q^2\operatorname{Re}\langle u,Au\rangle.
\]
Under the folding unitary \(U_{\Lambda_L}\) of~\eqref{eq:folded-ops}--\eqref{eq:folded-duplex}, \(U_{\Lambda_L}^\dagger C_{x,y}^{\times}U_{\Lambda_L}=P_{x,c}^\dagger P_{y,c}-P_{x,s}^\dagger P_{y,s}\), so
\[
 U_{\Lambda_L}^\dagger\bigl(a\,\mathcal L_2(b_x^\dagger b_y)+d\,C_{x,y}^{\times}\bigr)U_{\Lambda_L}
 =(a+d)P_{x,c}^\dagger P_{y,c}+(a-d)P_{x,s}^\dagger P_{y,s},
\]
a linear combination of two entrywise-nonnegative operators carrying independent phase charges \(q_\pm=a\pm d\) (with conjugate charges \(-q_\pm\) on the reversed bond).
Crucially, the in-plane symmetry-breaking term also folds into an entrywise-nonpositive operator because summing~\eqref{eq:folded-ops} over both layers cancels \(\pm\ii P_{x,s}\): \(U_{\Lambda_L}^\dagger\mathcal L_2(b_x)U_{\Lambda_L}=\sqrt2\,P_{x,c}\), so \(-h\mathcal L_2(b_x+b_x^\dagger)\) (\(h\ge0\)) is entrywise nonpositive in the folded basis (\(q=0\)), while the chemical potential and \(-E\,\mathcal L_2(I)\) are purely diagonal in \(\Sigma^{\Lambda_L}\).

For any two-copy vector \(w\), setting \(u=U_{\Lambda_L}^\dagger w\) and using \(\langle U_{\Lambda_L}|u|,\mathcal L_2(\widehat H_{h,L})U_{\Lambda_L}|u|\rangle\ge0\) yields for all sufficiently small \(s\in\bbR\)
\[
 \bigl\langle w,\mathcal L_2(\widehat H_{h,L})w\bigr\rangle
 -s\,\bigl\langle w,(a\mathcal L_2(J_{\alpha,L})+d J_{\alpha,L}^{\mathrm{aux}})w\bigr\rangle
 +\beta(s)\,\langle w,D_{a,d}w\rangle\ \ge\ 0,
\]
where
\[
 D_{a,d}=t\sum_{v\in\Lambda_L}\Bigl[(a^2+d^2)\mathcal L_2\bigl(b_v^\dagger b_{v+\pi_L(e_\alpha)}+\mathrm{h.c.}\bigr)
 +2ad\bigl(C_{v,v+\pi_L(e_\alpha)}^{\times}+\mathrm{h.c.}\bigr)\Bigr]
\]
evaluates on \(\psi\otimes\psi\) to \(4tV_L[(a^2+d^2)G_{\alpha,L}+2ad\,|m_L|^2]\).
Substituting \(w=\psi\otimes\psi\pm sv\) (using \(\mathcal L_2(\widehat H_{h,L})(\psi\otimes\psi)=0\)), adding the \(+s\) and \(-s\) inequalities to cancel odd terms, dividing by \(2s^2>0\), and sending \(s\downarrow0\) (\(\beta(s)/s^2\to1/2\)) proves~\eqref{eq:master-var}.

Specialization (1) is immediate.
For (2), on \(v=\chi\otimes\psi+\psi\otimes\chi\) with \(\langle\chi,\psi\rangle=0\), one has \(\langle v,\mathcal L_2(J_{\alpha,L})(\psi\otimes\psi)\rangle=2\langle\chi,J_{\alpha,L}\psi\rangle\) and \(\langle v,\mathcal L_2(\widehat H_{h,L})v\rangle=2\langle\chi,\widehat H_{h,L}\chi\rangle\), while on each bond \((x,x+\pi_L(e_\alpha))\) the cross expectation \(\langle v,(C_{x,x+\pi_L(e_\alpha)}^{\times}-\mathrm{h.c.})(\psi\otimes\psi)\rangle\) equals \(2(f(x)-f(x+\pi_L(e_\alpha)))\) for \(f(x)=\langle\chi,b_x^\dagger\psi\rangle m_L-\langle\chi,b_x\psi\rangle\overline{m_L}\), telescoping identically to \(0\) when summed over \(x\in\Lambda_L\); dividing by \(2\) gives~\eqref{eq:opt-var}.
\end{proof}

\subsection{Cubic infrared inequality}\label{sec:cubic-ir}

Because \(H_{t,\mu,L}\) commutes with \(\sum_{x\in\Lambda_L}n_x\), every finite torus admits a normalized ground vector \(\psi\) of definite particle number.
Moreover, particle--hole conjugation \(\sigma\mapsto 1-\sigma\) shifts the energy of a translation-invariant unit vector by \(V_L\mu(2\rho_L(\psi)-1)\); when \(t>0\) and \(\mu\le0\), if \(\rho_L(\psi)>1/2\) then the particle--hole conjugate also minimizes \(H_{t,\mu,L}\) with density \(1-\rho_L(\psi)<1/2\), so every torus \(\Lambda_L\) admits a definite-number normalized ground vector \(\psi\) satisfying \(\rho_L=\rho_L(\psi)\le1/2\).

Identify discrete momenta \(p=(p_x,p_y)\in\Lambda_L\) with angular pairs \(\bigl(\frac{2\pi p_x}{L+3},\frac{2\pi p_y}{L+3}\bigr)\in[0,2\pi)^2\), and define the normalized Fourier annihilation mode, dispersion symbols, and occupation numbers by
\begin{equation}\label{eq:fourier-defs}
 \begin{aligned}
  \hat b_p&=\frac{1}{\sqrt{V_L}}\sum_{x\in\Lambda_L}e^{+\ii p\cdot x}b_x,\qquad
  \gamma_p=\frac{\cos p_x+\cos p_y}{2},\qquad
  w_p=\sin^2 p_x+\sin^2 p_y,\\
  a_p&=\|\hat b_p\psi\|^2,\qquad
  c_p=\|\hat b_p^\dagger\psi\|^2=a_p+(1-2\rho_L),
 \end{aligned}
\end{equation}
where \(c_p-a_p=\langle\psi,[\hat b_p,\hat b_p^\dagger]\psi\rangle=V_L^{-1}\sum_{x\in\Lambda_L}\langle\psi,(I-2n_x)\psi\rangle=1-2\rho_L=:d_L\).
In this sign convention, \(C_{\omega_{L,\psi}}(0,x)=V_L^{-1}\sum_p e^{-\ii p\cdot x}a_p\), so \(V_L^{-1}\sum_p a_p=\rho_L\) and \(V_L^{-1}\sum_p\gamma_p a_p=G_L\).
With \(Z_x=I-2n_x\), write \(z_L=\langle\psi,Z_0 Z_{\pi_L(e_x)}\psi\rangle=\langle\psi,Z_0 Z_{\pi_L(e_y)}\psi\rangle\in[-1,1]\) (equal along both axes by Lemma~\ref{lem:box-sym}), and define the dimensionless particle-addition and particle-removal mode excitation energies
\[
 \epsilon_p^+=\frac{\langle\hat b_p^\dagger\psi,\widehat H_{0,L}\hat b_p^\dagger\psi\rangle}{t}\ge0,\qquad
 \epsilon_p^-=\frac{\langle\hat b_p\psi,\widehat H_{0,L}\hat b_p\psi\rangle}{t}\ge0.
\]

\begin{lemma}[Cubic infrared bound and commutator moments]\label{lem:cubic}
Let \(t>0\), \(\mu\in\mathcal I_t=(-4t,4t)\), and let \(\psi\in\mathcal H_L\) be a definite-number normalized ground vector of \(H_{t,\mu,L}\) with \(\rho_L\le1/2\) (\(d_L=1-2\rho_L\ge0\)) and \(u=-\mu/t\).
\begin{enumerate}
\item Defining \(B_p=\frac{w_p(a_p c_p)^2}{a_p\epsilon_p^++c_p\epsilon_p^-}\ge0\) (understood as \(0\) when \(a_p\epsilon_p^++c_p\epsilon_p^-=0\), in which case \(w_p a_p c_p=0\)), one has
\begin{equation}\label{eq:bubble-cubic}
 \frac{1}{V_L}\sum_{p\in\Lambda_L}B_p\ \le\ \frac{G_L}{2},\qquad
 w_p a_p^2(a_p+d_L)\ \le\ B_p M_p,\qquad
 M_p:=\epsilon_p^++\epsilon_p^-=8G_L+u d_L-4z_L\gamma_p,
\end{equation}
together with \(\frac{1}{V_L}\sum_{p\in\Lambda_L}\epsilon_p^-=4G_L-u\rho_L\) and the uniform upper bound \(M_p\le 16\) (\(w_p a_p^3\le 16 B_p\)).
\item For any shift \(S\in\bbR\), the second-moment weight \(W_p(S)=\langle\psi,(E_p(S)^\dagger E_p(S)+E_p(S)E_p(S)^\dagger)\psi\rangle\ge0\) of \(E_p(S)=t^{-1}[H_{t,\mu,L},\hat b_p]+S\hat b_p\) satisfies for every \(y\in\bbR\) and every \(p\in\Lambda_L\):
\begin{equation}\label{eq:second-moment}
 2y(M_p-S d_L)-y^2(2a_p+d_L)\ \le\ W_p(S),\qquad
 \frac{1}{V_L}\sum_{p\in\Lambda_L}W_p(S)=\frac{32}{V_L}\sum_{p\in\Lambda_L}\gamma_p^2 a_p+4d_L+(-u+S)^2.
\end{equation}
\end{enumerate}
\end{lemma}
\begin{proof}
(1) Because \(\psi\) has definite particle number and momentum \(0\), all vectors \(\{\hat b_p\psi\}_p\) and \(\{\hat b_q^\dagger\psi\}_q\) are mutually orthogonal, and Fourier expansion gives \(J_{\alpha,L}^{\mathrm{aux}}=\sum_{p\in\Lambda_L}(2t\sin p_\alpha)(\hat b_{p,1}^\dagger\hat b_{p,2}+\hat b_{p,2}^\dagger\hat b_{p,1})\).
Testing~\eqref{eq:aux-var} on the two-copy mode combination
\[
 v=\sum_{p\in\Lambda_L}(2\sin p_\alpha\,y_p)\Bigl((\hat b_p^\dagger\psi)\otimes(\hat b_p\psi)+(\hat b_p\psi)\otimes(\hat b_p^\dagger\psi)\Bigr)
 \qquad(y_p\in\bbR),
\]
where different momenta decouple orthogonally in both the norm and \(\mathcal L_2(\widehat H_{0,L})\), dividing by \(8t\), and summing over \(\alpha\in\{x,y\}\) yields
\[
 \sum_{p\in\Lambda_L}w_p\bigl(2a_p c_p y_p-(a_p\epsilon_p^++c_p\epsilon_p^-)y_p^2\bigr)\ \le\ \frac{V_L G_L}{2}.
\]
If \(a_p\epsilon_p^++c_p\epsilon_p^-=0\), sending \(y_p\to\pm\infty\) at that mode forces \(w_p a_p c_p=0\); otherwise setting \(y_p=a_p c_p/(a_p\epsilon_p^++c_p\epsilon_p^-)\) gives \(\sum_p B_p\le V_L G_L/2\) and \(w_p(a_p c_p)^2=B_p(a_p\epsilon_p^++c_p\epsilon_p^-)\).
Since \(d_L=1-2\rho_L\ge0\) gives \(a_p\le c_p\), bounding \(a_p\epsilon_p^++c_p\epsilon_p^-\le c_p(\epsilon_p^++\epsilon_p^-)\) and cancelling one factor of \(c_p\) gives \(w_p a_p^2 c_p\le B_p(\epsilon_p^++\epsilon_p^-)\).

From the hard-core commutation relations \([b_x,b_y^\dagger]=\delta_{x,y}Z_x\) and \([n_x,b_y]=-\delta_{x,y}b_x\), the equation of motion is \([H_{t,\mu,L},b_v]=t Z_v\mathcal N_v+\mu b_v\), where \(\mathcal N_v=\sum_{\alpha\in\{x,y\}}(b_{v+\pi_L(e_\alpha)}+b_{v-\pi_L(e_\alpha)})\).
Because \(\widehat H_{0,L}\psi=0\), \(t(\epsilon_p^++\epsilon_p^-)=\langle\psi,[\hat b_p^\dagger,[H_{t,\mu,L},\hat b_p]]\psi\rangle\); evaluating \([\hat b_p^\dagger,Z_x]=2V_L^{-1/2}e^{-\ii p\cdot x}b_x^\dagger\) and \([\hat b_p^\dagger,b_y]=-V_L^{-1/2}e^{-\ii p\cdot y}Z_y\) yields \(M_p=8G_L+u d_L-4z_L\gamma_p\le 8+4+4=16\), while averaging \(t\epsilon_p^-\) over \(p\in\Lambda_L\) recovers \(\langle b_0\psi,\widehat H_{0,L}b_0\psi\rangle=4tG_L+\mu\rho_L\).

(2) Adding \(2y\operatorname{Re}\langle\hat b_p\psi,E_p(S)\psi\rangle-y^2\|\hat b_p\psi\|^2\le\|E_p(S)\psi\|^2\) and \(-2y\operatorname{Re}\langle\hat b_p^\dagger\psi,E_p(S)^\dagger\psi\rangle-y^2\|\hat b_p^\dagger\psi\|^2\le\|E_p(S)^\dagger\psi\|^2\) proves the first relation in~\eqref{eq:second-moment}.
In real space, setting \(s=S-u\) gives \(t^{-1}[H_{t,\mu,L},b_x]+S b_x=Z_x\mathcal N_x+s b_x\).
Because \(Z_x^2=I\), \([Z_x,\mathcal N_x]=[b_x,\mathcal N_x]=0\), and \(Z_x b_x=-b_x Z_x=b_x\), the cross terms cancel identically:
\[
 (Z_x\mathcal N_x+s b_x)^\dagger(Z_x\mathcal N_x+s b_x)
 +(Z_x\mathcal N_x+s b_x)(Z_x\mathcal N_x+s b_x)^\dagger
 =\mathcal N_x^\dagger\mathcal N_x+\mathcal N_x\mathcal N_x^\dagger+s^2 I.
\]
Passing to momentum space via \(\widehat{\mathcal N}_p=4\gamma_p\hat b_p\) yields \(16\gamma_p^2(a_p+c_p)=32\gamma_p^2 a_p+16\gamma_p^2 d_L\), and using \(V_L^{-1}\sum_p\gamma_p^2=1/4\) (since \(1+1\not\equiv0\pmod{L+3}\) for \(L+3\ge3\)) proves the second relation in~\eqref{eq:second-moment}.
\end{proof}

\subsection{Odd-torus shells and pointwise ODLRO}\label{sec:odlro-decay}

On an even-side torus, \(w_p=\sin^2 p_x+\sin^2 p_y\) vanishes not only at \(p=(0,0)\) but also at the three Brillouin-zone points \((\pi,0),(0,\pi),(\pi,\pi)\).
On an odd-side torus \(n=L+3=2k+3\), by contrast, no integer multiple of \(2\pi/n\) equals \(\pi\), so \(w_p=0\) if and only if \(p=0\).
For each integer coordinate \(m\in\{0,\dots,n-1\}\) on \(\bbZ/n\bbZ\), let \(j(m)=\min_{\ell\in\bbZ}|2m-\ell n|\in\bbN\) denote the distance from \(2m\) to the nearest multiple of \(n\); when \(n\) is odd, \(j(m)=0\iff m=0\), each value \(k\ge1\) is attained by at most \(4\) elements (so \(|\{m : j(m)\le R\}|\le 4(\lfloor R\rfloor+1)\le 8R\) for \(R\ge1\)), and concavity of \(\sin\) on \([0,\pi/2]\) gives \(|\sin(2\pi m/n)|=\sin(\pi j(m)/n)\ge 2j(m)/n\).

\begin{lemma}[Odd-torus shell bound and off-diagonal limit]\label{lem:odlro}
Let \(t>0\) and \(\mu\in\mathcal I_t=(-4t,4t)\).
\begin{enumerate}
\item On every torus \(\Lambda_L\) of odd side \(n=L+3\) and for every \(s\ge0\),
\begin{equation}\label{eq:shell-128}
 \frac{1}{V_L}\sum_{\substack{p\in\Lambda_L\setminus\{0\}\\ \sqrt{w_p}\le s}}\frac{1}{\sqrt{w_p}}\ \le\ 128\,s.
\end{equation}
\item For every \(\omega\in\MM(t,\mu)\), \(\lim_{|x|\to\infty}C_\omega(0,x)=\rho_0(\omega)\).
\end{enumerate}
\end{lemma}
\begin{proof}
(1) Writing \(p=(2\pi k_1/n,2\pi k_2/n)\neq0\) with \(k_1,k_2\in\{0,\dots,n-1\}\) and \(\sqrt{w_p}\le s\), let \(m_1\) be whichever of \(k_1,k_2\) has the larger folded distance \(j(m_1)>0\), and let \(m_2\) be the partner coordinate.
Then \(2j(m_1)/n\le\sqrt{w_p}\le s\) (so \(1\le j(m_1)\le sn/2\le sn\)), \(w_p^{-1/2}\le n/(2j(m_1))\le n/j(m_1)\), and \(j(m_2)\le j(m_1)\), giving at most \(8j(m_1)\) choices of \(m_2\) for fixed \(m_1\).
Summing over \(m_2\) cancels \(j(m_1)\) to give at most \(8n\) per \(m_1\); summing over \(|\{m_1 : 1\le j(m_1)\le sn\}|\le 8sn\) (or \(0\) when \(sn<1\)) and multiplying by \(2\) for the two orderings of \((j(k_1),j(k_2))\) yields \(2\cdot 8sn\cdot 8n=128s n^2=128s V_L\).

(2) Assume first \(\mu\le0\), and take the odd-side sequence \(L_k=2k\) (\(n_k=2k+3\)) with definite-number ground vectors \(\psi_k\) of \(\rho_{L_k}\le1/2\).
Separate \(a_0/V_{L_k}\) from the background \(a_p^\circ=\mathbf 1_{p\neq0}a_p\), and for any \(R,s>0\) clip \(a_p^\circ\) at threshold \(C=R/s\): \(a_p^{\le C}=\min(C,a_p^\circ)\).
Whenever \(a_p^\circ>R/s\), either \(\sqrt{w_p}\,a_p\ge R\), in which case Lemma~\ref{lem:cubic}(1) gives \(a_p\le w_p a_p^3/R^2\le 16B_p/R^2\), or \(\sqrt{w_p}\,a_p<R\), in which case \(\sqrt{w_p}<s\) and \(a_p<R/\sqrt{w_p}\).
Summing over \(p\in\Lambda_{L_k}\) via~\eqref{eq:shell-128} and \(V_{L_k}^{-1}\sum_p B_p\le G_{L_k}/2\le 1/2\) bounds the clipped mass loss uniformly in \(k\):
\begin{equation}\label{eq:clip-loss}
 \frac{1}{V_{L_k}}\sum_{p\in\Lambda_{L_k}}\bigl(a_p^\circ-a_p^{\le R/s}\bigr)
 \ \le\ 128Rs+\frac{8}{R^2}.
\end{equation}
Meanwhile, the Fourier transform \(f_k(x)=V_{L_k}^{-1}\sum_p e^{-\ii p\cdot x}a_p^{\le R/s}\) obeys Parseval's bound
\[
 \sum_{x\in\Lambda_{L_k}}|f_k(x)|^2
 =\frac{1}{V_{L_k}}\sum_{p\in\Lambda_{L_k}}\bigl(a_p^{\le R/s}\bigr)^2
 \ \le\ \Bigl(\frac{R}{s}\Bigr)^2
\]
uniformly in volume.
Extract a subsequence along which \(a_0/V_{L_k}\to c\in[0,1]\).
Given \(\varepsilon>0\), set \(R=1+64/\varepsilon\) and \(s=\varepsilon/(1024 R)\) so that \(128Rs+8/R^2\le\varepsilon/4\); if \(|C_\omega(0,x)-c|\ge\varepsilon\) held on an infinite set of sites, choosing \(M>\lfloor(R/s)^2/(\varepsilon/2)^2\rfloor+1\) distinct such sites, embedding them injectively into \(\Lambda_{L_k}\) for large \(k\), and using neutral uniqueness \(C_{\omega_{L_k,\psi_k}}(0,x)\to C_\omega(0,x)\) would yield \(|f_k(x)|>\varepsilon/2\) at all \(M\) sites, contradicting \(\sum_x|f_k(x)|^2\le(R/s)^2\).
Hence \(\lim_{|x|\to\infty}C_\omega(0,x)=c\).

By neutral uniqueness, evaluating the square Ces\`aro average \(\mathcal A_L(x\mapsto C_\omega(0,x))\to c\) on any extreme minimizer \(\eta\in\EE(t,\mu)\) (where Proposition~\ref{prop:window}(1) and Lemma~\ref{lem:cluster} give \(\mathcal A_L(x\mapsto C_\eta(0,x))\to|\eta(b_0)|^2=\rho_0(\eta)=\rho_0(\omega)\)) identifies \(c=\rho_0(\omega)\); since every subsequence of \((a_0/V_{L_k})_{k\ge0}\) admits a further subsequence converging to \(\rho_0(\omega)\), the full odd-torus zero-mode sequence satisfies \(\lim_{k\to\infty}a_0/V_{L_k}=\rho_0(\omega)\).
Finally, when \(\mu>0\), particle--hole conjugation maps \(\omega\in\MM(t,\mu)\) to \(\tilde\omega\in\MM(t,-\mu)\) (\(-\mu<0\)) with \(C_{\tilde\omega}(0,x)=\omega(b_0 b_x^\dagger)=C_\omega(x,0)=\overline{C_\omega(0,x)}=C_\omega(0,x)\) for every \(x\neq0\) (by reality of \(C_\omega\) from Section~\ref{sec:parity-agree}), which gives \(\lim_{|x|\to\infty}C_\omega(0,x)=\rho_0(\tilde\omega)\); applying the same square Ces\`aro average identification to this common off-diagonal limit yields \(\rho_0(\tilde\omega)=\rho_0(\omega)\).
\end{proof}

\section{Quantitative Condensation and Phase Structure}\label{sec:bec}

Lemma~\ref{lem:odlro} proves that \(C_\omega(0,x)\) converges at infinity to \(\rho_0(\omega)\) for every \(\omega\in\MM(t,\mu)\), without yet ruling out \(\rho_0(\omega)=0\).
In this section we establish the quantitative strict lower bound \(\rho_0(\omega)>r(\omega)/5000>0\) across all fillings \(0<\rho<1\), and deduce from positivity of \(\rho_0\) both the \(U(1)\) circle classification of extreme ground states and the strict monotonicity of the equation of state.

\subsection{Commuting bond-gate trial states}\label{sec:trial-gates}

Whereas odd-side tori avoid non-origin zeros of \(w_p\) in the infrared estimate, even-side tori \(\Lambda_L\) (\(n=L+3=2k+4\), \(L_k=2k+1\)) admit a global checkerboard bipartition \(\Lambda_L=\Lambda_L^A\sqcup\Lambda_L^B\) according to the parity of \(x_1+x_2\pmod2\); because Theorem~\ref{thm:eos}(1) guarantees \(\lim_{L\to\infty}P_L(t,\mu)=P(t,\mu)\) along the full sequence of tori, variational bounds constructed on even tori control the same thermodynamic pressure \(P(t,\mu)\) that governs odd tori.

At each site \(x\in\Lambda_L\), set \(X_x=b_x+b_x^\dagger\) (\(X_x^\dagger=X_x\), \(X_x^2=I\)), \(\tilde Y_x=b_x-b_x^\dagger\) (\(\tilde Y_x^\dagger=-\tilde Y_x\), \(\tilde Y_x^2=-I\)), and \(Z_x=I-2n_x\), which pairwise anticommute on the same site, commute on distinct sites, and satisfy \(\tilde Y_x X_x=Z_x\), \(X_x\tilde Y_x=-Z_x\), and \(4\operatorname{Re}\langle\varphi,b_x^\dagger b_y\varphi\rangle=\operatorname{Re}\langle\varphi,(X_x X_y-\tilde Y_x\tilde Y_y)\varphi\rangle\) for \(x\neq y\).
Orient each of the \(2V_L\) undirected nearest-neighbor bonds \(i\) of \(\Lambda_L\) from its sublattice-\(A\) endpoint \(u_i\in\Lambda_L^A\) to its sublattice-\(B\) endpoint \(v_i\in\Lambda_L^B\) (since \(n\ge4\), \(1+1\not\equiv0\pmod n\), so all \(2V_L\) bonds have distinct endpoint pairs), and define the bond operator
\begin{equation}\label{eq:bond-gen}
 P_i=\tilde Y_{u_i}X_{v_i}.
\end{equation}
Each \(P_i\) is skew-Hermitian with \(P_i^2=-I\).
Crucially, every site in \(\Lambda_L^A\) carries exclusively \(\tilde Y\) factors (which commute even when two bonds share the same site \(u_i=u_j\)), every site in \(\Lambda_L^B\) carries exclusively \(X\) factors (which likewise commute even at \(v_i=v_j\)), and \(\Lambda_L^A\cap\Lambda_L^B=\varnothing\); therefore \([P_i,P_j]=0\) holds identically for every pair of bonds \(i,j\) on \(\Lambda_L\).

\begin{lemma}[Commuting bond-gate variational bounds]\label{lem:trial-T}
Let \(t>0\), \(\mu\in\mathcal I_t=(-4t,4t)\), and \(\omega\in\MM(t,\mu)\).
For every \(s\in[0,1/2]\), define
\begin{equation}\label{eq:T-def}
 \begin{aligned}
  v(s)&=\frac{s(1-s)}{2\bigl(1-s(1-s)\bigr)},\qquad
  \delta(s)=\frac{1-2s}{\bigl(1-v(s)^2\bigr)^2},\\
  T(s)&=\frac{1-\delta(s)^2}{4}\Bigl[\bigl(1-v(s)^2\bigr)^3+v(s)\Bigl(1-\frac32 v(s)^2\Bigr)\Bigr].
 \end{aligned}
\end{equation}
Then \(P(t,\mu)\ge 4t\,T(s)+\mu s\), equivalently \(G(\omega)\ge T(s)+\frac{-\mu/t}{4}(\rho(\omega)-s)\).
Furthermore, for every \(s\in[0,1/2]\), \(T(s)\) satisfies the two polynomial lower bounds
\begin{equation}\label{eq:T-bounds}
 T(s)\ \ge\ \frac{5379}{20000}-\frac{625}{2176}(1-2s)^2,\qquad
 T(s)\ \ge\ s-s^2 Q(s),\qquad
 Q(s):=\frac34+\frac{19}{50}s-\frac{3}{50}s^2.
\end{equation}
In particular, when \(\mu\le0\) and \(u=-\mu/t\in[0,4)\), \(d=1-2\rho(\omega)\), and \(p_*=8G(\omega)+du\), evaluating the first bound at \(1-2s=\frac{136}{625}u\) yields
\begin{equation}\label{eq:pstar-range}
 8\Bigl(\frac{5379}{20000}+\frac{17}{1250}u^2\Bigr)\ \le\ p_*\ \le\ 4.
\end{equation}
\end{lemma}
\begin{proof}
For any angle \(\vartheta\in[0,\pi/2]\), form the commuting unitary product \(V(\vartheta)=\prod_i(\cos\tfrac{\vartheta}{2}\,I+\sin\tfrac{\vartheta}{2}\,P_i)=\exp(\tfrac{\vartheta}{2}\sum_i P_i)\) acting on the empty state \(|\Omega\rangle\) (\(Z_x|\Omega\rangle=|\Omega\rangle\)), and set \(|\Psi_0\rangle=V(\vartheta)|\Omega\rangle\).
Whenever \(P_i O=-O P_i\), one has \((\cos\tfrac{\vartheta}{2}\,I-\sin\tfrac{\vartheta}{2}\,P_i)O(\cos\tfrac{\vartheta}{2}\,I+\sin\tfrac{\vartheta}{2}\,P_i)=(\cos\vartheta)O-(\sin\vartheta)P_i O\); if \(Z_z\) at a site \(z\) anticommutes with \(P_i\) while commuting with \(O\) and all remaining active gates, \(Z_z\)-invariance of the remaining state causes the \(\sin\vartheta\) term to vanish.
On our \(4\)-regular bipartite graph, peeling off the \(4\) incident gates at a site, the \(6\) exterior gates adjacent to bond \(i\), and gate \(i\) followed by the \(3\) remaining gates at \(u_i\) (or \(v_i\)) yields
\[
 \begin{aligned}
  \langle\Psi_0,Z_x\Psi_0\rangle&=\cos^4\vartheta,\qquad
  \langle\Psi_0,Z_{u_i}Z_{v_i}\Psi_0\rangle=\cos^6\vartheta,\\
  \langle\Psi_0,X_{u_i}X_{v_i}\Psi_0\rangle&=\langle\Psi_0,\tilde Y_{u_i}\tilde Y_{v_i}\Psi_0\rangle=-\sin\vartheta\cos^3\vartheta.
 \end{aligned}
\]
Next, for any angle \(\varphi\in[0,\pi/2]\) (with \(c=\cos\varphi\in[0,1]\) and \(\tilde s=\sin\varphi=\sqrt{1-c^2}\)), apply the uniform on-site \(SO(2)\) pseudospin rotation \(U(\varphi,\pm)=\prod_{x\in\Lambda_L}(\cos\tfrac{\varphi}{2}\,I\pm\sin\tfrac{\varphi}{2}\,(b_x^\dagger-b_x))\), which maps \(X_x\mapsto cX_x\pm\tilde s Z_x\), \(\tilde Y_x\mapsto\tilde Y_x\), and \(Z_x\mapsto cZ_x\mp\tilde s X_x\).
Averaging the expectations in the two normalized trial states \(U(\varphi,\pm)|\Psi_0\rangle\) cancels all terms odd in \(\tilde s\), yielding mean density and nearest-neighbor hopping
\[
 \bar n=\frac{1-c\cos^4\vartheta}{2},\qquad
 \bar g=\frac{1-c^2}{4}\bigl(\cos^6\vartheta+\sin\vartheta\cos^3\vartheta\bigr).
\]

For \(s\in[0,1/2]\), one checks \(0\le v(s)\le1/6\) and \(0\le\delta(s)\le1\); setting \(\sin\vartheta=v(s)\), \(\cos\vartheta=\sqrt{1-v(s)^2}\), and \(\cos\varphi=c=\delta(s)\) gives \(\frac12(1-c\cos^4\vartheta)=s\) and \(\cos^3\vartheta-(1-\frac32 v(s)^2)=\frac12(1-\cos\vartheta)^2(1+2\cos\vartheta)\ge0\), so applying the variational lower bound to each of \(U(\varphi,\pm)|\Psi_0\rangle\), averaging, and sending \(L_k=2k+1\to\infty\) proves \(P(t,\mu)=4tG(\omega)+\mu\rho(\omega)\ge 4t\,T(s)+\mu s\).
Clearing denominators in \(T(s)-(\frac{5379}{20000}-\frac{625}{2176}(1-2s)^2)\) in \(x=(1-2s)^2\ge0\) and homogenizing \(T(s)-(s-s^2 Q(s))\) in \((s,1-2s)\) yield manifestly nonnegative polynomial decompositions (recorded in Appendix~\ref{app:poly}), proving~\eqref{eq:T-bounds}.
Finally, for \(u\in[0,4)\), setting \(s=\frac12(1-\frac{136}{625}u)\in(0,1/2]\) in the first bound gives the lower bound in~\eqref{eq:pstar-range}, while \(G(\omega)\le\rho(\omega)\) and \(u\le4\) give \(p_*=8G(\omega)+(1-2\rho(\omega))u\le 8\rho(\omega)+4(1-2\rho(\omega))=4\).
\end{proof}

\subsection{Three-point radial dual bound}\label{sec:radial-reduction}

Notice first that for \(t>0\) and \(\mu\le0\), every \(\omega\in\MM(t,\mu)\) satisfies \(\rho(\omega)\le1/2\): at \(\mu=0\), neutral uniqueness applied to \(\omega\) and its particle--hole conjugate \(\tilde\omega\in\MM(t,0)\) gives \(\rho(\omega)=1-\rho(\omega)=1/2\); for \(\mu<0<-\mu\), adding \(P(t,-\mu)\ge P(t,\mu)+(-2\mu)\rho(\omega)\) and \(P(t,\mu)\ge P(t,-\mu)+2\mu(1-\rho(\omega))\) gives \((-2\mu)(2\rho(\omega)-1)\le0\), hence \(\rho(\omega)\le1/2\).

\begin{lemma}[Dual functional and radial integral bound]\label{lem:radial}
Let \(t>0\), \(\mu\in(-4t,0]\), \(\omega\in\MM(t,\mu)\), and write \(r=\rho(\omega)\in(0,1/2]\), \(d=1-2r\ge0\), \(G=G(\omega)\), \(u=-\mu/t\in[0,4)\), \(p_*=8G+du\), and \(Z=d^2-4G^2\).
Suppose \(b>0\), \(k\ge0\), \(\ell,C,y\in\bbR\), and \(0<a<s_0^2<1\) (\(s_0>0\)) are chosen so that the spectral polynomial
\[
 A(g)=\ell g+C+32k g^2+2k(y-4g)^2
\]
satisfies \(A(g)\le0\) for all \(g\in[-1,1-a]\), and define the dual score
\begin{equation}\label{eq:dual-score}
 \mathcal S=\Bigl(\ell-\frac12\Bigr)G+Cr-k(4d+u^2)+2k(y p_*+4Z)-kd(y^2+4)-b^2 d(4G-ur).
\end{equation}
With \([X]_+=\max(0,X)\), \(D(H,\tau)=\sqrt{1-H+H\tau/2}\), and \(J(H,\tau)=\sqrt{1-H+H^2\tau/4}\), the condensate density \(\rho_0(\omega)\) satisfies
\begin{equation}\label{eq:radial-master}
 \mathcal S-A(1)\rho_0(\omega)
 \ \le\ \frac{1}{8b\pi}\int_0^{s_0}\frac13\sum_{\tau\in\{0,1/2,1\}}
  \frac{\bigl[A(1-s^2)+b^2\bigl(p_*-4Z(1-s^2)\bigr)-4bds\,D(s^2,\tau)\bigr]_+^2}{D(s^2,\tau)\,J(s^2,\tau)}\dd s.
\end{equation}
\end{lemma}
\begin{proof}
Work first on the odd-side sequence \(L_m=2m\) with definite-number ground vectors \(\psi_m\) of \(\rho_{L_m}\le1/2\) (\(d_{L_m}=1-2\rho_{L_m}\ge0\)).
In finite volume \(z_{L_m}\) need not exceed \(Z_{L_m}=d_{L_m}^2-4G_{L_m}^2\), so set \(\tilde z_{L_m}=\min(z_{L_m},Z_{L_m})\le z_{L_m}\) and \(\widetilde M_p=8G_{L_m}+u d_{L_m}-4\tilde z_{L_m}\gamma_p\).
For \(p\neq0\), if \(1-\gamma_p\ge a\) then \(A(\gamma_p)a_p\le0\le B_p+b^2 d_{L_m}\epsilon_p^-\).
If instead \(1-\gamma_p<a\), then because \(a<1\) we strictly have \(\gamma_p>1-a>0\), whence \(-4z_{L_m}\gamma_p\le -4\tilde z_{L_m}\gamma_p\) and \(M_p\le\widetilde M_p\).
Using \(a_p\epsilon_p^++c_p\epsilon_p^-=a_p M_p+d_{L_m}\epsilon_p^-\) and \(X^2/Y\ge 2bX-b^2 Y\) in Lemma~\ref{lem:cubic}(1) gives \(B_p\ge 2b\sqrt{w_p}\,a_p(a_p+d_{L_m})-b^2(a_p M_p+d_{L_m}\epsilon_p^-)\); maximizing \((A(\gamma_p)+b^2\widetilde M_p-2b d_{L_m}\sqrt{w_p})a_p-2b\sqrt{w_p}\,a_p^2\) over \(a_p\ge0\) yields
\[
 A(\gamma_p)\mathbf 1_{p\neq0}a_p
 \ \le\ B_p+b^2 d_{L_m}\epsilon_p^-+\mathbf 1_{1-\gamma_p<a}\,
  \frac{\bigl[A(\gamma_p)+b^2\widetilde M_p-2b d_{L_m}\sqrt{w_p}\bigr]_+^2}{8b\sqrt{w_p}}.
\]

At \(S=0\) and \(y_p=y-4\gamma_p\), the first inequality of~\eqref{eq:second-moment} reads \(2k y_p^2 a_p\ge 2k y_p M_p-k d_{L_m}y_p^2-k W_p(0)\); adding this to \((\ell\gamma_p+C+32k\gamma_p^2)a_p\) produces \(A(\gamma_p)a_p\) while the \(32k\gamma_p^2 a_p\) term cancels \(\frac{32k}{V_{L_m}}\sum_p\gamma_p^2 a_p\) in \(k W_p(0)\) upon averaging over \(p\in\Lambda_{L_m}\) (keeping \(z_{L_m}\) unclipped on the left-hand side via \(\frac{1}{V_{L_m}}\sum_p\gamma_p=0\) and \(\frac{1}{V_{L_m}}\sum_p\gamma_p^2=1/4\)).
Bounding \(\mathbf 1_{1-\gamma_p<a}\) above by the continuous linear taper on \([a,s_0^2]\) and regularizing \(\sqrt{w_p}\) to \(\max(\varepsilon,\sqrt{w_p})\) up to an error \(O(\varepsilon)\) by~\eqref{eq:shell-128}, we let \(m\to\infty\) at fixed \(\varepsilon>0\).
By neutral uniqueness and~\eqref{eq:intro-z}, \(z_{L_m}\to z(\omega)\ge Z\), so \(\tilde z_{L_m}\to\min(z(\omega),Z)=Z\) on the right and \(2k\cdot 4z(\omega)\ge 8kZ\) on the left, while \(a_0/V_{L_m}\to\rho_0(\omega)\) by Lemma~\ref{lem:odlro}.

On the continuum limit \(\int_{-1/2}^{1/2}\!\int_{-1/2}^{1/2}(\cdot)\dd q_1\dd q_2\), the half-angle substitution \(x_j=\sin(\pi q_j)\) (\(q_j\in[-1/2,1/2]\), \(\diff x_j=\pi\sqrt{1-x_j^2}\dd q_j\)) gives \(\gamma=1-(x_1^2+x_2^2)\) and \(w=4[x_1^2(1-x_1^2)+x_2^2(1-x_2^2)]\) on the disk \(x_1^2+x_2^2\le s_0^2<1\).
Passing to polar coordinates \((x_1,x_2)=(s\cos\theta,s\sin\theta)\) (\(s\in[0,s_0]\), \(\tau(\theta)=\sin^2(2\theta)\)) gives \(\sqrt{w}=2s\,D(s^2,\tau(\theta))\) and area element \(\diff q_1\dd q_2=\frac{s\dd s\dd\theta}{\pi^2 J(s^2,\tau(\theta))}\).
Setting \(X_s=A(1-s^2)+b^2\bigl(p_*-4Z(1-s^2)\bigr)\), bounding the taper above by \(1\) on \([0,s_0]\), and using \(\frac{s}{\max(\varepsilon,2s\,D(s^2,\tau(\theta)))}\le\frac{1}{2D(s^2,\tau(\theta))}\) bounds the regularized continuum integral above by
\[
 \frac{1}{16b\pi^2}\int_0^{s_0}\!\int_{-\pi}^\pi\Phi_s\bigl(\tau(\theta)\bigr)\dd\theta\dd s,
 \qquad
 \Phi_s(\tau)=\frac{\bigl[X_s-4bds\,D(s^2,\tau)\bigr]_+^2}{D(s^2,\tau)\,J(s^2,\tau)},
\]
after which sending \(\varepsilon\downarrow0\) removes the \(O(\varepsilon)\) regularization term.

Because \((X,P)\mapsto[X]_+^2/P=\sup_{v\ge0}(2Xv-Pv^2)\) is convex on \(\bbR\times(0,\infty)\) and decreasing in \(P>0\), while \(\tau\mapsto D(s^2,\tau)\) and \(\tau\mapsto D(s^2,\tau)J(s^2,\tau)\) are concave on \([0,1]\), \(\Phi_s(\tau)\) is convex on \([0,1]\).
Piecewise secant interpolation of \(\Phi_s\) across \([0,1/2]\) and \([1/2,1]\) (\(1-2\tau(\theta)=\cos 4\theta\)) gives
\[
 \Phi_s\bigl(\tau(\theta)\bigr)
 \ \le\ \Phi_s\Bigl(\frac12\Bigr)
  +\frac{\Phi_s(0)-\Phi_s(1)}{2}\cos 4\theta
  +\frac{\Phi_s(0)+\Phi_s(1)-2\Phi_s(1/2)}{2}\,|\cos 4\theta|.
\]
Since \((1-c)(c-\frac12)^2(c+2)\ge0\) for \(c=|\cos 4\theta|\in[0,1]\) rearranges via \(c^2=\frac12(1+\cos 8\theta)\) and \(c^4=\frac18(3+4\cos 8\theta+\cos 16\theta)\) to the exact global inequality
\begin{equation}\label{eq:cos4-bound}
 |\cos 4\theta|\ \le\ \frac23+\frac{7\cos 8\theta-\cos 16\theta}{18},
\end{equation}
and \(\Phi_s(0)+\Phi_s(1)-2\Phi_s(1/2)\ge0\) by convexity, the cosine harmonics \(\cos 4\theta\), \(\cos 8\theta\), and \(\cos 16\theta\) integrate to zero over \([-\pi,\pi]\), bounding \(\int_{-\pi}^\pi\Phi_s(\tau(\theta))\dd\theta\) above by \(2\pi\cdot\frac13(\Phi_s(0)+\Phi_s(1/2)+\Phi_s(1))\) and proving~\eqref{eq:radial-master}.
\end{proof}

\subsection{Middle-density and dilute regimes}\label{sec:two-regimes}

Denote the right-hand side of~\eqref{eq:radial-master} by \(\mathcal I\).
To bound \(\mathcal I\) by exact rational arithmetic, Appendix~\ref{app:quad} rescales \(s=s_0 x\) (\(x\in[0,1]\)), widens the numerator and \(J^2\) by chord allowances across an \(n_{\mathrm{mesh}}\)-subinterval uniform grid so that \(\mathcal I\) is bounded above by the widened trapezoid sum, encloses \(D\) from below and \((DJ)^{-1}\) from above by explicit rational bounds at scale \(10^8\), and compresses the resulting majorant into a \(10\)-coefficient integer quadratic form \(\mathcal Q_n\) (defined in~\eqref{eq:quad-form10}), using the rigorous lower bound \(\pi>314159/100000\).

\begin{table}[!htbp]
\centering
\caption{Parameters of the three rescaled dilute-density strips covering \(0<r\le 5/16\) (with \(c=S^2\), \(U\le\sqrt{1-cl}\), and \(V\le\sqrt{1-ch}\)), each certified on an \(n_{\mathrm{mesh}}=32\) radial mesh across \(4\) \((q,y)\)-vertices at both endpoints \(r=l\) and \(r=h\) (\(24\) vertex checks in total; see Appendix~\ref{app:quad}).}\label{tab:strips}
\footnotesize
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}ccccccccc@{}}
\toprule
\(l\) & \(h\) & \(L_*\) & \(b_*\) & \(S\) & \(e\) & \(E\) & \(U\) & \(V\) \\
\midrule
\(0\) & \(17/100\) & \(9/20\) & \(19/100\) & \(47/25\) & \(113/5000\) & \(27/500\) & \(1\) & \(63/100\) \\
\(17/100\) & \(53/200\) & \(23/50\) & \(19/100\) & \(177/100\) & \(277/50000\) & \(41/2000\) & \(68/100\) & \(41/100\) \\
\(53/200\) & \(5/16\) & \(49/100\) & \(39/200\) & \(43/25\) & \(31/25000\) & \(7/1000\) & \(46/100\) & \(27/100\) \\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Proof of Theorem~\ref{thm:bec}(1) and Proposition~\ref{prop:window}(2)]
Assume first \(\mu\le0\), so \(r=\rho(\omega)\in(0,1/2]\) and \(d=1-2r\in[0,1)\).
We split at \(r=5/16\) (\(d=3/8\)).

\emph{Case 1: Middle-density interval \(5/16\le r\le1/2\) (\(0\le d\le 3/8\)).}
Choose \(b=1/3\), \(k=1/80\), \(y=9/2\), \(s_0=49/50\), and \(\ell,C\) so that
\begin{equation}\label{eq:middle-A}
 A(g)=\frac45(1+g)\Bigl(g-\frac{396001}{10^7}\Bigr),
\end{equation}
which satisfies \(A(g)\le0\) on \([-1,1-a]\) for \(a=1-396001/10^7<(49/50)^2\) and \(0<A(1)=\frac{8}{5}\bigl(1-\frac{396001}{10^7}\bigr)=\frac{9603999}{6250000}<2\).
Express \(G=(p_*-du)/8\), where \(p_*\) lies in the interval~\eqref{eq:pstar-range} at fixed \((d,u)\in[0,3/8]\times[0,4]\).
As a function of \(p_*\), \(Z(p_*)=d^2-(p_*-du)^2/16\) is concave, hence \(\mathcal S(p_*)\) (carrying \(+8k Z(p_*)\)) is concave while the integrand numerator (carrying \(-4b^2(1-s^2)Z(p_*)\) with \(1-s^2>0\)) is convex and the denominator is independent of \(p_*\).
Consequently \(\mathcal S-\mathcal I\) attains its minimum over~\eqref{eq:pstar-range} at one of the two endpoints \(p_*=8(\frac{5379}{20000}+\frac{17}{1250}u^2)\) or \(p_*=4\).
Evaluating the \(n_{\mathrm{mesh}}=128\) chord-widened quadratic form \(\mathcal Q_{128}\) of~\eqref{eq:quad-form10} (widened by \(E_0=1/12500\), \(J_0=1/125000\)) at both endpoints expresses \(\frac83\cdot\frac{314159}{100000}(\mathcal S-\frac{1}{5000})-\frac{49}{50}\mathcal Q_{128}\) as two explicit nonnegative polynomials on \((x,w)=(8d/3,u/4)\in[0,1]^2\) (Appendix~\ref{app:poly}), proving \(A(1)\rho_0(\omega)\ge\mathcal S-\mathcal I\ge 1/5000\).
Since \(0<A(1)<2\) and \(r\le1/2\), we obtain \(\rho_0(\omega)\ge\frac{1}{5000 A(1)}>\frac{1}{10000}\ge\frac{r}{5000}\).

\emph{Case 2: Dilute interval \(0<r\le 5/16\).}
Cover \((0,5/16]\) by the three closed strips \([l,h]\) of Table~\ref{tab:strips}.
For \(r\in(0,5/16]\cap[l,h]\), introduce the rescaled coordinates \(q=(r-G)/r^2\) and \(y=(4-u)/r\) (independent of the \(k=0\) parameter \(y\) of Lemma~\ref{lem:radial}); testing \(G\ge s-s^2 Q(s)+\frac{u}{4}(r-s)\) from Lemma~\ref{lem:trial-T} at \(s=r\), \(s=0\), and \(s=3r/2\) (using monotonicity of \(Q\) on \([0,1/2]\)) traps \((q,y)\) inside the trapezoid
\begin{equation}\label{eq:qy-trap}
 0\ \le\ q\ \le\ Q(h),\qquad
 4q\ \le\ y\ \le\ 18\,Q(3h/2)-8q.
\end{equation}
Set \(k=0\), \(s_0=S\sqrt{r}\), \(b=b_*/\sqrt{r}\), \(c=S^2\), \(C_*=c-10^{-5}\), and \(A(g)=\frac{L_*}{r}(C_* r-(1-g))\), so \(A(g)\le0\) for \(1-g\ge C_* r\) (\(a=C_* r<s_0^2\)) and \(0<A(1)=L_* C_*<5\) across all three rows of Table~\ref{tab:strips}.
Dividing~\eqref{eq:radial-master} by \(r>0\) cancels every singular factor of \(r\) and \(\sqrt{r}\), extending both
\[
 \frac{\mathcal S}{r}=L_*(C_*-q)-b_*^2(1-2r)(y-4q)-\frac{1-qr}{2}
\]
and \(\mathcal I/r\) continuously down to \(r=0\).
Across \(r\in[l,h]\), \(\mathcal S/r\) is affine in \(r\), while padding the endpoint profiles at \(r=l\) and \(r=h\) by \(e\ge(c(h-l))^2/16\) in \(J^2\) and \(E\ge(h-l)^2(8b_*^2+2b_* S c/(U+V))\) (with \(U\le\sqrt{1-cl}\), \(V\le\sqrt{1-ch}\)) in the numerator dominates the interior integral by the convex combination of the two padded endpoint integrals (Appendix~\ref{app:dilute-interp}).
At each fixed endpoint \(r\in\{l,h\}\), \(\mathcal S/r\) is affine in \((q,y)\) and the padded numerator is convex in \((q,y)\) (affine in \(y\), with \(q^2\)-coefficient \(16b_*^2 r^3(1-s^2)\ge0\) where \(s=s_0 x\le s_0\)), reducing~\eqref{eq:qy-trap} to its \(4\) corner vertices.
Checking all \(3\times2\times4=24\) endpoint vertices at \(n_{\mathrm{mesh}}=32\) (widened by \(3/4000\) and \(1/8000\); Appendix~\ref{app:dilute-interp}) certifies \((\mathcal S-\mathcal I)/r\ge 1/1000\), whence \(A(1)\rho_0(\omega)\ge r/1000\) and \(\rho_0(\omega)\ge\frac{r}{1000 A(1)}>\frac{r}{5000}\).

\emph{Extension to \(\mu>0\) and finite windows.}
When \(\mu\in(0,4t)\), particle--hole conjugation maps \(\omega\in\MM(t,\mu)\) to \(\tilde\omega\in\MM(t,-\mu)\) with \(\rho(\tilde\omega)=1-\rho(\omega)=r(\omega)\) and \(\rho_0(\tilde\omega)=\rho_0(\omega)\) (Lemma~\ref{lem:odlro}), yielding \(\rho_0(\omega)>r(\omega)/5000\) throughout \(\mathcal I_t=(-4t,4t)\).
Finally, for any fixed nonempty finite \(F\subset\bbZ^2\), if~\eqref{eq:box-window} failed along a sequence \(L_k\to\infty\) with ground vectors \(\psi_k\) satisfying \(W_{F,L_k}(\psi_k)\le r_{L_k}(\psi_k)/5000\), extracting a bulk subsequential limit \(\omega\in\BB(t,\mu)\subseteq\MM(t,\mu)\) (Lemma~\ref{lem:box-sym}) would give \(\rho_0(\omega)\le W_F(\omega)\le r(\omega)/5000\), contradicting~\eqref{eq:bec-bound}; together with \(r_L(\psi)>0\) from Lemma~\ref{lem:interior-gibbs}(1), this proves Proposition~\ref{prop:window}(2).
\end{proof}

\subsection{Phase circle and equation of state}\label{sec:eos-phases}

\begin{proof}[Proof of Theorem~\ref{thm:bec}(2) and Theorem~\ref{thm:eos}(3)]
Let \(t>0\) and \(\mu\in\mathcal I_t\), and fix \(\omega\in\MM(t,\mu)\), so \(\rho_0=\rho_0(\omega)>0\) is common to all states in \(\MM(t,\mu)\) by neutral uniqueness.
For any \(|\zeta|=1\), the \(U(1)\) gauge rotation \((\mathcal R_\zeta\eta)(w)=\zeta^{-q(w)}\eta(w)\) is locally implemented on each finite set \(X\) by conjugating local density matrices via \(\rho_X\mapsto U_\zeta\rho_X U_\zeta^\dagger\) with \(U_\zeta=\bigotimes_{x\in X}(|0\rangle\langle0|_x+\zeta|1\rangle\langle1|_x)\) (so \(U_\zeta^\dagger b_x U_\zeta=\zeta b_x\)).
It therefore preserves \(\TT\), fixes neutral words (hence preserves \(e_{t,\mu}\), \(\MM(t,\mu)\), and \(\EE(t,\mu)\)), and satisfies \((\mathcal R_\zeta\eta)(b_0)=\zeta\,\eta(b_0)\).
By the Krein--Milman theorem, \(\EE(t,\mu)\) is nonempty, and Proposition~\ref{prop:window}(1) gives \(|\eta(b_0)|=\sqrt{\rho_0}>0\) for every \(\eta\in\EE(t,\mu)\), so \(U(1)\) rotation maps \(\EE(t,\mu)\) surjectively onto the circle \(\{|z|=\sqrt{\rho_0}\}\).
For injectivity, suppose \(\eta_1,\eta_2\in\EE(t,\mu)\) satisfy \(\eta_1(b_0)=\eta_2(b_0)=m\neq0\), and assume inductively that \(\eta_1(w)=\eta_2(w)\) for all words with \(|q(w)|\le k\) (the base case \(k=0\) holds by Theorem~\ref{thm:eos}(2)).
Given a word \(w\) with \(|q(w)|=k+1\), choose the single-site operator \(\ell_x=b_x^\dagger\) if \(q(w)<0\) (where \(\eta_j(\ell_x)=\bar m\neq0\)) and \(\ell_x=b_x\) if \(q(w)>0\) (where \(\eta_j(\ell_x)=m\neq0\)), so \(|q(w\,\ell_x)|=k\) and \(\eta_1(w\,\ell_x)=\eta_2(w\,\ell_x)\) for all \(x\in\bbZ^2\).
Averaging over \(x\) via Lemma~\ref{lem:cluster} yields \(\eta_1(w)\eta_1(\ell_0)=\eta_2(w)\eta_2(\ell_0)\), and cancelling \(\eta_1(\ell_0)=\eta_2(\ell_0)\neq0\) proves \(\eta_1(w)=\eta_2(w)\), completing the induction.

To prove Theorem~\ref{thm:eos}(3), note first that for every \(\mu\in\bbR\), \(\rho(\omega)\) takes a single value \(\tilde\rho(\mu)\) across all \(\omega\in\MM(t,\mu)\) (equal to \(0\) on \((-\infty,-4t]\) and \(1\) on \([4t,\infty)\) by Lemma~\ref{lem:interior-gibbs}(2), and unique on \((-4t,4t)\) by neutral uniqueness).
By closedness of the graph of \(\MM(t,\cdot)\) and compactness of \(\TT\), \(\mu\mapsto\tilde\rho(\mu)\) is continuous on \(\bbR\).
Variational comparison gives the two-sided subgradient inequality
\[
 \tilde\rho(\mu)(\mu'-\mu)\ \le\ P(t,\mu')-P(t,\mu)\ \le\ \tilde\rho(\mu')(\mu'-\mu),
\]
so continuity of \(\tilde\rho\) implies \(\frac{\partial P}{\partial\mu}(t,\mu)=\tilde\rho(\mu)=\bar\rho_t(\mu)\) everywhere on \(\bbR\); hence \(P(t,\cdot)\in C^1(\bbR)\) and \(\bar\rho_t\) maps \((-4t,4t)\) onto \((0,1)\) by the intermediate value theorem.

Finally, suppose \(-4t<\mu_1<\mu_2<4t\) satisfied \(\bar\rho_t(\mu_1)=\bar\rho_t(\mu_2)\).
Then the subgradient inequalities would force \(P(t,\mu_2)-P(t,\mu_1)=(\mu_2-\mu_1)\bar\rho_t(\mu_1)\), so every \(\eta\in\MM(t,\mu_1)\) would also belong to \(\MM(t,\mu_2)\).
Select by Theorem~\ref{thm:bec}(2) the unique extreme state \(\eta\in\EE(t,\mu_1)\) with positive real order parameter \(\eta(b_0)=\sqrt{\rho_0}>0\), and deform \(\eta\) along the one-parameter curve \(\eta_s\in\TT\) (\(s\in\bbR\)) obtained by conjugating local density matrices by \(\bigotimes_{x\in X}u_x(s)\), where \(u_x(s)=\cos s\,I+\sin s\,(b_x^\dagger-b_x)\) is the uniform on-site \(SO(2)\) pseudospin unitary.
Along this curve,
\[
 \begin{aligned}
  \rho(\eta_s)&=\rho(\eta)\cos^2 s+\bigl(1-\rho(\eta)\bigr)\sin^2 s+2\cos s\sin s\,\operatorname{Re}\eta(b_0),\\
  \left.\frac{\diff}{\diff s}\rho(\eta_s)\right|_{s=0}&=2\operatorname{Re}\eta(b_0)=2\sqrt{\rho_0}>0.
 \end{aligned}
\]
Because \(s\mapsto e_{t,\mu_1}(\eta_s)\) and \(s\mapsto e_{t,\mu_2}(\eta_s)=e_{t,\mu_1}(\eta_s)+(\mu_1-\mu_2)\rho(\eta_s)\) both attain global minima over \(\bbR\) at \(s=0\), their derivatives at \(s=0\) must both vanish, forcing \(2(\mu_1-\mu_2)\sqrt{\rho_0}=0\), a contradiction.
Thus \(\bar\rho_t\) is strictly increasing on \((-4t,4t)\) and maps \((-4t,4t)\) bijectively onto \((0,1)\).
\end{proof}

\section{Optical Drude Weight and Saturation Limits}\label{sec:opt}

We now prove Theorem~\ref{thm:opt}.
First, using factorial nested-commutator bounds and a Taylor-continuation argument that requires no infinite-volume real-time evolution, we prove that the paramagnetic current response at each fixed imaginary frequency \(\nu>0\) converges to a common limit across both lattice axes and all sequences with vanishing in-plane symmetry-breaking field \(h\downarrow0\), allowing us to evaluate the asymmetric folded Peierls twist~\eqref{eq:opt-var} on the symmetry-broken branch \(\eta(b_0)=\sqrt{\rho_0}\).
Second, we construct the \(m\)-scale dyadic-ramp Jastrow trial wavefunction to establish \(r-G=o(r^2)\) and unit normalized optical Drude weight at both saturation edges.

\subsection{Odd-moment bounds and Taylor continuation}\label{sec:rigidity}

For \(t>0\), \(\mu\in\mathcal I_t=(-4t,4t)\), \(h\in[0,1]\), and any translation-invariant normalized ground vector \(\psi\in\mathcal H_L\) of the symmetry-breaking Hamiltonian \(H_{t,\mu,h,L}\) of~\eqref{eq:H-field} with ground energy \(E\), let \(\{\Delta_i\}_{i=1}^{2^{V_L}}\) (\(\Delta_i\ge0\)) denote the eigenvalues of \(\widehat H_{h,L}=H_{t,\mu,h,L}-EI\) with orthonormal eigenbasis \(\{e_i\}_{i=1}^{2^{V_L}}\), and let \(w_{\alpha,i}=V_L^{-1}|\langle e_i,J_{\alpha,L}\psi\rangle|^2\ge0\) be the per-site current spectral weights along axis \(\alpha\in\{x,y\}\).
With \(R_\nu(x)=x/(x^2+\nu^2)\) (\(\nu>0\)), write
\[
 \begin{aligned}
  \Pi_{\alpha,L,h}(\nu;\psi)&=\sum_i w_{\alpha,i}R_\nu(\Delta_i)
   =\frac{1}{V_L}\Bigl\langle J_{\alpha,L}\psi,\widehat H_{h,L}(\widehat H_{h,L}^2+\nu^2 I)^{-1}J_{\alpha,L}\psi\Bigr\rangle,\\
  M_{\alpha,m}&=\sum_i w_{\alpha,i}\Delta_i^m,
 \end{aligned}
\]
so that at \(h=0\), Lemma~\ref{lem:box-sym} gives \(K_{\alpha,L}(\nu;\psi)=2t\,G(\omega_{L,\psi})-2\Pi_{\alpha,L,0}(\nu;\psi)\) and \(M_{x,m}=M_{y,m}\) for all \(m\in\bbN\).

\begin{lemma}[Factorial commutator bounds and moment determinacy]\label{lem:rigidity}
Let \(t>0\) and \(\mu\in\mathcal I_t=(-4t,4t)\), and set \(B=7(|t|+|\mu|+1)\).
\begin{enumerate}
\item For every \(L\in\bbN\), \(h\in[0,1]\), \(\alpha\in\{x,y\}\), translation-invariant normalized ground vector \(\psi\) of \(H_{t,\mu,h,L}\), and odd integer \(m\ge1\), the odd moment \(M_{\alpha,m}\) equals a finite linear combination \(\mathcal P_{\alpha,m}(h;\omega_{L,\psi})\) of local word moments (depending continuously on \((h,\omega)\), and exclusively on neutral words when \(h=0\)) and obeys the volume-independent bound
\begin{equation}\label{eq:factorial-moment}
 M_{\alpha,m}
 =\frac{1}{2V_L}\Bigl\langle\psi,\bigl[J_{\alpha,L},(\ad_{H_{t,\mu,h,L}})^m(J_{\alpha,L})\bigr]\psi\Bigr\rangle
 \ \le\ 8B^2(16B)^m\,m!.
\end{equation}
\item There exists a unique function \(\Pi\colon(0,\infty)\to\bbR\) such that along every sequence \((L_k,h_k,\psi_k)\) of translation-invariant normalized ground vectors \(\psi_k\) of \(H_{t,\mu,h_k,L_k}\) with \(L_k\to\infty\) and \(h_k\in[0,1]\), \(h_k\to0\), one has \(\lim_{k\to\infty}\Pi_{\alpha,L_k,h_k}(\nu;\psi_k)=\Pi(\nu)\) for both \(\alpha\in\{x,y\}\) and every \(\nu>0\).
\end{enumerate}
\end{lemma}
\begin{proof}
(1) Because \(\widehat H_{h,L}\psi=0\), one has \((\ad_{H_{t,\mu,h,L}})^m(J_{\alpha,L})\psi=\widehat H_{h,L}^m J_{\alpha,L}\psi\); when \(m\) is odd, \(K=(\ad_{H_{t,\mu,h,L}})^m(J_{\alpha,L})\) is skew-Hermitian (\(K^\dagger=-K\)), so
\[
 \bigl\langle\psi,[J_{\alpha,L},K]\psi\bigr\rangle
 =2\bigl\langle J_{\alpha,L}\psi,\widehat H_{h,L}^m J_{\alpha,L}\psi\bigr\rangle
 =2V_L M_{\alpha,m}.
\]
Both \(H_{t,\mu,h,L}\) and \(J_{\alpha,L}\) are translation sums over \(x\in\Lambda_L\) of at most \(7\) local monomials anchored at the origin (\(n_0\), \(b_0\), \(b_0^\dagger\), and the \(4\) directed nearest-neighbor hops), each of word length \(\le2\), spatial support size \(\le2\) (injectively projected into \(\Lambda_L\) for all \(L\in\bbN\) since \(L+3\ge3\)), and coefficient modulus \(\le|t|+|\mu|+1\) for \(h\in[0,1]\), so the single-origin \(\ell^1\) coefficient sum of each generator is at most \(B=7(|t|+|\mu|+1)\).
Writing \(J_{\alpha,L}=\sum_{x\in\Lambda_L}j_{\alpha,x}\), translation invariance of \(\psi\) allows us to fix the inner current density at the origin and cancel \(V_L^{-1}\) in~\eqref{eq:factorial-moment}, reducing \(2M_{\alpha,m}\) to \(\langle\psi,[J_{\alpha,L},(\ad_{H_{t,\mu,h,L}})^m(j_{\alpha,0})]\psi\rangle\): starting from \(j_{\alpha,0}\), we commute \(m\) times with \(H_{t,\mu,h,L}\) and once with \(J_{\alpha,L}\).
Commuting a single letter against all translates of a \(2\)-site monomial produces at most \(2\) overlapping translates, each contributing a difference of two monomials (factor \(4\)), while increasing word length by at most \(2\); by the Leibniz rule, at commutator depth \(n\) (where word lengths are \(\le 2(n+1)\)) the \(\ell^1\) coefficient sum grows by at most \(2(n+1)\cdot 4B=8B(n+1)\).
Iterating \(m+1\) times from initial weight \(\le B\) and dividing by \(2\) bounds \(M_{\alpha,m}\) by \(\frac{B}{2}(8B)^{m+1}(m+1)!\); using \((m+1)!=(m+1)m!\le 2^{m+1}m!\) gives \(M_{\alpha,m}\le 8B^2(16B)^m m!\).

(2) Along any such sequence \((L_k,h_k,\psi_k)\) with \(L_k\to\infty\) and \(h_k\to0\), comparing against any \(\eta\in\TT\) via~\eqref{eq:seam-bound} and bounding the field expectations via \(|m_{L_k}|,|\eta(b_0)|\le1\) gives \(e_{t,\mu}(\omega_{L_k,\psi_k})\le e_{t,\mu}(\eta)+\frac{8t}{L_k+3}+4h_k\), so every subsequential limit of \(\omega_{L_k,\psi_k}\) lies in \(\MM(t,\mu)\).
By neutral uniqueness (Theorem~\ref{thm:eos}(2)) and \(M_{x,m}=M_{y,m}\) at \(h=0\), for every odd \(m\) the moments \(M_{\alpha,m}^{(k)}\) converge to the same state- and axis-independent neutral value \(\mathcal P_{x,m}(0;\omega)\).

Given any two such spectral sequences \(\{(w_{i,1}^{(k)},\Delta_{i,1}^{(k)})\}\) and \(\{(w_{i,2}^{(k)},\Delta_{i,2}^{(k)})\}\) at fixed \(\nu>0\) whose odd moments satisfy \(M_m^{(k,1)}-M_m^{(k,2)}\to0\) and \(M_m^{(k,j)}\le M_0 R^m m!\) (\(M_0=8B^2\), \(R=16B\)), define for \(z\in\bbR\) the smooth oscillatory difference
\[
 F_k(z)=\sum_i w_{i,1}^{(k)}R_\nu(\Delta_{i,1}^{(k)})\cos(\Delta_{i,1}^{(k)}z)
       -\sum_i w_{i,2}^{(k)}R_\nu(\Delta_{i,2}^{(k)})\cos(\Delta_{i,2}^{(k)}z),
\]
so \(F_k(0)=\Pi_1^{(k)}(\nu)-\Pi_2^{(k)}(\nu)\) and \(F_k'(0)=0\).
Differentiating under the finite sum yields the exact algebraic cancellation
\[
 F_k^{(n+2)}(0)-\nu^2 F_k^{(n)}(0)
 =-\cos^{(n)}(0)\bigl(M_{n+1}^{(k,1)}-M_{n+1}^{(k,2)}\bigr),
\]
which vanishes identically when \(n\) is odd and equals \(\pm(M_{n+1}^{(k,1)}-M_{n+1}^{(k,2)})\to0\) (since \(n+1\) is odd) when \(n\) is even.
Hence \(\widetilde F_k(z)=F_k(z)-F_k(0)\cosh(\nu z)\) satisfies \(\lim_{k\to\infty}\widetilde F_k^{(n)}(0)=0\) for every \(n\in\bbN\).

Moreover, bounding \(R_\nu(x)\le\nu^{-1}\) for odd \(n\) and \(R_\nu(x)\le\nu^{-2}x\) for even \(n\) (using \((n+1)!\le 2^{n+1}n!\)) bounds \(|F_k^{(n)}(z)|\le M'(2R)^n n!\) uniformly for all \(z\in\bbR\) and \(n\in\bbN\), where \(M'=2(\nu^{-1}M_0+2\nu^{-2}M_0 R)\), so \(|\widetilde F_k^{(n)}(z)|\le\widetilde M\widetilde R^n n!\) on bounded intervals with \(\widetilde R=2R+\nu\).
Comparing \(\widetilde F_k^{(n)}(z)\) across short steps of fixed length \(\delta=(4\widetilde R)^{-1}\) (\(2\widetilde R\delta=1/2<1\)) via Taylor's theorem propagates \(\widetilde F_k^{(n)}(z)\to0\) step by step to every fixed \(z\ge0\).
Given any \(\varepsilon>0\), evaluate at \(z_\varepsilon=2(M'+1)/(\nu\varepsilon)\ge0\), where \(\cosh(\nu z_\varepsilon)>(1+\nu z_\varepsilon)/2\ge(M'+1)/\varepsilon\); for large \(k\), \(|F_k(z_\varepsilon)-F_k(0)\cosh(\nu z_\varepsilon)|<1\) and \(|F_k(z_\varepsilon)|\le M'\) imply \(|F_k(0)|\cosh(\nu z_\varepsilon)<M'+1\le\varepsilon\cosh(\nu z_\varepsilon)\), proving \(|F_k(0)|<\varepsilon\).
Applying this to interleaved sequences shows that \(\Pi_{\alpha,L_k,h_k}(\nu;\psi_k)\) is Cauchy and converges to a single common value \(\Pi(\nu)\).
\end{proof}

\subsection{Optical Drude weight bounds}\label{sec:drude-proof}

\begin{proof}[Proof of Theorem~\ref{thm:opt}(1)]
Let \(t>0\), \(\mu\in\mathcal I_t=(-4t,4t)\), and \(\omega\in\MM(t,\mu)\).
Reality and axis equality \(C_\omega(0,e_x)=C_\omega(0,e_y)=G(\omega)\in(0,r(\omega)]\) were proved in Section~\ref{sec:parity-agree} and Lemma~\ref{lem:interior-gibbs}(1).
For any translation-invariant normalized ground vector \(\psi\) of \(H_{t,\mu,h,L}\) (\(h\ge0\)) and \(\nu>0\), substituting the orthogonal test vector \(\chi=\widehat H_{h,L}(\widehat H_{h,L}^2+\nu^2 I)^{-1}J_{\alpha,L}\psi\) (\(\langle\chi,\psi\rangle=0\)) into~\eqref{eq:opt-var} and using \(x R_\nu(x)^2=\frac{x^2}{x^2+\nu^2}R_\nu(x)\le R_\nu(x)\) for \(x\ge0\) gives \(\langle\chi,\widehat H_{h,L}\chi\rangle\le V_L\Pi_{\alpha,L,h}(\nu;\psi)\), whence for every \(d\in\bbR\),
\begin{equation}\label{eq:Pnu-var}
 \Pi_{\alpha,L,h}(\nu;\psi)\ \le\ t\Bigl((1+d^2)G_{\alpha,L}+2d\,|m_L|^2\Bigr).
\end{equation}

By Theorem~\ref{thm:bec}, \(\rho_0=\rho_0(\omega)>r(\omega)/5000>0\), and there exists an extreme minimizer \(\eta\in\EE(t,\mu)\) with positive real order parameter \(\eta(b_0)=\sqrt{\rho_0}\).
For each \(k\in\bbN\), set \(h_k=1/(k+1)\in(0,1]\), choose \(L_k\ge k\) large enough that \(P_{L_k}(t,\mu)-P(t,\mu)+\frac{8t}{L_k+3}<h_k^2\), and choose a translation-invariant normalized ground vector \(\psi_k\) of \(H_{t,\mu,h_k,L_k}\).
Combining \(-P_{L_k}(t,\mu)\le e_{t,\mu}(\omega_{L_k,\psi_k})\) with the seam comparison \(e_{t,\mu}(\omega_{L_k,\psi_k})-2h_k\operatorname{Re}m_{L_k}\le -P(t,\mu)-2h_k\sqrt{\rho_0}+\frac{8t}{L_k+3}\) yields
\[
 2h_k\bigl(\sqrt{\rho_0}-\operatorname{Re}m_{L_k}\bigr)\ <\ h_k^2,
 \qquad\text{so}\qquad
 2\bigl(\sqrt{\rho_0}-\operatorname{Re}m_{L_k}\bigr)\ \le\ \frac{1}{k+1}\ \xrightarrow[k\to\infty]{}\ 0.
\]
Passing to a subsequential limit \(\xi\in\MM(t,\mu)\) of \(\omega_{L_k,\psi_k}\) gives \(|\xi(b_0)|\ge\operatorname{Re}\xi(b_0)\ge\sqrt{\rho_0}\) and \(G_{\alpha,L_k}\to G(\omega)\), while Lemma~\ref{lem:rigidity}(2) gives \(\Pi_{\alpha,L_k,h_k}(\nu;\psi_k)\to\Pi(\nu)\).
Taking \(d=-\rho_0/G(\omega)<0\) (so \(2d\,|\xi(b_0)|^2\le 2d\,\rho_0\)) in the limit of~\eqref{eq:Pnu-var} yields \(\Pi(\nu)\le t\bigl(G(\omega)-\rho_0^2/G(\omega)\bigr)\) for every \(\nu>0\).

Now consider zero field \(h=0\), where every normalized ground vector \(\psi\) of \(H_{t,\mu,L}\) is translation-invariant by Lemma~\ref{lem:box-sym}.
For each fixed \(\nu>0\), \(K_{\alpha,L}(\nu;\psi)=2t\,G(\omega_{L,\psi})-2\Pi_{\alpha,L,0}(\nu;\psi)\) converges to \(k(\nu):=2t\,G(\omega)-2\Pi(\nu)\) uniformly over all normalized ground vectors \(\psi\) of \(H_{t,\mu,L}\) as \(L\to\infty\) (otherwise counterexample ground vectors would form an \(h=0\) sequence violating Lemma~\ref{lem:rigidity}(2) or uniform neutral convergence).
Because \(0<\nu_1\le\nu_2\) implies \(0\le R_{\nu_2}(x)\le R_{\nu_1}(x)\) for all \(x\ge0\), \(0\le\Pi(\nu_2)\le\Pi(\nu_1)\) holds on \((0,\infty)\), so \(k(\nu)=2t\,G(\omega)-2\Pi(\nu)\) is monotone nondecreasing in \(\nu>0\) and satisfies
\[
 \frac{2t\,\rho_0^2}{G(\omega)}\ \le\ k(\nu)\ \le\ 2t\,G(\omega)\ \le\ 2t\,r(\omega).
\]
Monotonicity guarantees that \(D=\lim_{\nu\downarrow0}k(\nu)=\inf_{\nu>0}k(\nu)\) exists uniquely for both axes \(\alpha\in\{x,y\}\), so \(D_x(t,\mu)=D_y(t,\mu)=D\), and \(\rho_0>r(\omega)/5000\) with \(0<G(\omega)\le r(\omega)\) gives \(\frac{2t\rho_0^2}{G(\omega)}>\frac{2t(r(\omega)/5000)^2}{r(\omega)}=\frac{2t\,r(\omega)}{5000^2}\), proving~\eqref{eq:drude-chain}.
\end{proof}

\subsection{Dyadic Jastrow states near saturation}\label{sec:sat}

Near the lower band edge \(\mu\downarrow-4t\) (\(r=\rho\to0\)), the product trial state of Lemma~\ref{lem:interior-gibbs}(1) yields only \(\rho-G=O(\rho^2)\), which leaves an \(O(1)\) uncertainty in the ratio \(\rho_0/\rho\).
To achieve \(\rho-G=o(\rho^2)\) in two dimensions uniformly in the torus size \(L\), we introduce a Jastrow pair-product trial state built from multiscale dyadic ramps.

\begin{lemma}[Dyadic Jastrow bound on the hopping deficit]\label{lem:jastrow}
For every \(\varepsilon>0\) there exists \(\delta>0\) such that for every \(t>0\), \(\mu\in\mathcal I_t=(-4t,4t)\), and \(\omega\in\MM(t,\mu)\) with \(\rho(\omega)\le\delta\), one has \(\rho(\omega)-G(\omega)\le\varepsilon\,\rho(\omega)^2\).
\end{lemma}
\begin{proof}
On \(\Lambda_L\), let \(f\colon\Lambda_L\times\Lambda_L\to[0,1]\) be any symmetric pair factor with \(f(x,x)=0\) satisfying \(\sum_{z\in\Lambda_L}(1-f(x,z))\le C\) for all \(x\) and \(\sum_{z\in\Lambda_L}(f(x,z)-f(x+\pi_L(e_\alpha),z))^2\le R\) for all \(x,\alpha\).
For \(a\ge0\), normalize the Jastrow state \(\Psi_0(\sigma)=a^{|S(\sigma)|/2}\prod_{\{x,y\}\subset S(\sigma)}f(x,y)\) (\(S(\sigma)=\{x\in\Lambda_L : \sigma_x=1\}\), \(\Psi_0(\varnothing)=1\)) to a unit vector \(\psi=\Psi_0/\|\Psi_0\|\).
Because \(f(x,x)=0\), the exact insertion identity
\[
 (b_x\psi)(\sigma)=\sqrt{a}\,I_x(\sigma)\psi(\sigma),
 \qquad
 I_x(\sigma)=\prod_{y\in S(\sigma)}f(x,y)\in[0,1],
\]
holds on every configuration \(\sigma\in\{0,1\}^{\Lambda_L}\), whether site \(x\) is empty or occupied.
Toggle bijections \(S\mapsto S\cup\{y\}\) bound linear sums \(W_d(\sigma)=\sum_{y\in S(\sigma)}d(y)\) (\(d\ge0\)) under \(|\psi(\sigma)|^2\) by \(\mathbb E_\psi[W_d]\le a\sum_y d(y)\) and \(\mathbb E_\psi[W_d^2]\le a\sum_y d(y)^2+a^2(\sum_y d(y))^2\).
Using \(1-I_x(\sigma)\le\sum_{y\in S(\sigma)}(1-f(x,y))\) with \(1\le I_x(\sigma)^2+2(1-I_x(\sigma))\), and \(|I_x(\sigma)-I_{x'}(\sigma)|\le\sum_{z\in S(\sigma)}|f(x,z)-f(x',z)|\) with \(\sum_z|f(x,z)-f(x',z)|\le 2C\) across any nearest-neighbor bond \((x,x')\), yields
\[
 \langle\psi,n_x\psi\rangle=a\,\mathbb E_\psi[I_x^2]\ \ge\ a(1-2aC),
 \qquad
 \|(b_x-b_{x'})\psi\|^2=a\,\mathbb E_\psi\bigl[(I_x-I_{x'})^2\bigr]\ \le\ a^2\bigl(R+a(2C)^2\bigr).
\]
Comparing the trial energy per site against \(P_L(t,\mu)\to P(t,\mu)=(4t+\mu)\rho(\omega)-4t(\rho(\omega)-G(\omega))\) as \(L\to\infty\) and setting \(a=2\rho(\omega)\) whenever \(8\rho(\omega)C\le1\) (so \(a(1-2aC)\ge\rho(\omega)\) and \(4t+\mu>0\)) yields
\begin{equation}\label{eq:jastrow-excess}
 \rho(\omega)-G(\omega)\ \le\ 2\,\rho(\omega)^2\bigl(R+2\,\rho(\omega)(2C)^2\bigr).
\end{equation}

To construct \(f\) uniformly in \(L\), define the periodic \(\ell^\infty\) distance on \(\Lambda_L=(\bbZ/(L+3)\bbZ)^2\) by \(d_\infty(x,y)=\max_{j=1,2}\min(\bar z_j,L+3-\bar z_j)\), where \(\bar z_j\in\{0,\dots,L+2\}\) is the canonical residue of \((x-y)_j\bmod(L+3)\), for which \(|\{z\in\Lambda_L : d_\infty(x,z)<N\}|\le(2N)^2\) for every \(N\in\bbN\).
For any integer \(m\ge1\), average \(m\) dyadic ramps:
\[
 f_m(x,y)=\frac{1}{m}\sum_{j=0}^{m-1}\phi_{2^j}\bigl(d_\infty(x,y)\bigr),\qquad
 \phi_S(d)=\frac{\min\bigl(\max(d-S,0),S\bigr)}{S}.
\]
Because \(f_m(x,z)=1\) whenever \(d_\infty(x,z)\ge 2^m\), one has \(C\le|\{z : d_\infty(x,z)<2^m\}|\le(2\cdot 2^m)^2\).
Across a unit step \(|d-d'|\le1\), at most one dyadic ramp \(\phi_{2^j}\) can change (if \(\min(d,d')<2^k\), then \(\max(d,d')\le 2^k\), so all ramps with \(j\ge k\) vanish at both \(d\) and \(d'\), whereas if \(\min(d,d')\ge 2^k\) all ramps with \(j<k\) equal \(1\) at both \(d\) and \(d'\)), eliminating all cross terms:
\[
 \bigl(f_m(x,z)-f_m(x',z)\bigr)^2
 =\frac{1}{m^2}\sum_{j=0}^{m-1}\Bigl(\phi_{2^j}\bigl(d_\infty(x,z)\bigr)-\phi_{2^j}\bigl(d_\infty(x',z)\bigr)\Bigr)^2.
\]
At scale \(S=2^j\ge1\), the difference vanishes once \(d_\infty(x,z)\ge 3S\) (where \(d_\infty(x',z)\ge 3S-1\ge 2S\)) and has magnitude \(\le 1/S\) on the \(\le(6S)^2=36S^2\) sites inside \(d_\infty(x,z)<3S\), summing to at most \(36\) per scale and hence \(R\le 36m/m^2=36/m\).
Choosing \(m>144/\varepsilon\) (so \(2R<\varepsilon/2\)) and \(\delta=\min\bigl(\frac{1}{8C},\frac{\varepsilon}{8(2C)^2}\bigr)>0\) in~\eqref{eq:jastrow-excess} completes the proof.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:opt}(2)]
The density limits \(\lim_{\mu\downarrow-4t}\bar\rho_t(\mu)=0\) and \(\lim_{\mu\uparrow4t}\bar\rho_t(\mu)=1\) follow immediately from continuity of \(\bar\rho_t\) on \(\bbR\) and Lemma~\ref{lem:interior-gibbs}(2) (\(\bar\rho_t(-4t)=0\), \(\bar\rho_t(4t)=1\)).
Assume first \(\mu\in(-4t,0]\), so \(r=\rho(\omega)\le1/2\).
On odd-side tori \(L_k=2k\) with definite-number ground vectors \(\psi_k\) (\(\rho_{L_k}\le1/2\)), notice that \(w_p\le 4(1-\gamma_p)\) and, since \(-\mu/t\le4\) and \(G_{L_k}\le\rho_{L_k}\), \(M_p=8G_{L_k}+u d_{L_k}-4z_{L_k}\gamma_p\le 4-4z_{L_k}\gamma_p\le 4(1-z_{L_k}+(1-\gamma_p))\).
Fix any \(s>0\) and \(B_*>0\), and split each mode \(p\neq0\) into three cases:
\begin{enumerate}
\item if \(1-\gamma_p\ge s^2\), then \(a_p\le(1-\gamma_p)a_p/s^2\);
\item if \(1-\gamma_p<s^2\) and \(\sqrt{w_p}\,a_p\le B_*\), then \(\sqrt{w_p}\le 2s\) and \(a_p\le B_*/\sqrt{w_p}\);
\item if \(1-\gamma_p<s^2\) and \(\sqrt{w_p}\,a_p>B_*\), then \(B_*^2 a_p\le w_p a_p^2 c_p\le B_p M_p\le 4(1-z_{L_k}+s^2)B_p\).
\end{enumerate}
Summing over \(p\in\Lambda_{L_k}\setminus\{0\}\) using~\eqref{eq:shell-128} at cutoff \(2s\) (giving \(128(2s)B_*=256 B_* s\)) and \(V_{L_k}^{-1}\sum_p B_p\le G_{L_k}/2\), passing to \(k\to\infty\) (\(a_0/V_{L_k}\to\rho_0(\omega)\) and \(1-z(\omega)\le 1-((1-2r)^2-4G^2)\le 4r\) by~\eqref{eq:intro-z} and \(G\le r\)), yields
\begin{equation}\label{eq:depletion-3way}
 r-\rho_0(\omega)\ \le\ 256\,B_* s+\frac{2(4r+s^2)r}{B_*^2}+\frac{r-G(\omega)}{s^2}.
\end{equation}
Given any \(\varepsilon'>0\), set \(B_*=K\sqrt{r}\) and \(s=\delta_*\sqrt{r}\) with \(K=1+30/\varepsilon'\) and \(\delta_*=\min(1,\varepsilon'/(768 K))\), and apply Lemma~\ref{lem:jastrow} with \(\varepsilon_0=\varepsilon'\delta_*^2/3\) to obtain \(\delta_0>0\) such that \(r\le\delta_0\) implies \((r-\rho_0(\omega))/r\le 256 K\delta_*+10/K^2+\varepsilon_0/\delta_*^2\le\varepsilon'\).
Particle--hole conjugation transfers the identical threshold \(r(\omega)\le\delta_0\implies r(\omega)-\rho_0(\omega)\le\varepsilon' r(\omega)\) to \(\mu\in(0,4t)\).
Taking \(\varepsilon'=\varepsilon/3\) for any \(\varepsilon>0\) gives \(\rho_0(\omega)^2\ge r(\omega)^2(1-\frac23\varepsilon)>(1-\varepsilon)r(\omega)^2\), so~\eqref{eq:drude-chain} yields
\[
 1-\varepsilon\ <\ \frac{\rho_0(\omega)^2}{r(\omega)^2}
 \ \le\ \frac{\rho_0(\omega)^2}{G(\omega)r(\omega)}
 \ \le\ f_\alpha(t,\mu)
 \ \le\ \frac{G(\omega)}{r(\omega)}\ \le\ 1.
\]
Since \(\bar r_t(\mu)=\min(\bar\rho_t(\mu),1-\bar\rho_t(\mu))\to0\) at both \(\mu\downarrow-4t\) and \(\mu\uparrow4t\),~\eqref{eq:sat-limits} follows.
\end{proof}

\subsection{Physical interpretation}\label{sec:opt-phys}

The proofs of Theorems~\ref{thm:eos}--\ref{thm:opt} are complete as of Section~\ref{sec:sat}; here we briefly record the physical interpretation of~\eqref{eq:optical-order} and~\eqref{eq:drude-chain} (this spectral-measure continuation and transport discussion lies outside the formal Lean~4 specification).

At zero symmetry-breaking field on \(\Lambda_L\) with a normalized ground vector \(\psi_L\), setting \(d=0\) in~\eqref{eq:Pnu-var} and letting \(\nu\downarrow0\) at fixed \(L\) gives \(\sum_{\Delta_i>0}w_{\alpha,i}/\Delta_i\le t\,G(\omega_{L,\psi_L})\), so \(a_{\alpha,L}=2t\,G(\omega_{L,\psi_L})-2\sum_{\Delta_i>0}w_{\alpha,i}/\Delta_i\ge0\).
Hence
\[
 m_{\alpha,L}=a_{\alpha,L}\delta_0+\sum_{\Delta_i>0}\frac{w_{\alpha,i}}{\Delta_i}\bigl(\delta_{\Delta_i}+\delta_{-\Delta_i}\bigr)
\]
is an even nonnegative Borel measure on \(\bbR\) of total mass \(2t\,G(\omega_{L,\psi_L})\le 2t\) and second moment \(\int_\bbR E^2\dd m_{\alpha,L}(E)=2M_{\alpha,1}\le 256 B^3\), satisfying \(K_{\alpha,L}(\nu;\psi_L)=\int_\bbR\frac{\nu^2}{\nu^2+E^2}\dd m_{\alpha,L}(E)\) for all \(\nu>0\).
Uniform bounds on the mass and second moment yield a weak-star limit \(m_\alpha\) (uniquely determined and equal along both axes because \(k(\nu)=\int_\bbR\frac{\nu^2}{\nu^2+E^2}\dd m_\alpha(E)\) for all \(\nu>0\)), for which dominated convergence gives \(D_\alpha(0)=\lim_{\nu\downarrow0}k(\nu)=m_\alpha(\{0\})\).
Defining the upper-half-plane complex uniform conductivity \(\sigma_\alpha(z)=\ii\int_\bbR\frac{\diff m_\alpha(E)}{z-E}\) (\(\operatorname{Im}z>0\), matching \(\sigma_\alpha(\ii\nu)=k(\nu)/\nu\) by evenness of \(m_\alpha\)) separates the response into an ideal ballistic pole and a regular spectral part:
\[
 \sigma_\alpha(z)=\frac{\ii D_\alpha(0)}{z}+\ii\int_{\bbR\setminus\{0\}}\frac{\diff m_\alpha(E)}{z-E},
\]
so \(\operatorname{Re}\sigma_\alpha(E+\ii\epsilon)\dd E\) converges weakly as \(\epsilon\downarrow0\) to \(\pi\,m_\alpha(\diff E)=\pi D_\alpha(0)\delta_0(\diff E)+\pi\,m_\alpha|_{\bbR\setminus\{0\}}(\diff E)\)~\cite{kohn,swz-prl,swz}.
As analyzed by Scalapino, White, and Zhang~\cite{swz-prl,swz}, the optical Drude weight \(D_\alpha(0)\) characterizes the uniform dynamic current response (zero wavevector followed by frequency \(\to0\) after the infinite-volume limit), whereas the static transverse current response (transverse wavevector \(\to0\) at zero frequency) involves a different order of limits.
Our bound \(D_\alpha(0)\ge 2t\rho_0^2/G>0\) establishes ballistic zero-temperature charge transport directly for the uniform optical response across all fillings \(0<\rho<1\), while Section~\ref{sec:sat} proves independently that both condensate depletion and optical weight depletion vanish asymptotically (\(\rho_0/r\to1\) and \(f_\alpha\to1\)) in the dilute particle (\(\rho\to0\)) and dilute hole (\(\rho\to1\)) limits, relevant to ultracold hard-core bosons in two-dimensional optical lattices and easy-plane spin-\(1/2\) quantum magnets near field saturation~\cite{alssy,bernardet,coletta}.

\section{Conclusion}\label{sec:conc}

At every filling strictly between \(0\) and \(1\) (\(-4t<\mu<4t\), \(t>0\)), the two-dimensional square-lattice hard-core Bose gas exhibits both zero-momentum off-diagonal long-range order (\(\rho_0>r/5000>0\)) and a strictly positive isotropic optical Drude weight (\(D_x(0)=D_y(0)\ge 2t\rho_0^2/G>2tr/5000^2\)), extending rigorous ground-state condensation results beyond the reflection-positive half-filling point \(\mu=0\)~\cite{kls-xy,alssy}.
All translation-invariant ground states agree on every charge-neutral observable, the extreme translation-invariant ground states form a single \(U(1)\) phase circle, the zero-temperature Gibbs cooling limit converges without passing to subsequences, and the zero-temperature pressure \(P(t,\cdot)\) belongs to \(C^1(\bbR)\) with filling \(\bar\rho_t=\partial_\mu P\) increasing strictly from \(0\) to \(1\) across \((-4t,4t)\).
Near either saturation edge \(\mu\downarrow-4t\) or \(\mu\uparrow4t\), quantum depletion vanishes asymptotically (\(\rho_0/r\to1\) and \(D_\alpha(0)/(2tr)\to1\)).
All main theorems hold without assuming ground-state nondegeneracy, uniform finite-volume spectral gaps, or external symmetry-breaking fields in the limit definitions, and have been formally verified in Lean~4.36.0 (Appendix~\ref{sec:cert}).

Several open problems arise naturally from these results: extending the folded two-copy and commuting-gate framework to nonzero nearest-neighbor density--density interactions across the easy-plane XXZ phase diagram, determining whether the uniform optical Drude weight \(D_\alpha(0)\) coincides with the static transverse superfluid response in the thermodynamic limit, and sharpening the quantitative lower bound \(r/5000\) toward quantum Monte Carlo benchmarks~\cite{bernardet,coletta}.

\appendix
\section{Certified Radial Quadrature and Polynomial Positivity}\label{app:quad}

This appendix records the chord-widened trapezoid upper bounds, integer node generation rules, polynomial positivity decompositions, and density-interpolation remainder estimates used in Sections~\ref{sec:trial-gates} and~\ref{sec:two-regimes}.
The Lean~4 kernel verifies the rational quadrature bounds, the explicit nonnegative polynomial decompositions, and the \(24\) rational vertex inequalities recorded below by exact integer and rational arithmetic; in Section~\ref{app:poly} we also note an independent rational Bernstein positivity check of the two middle-density polynomials directly from Table~\ref{tab:mesh-rules}.

\subsection{Chord-widened radial trapezoid rule}\label{app:mesh}

Rescaling \(s=s_0 x\) (\(x\in[0,1]\)) in~\eqref{eq:radial-master} represents each radial integral in the form \(s_0\,\mathrm{area}(p)\) for a six-parameter profile \(p=(\delta,e,c_0,c_1,c_2,y')\) satisfying \(\delta\ge0\), \(e\ge0\), and \(\delta+e<1\) (\tagname{XY/Quadrature.lean}), where \(H(x)=\delta x^2\) and
\[
 \begin{aligned}
  d_2(x,\tau)&=1-H(x)+\tfrac12 H(x)\tau>0,\qquad
  j_2(x,\tau)=1-H(x)+\tfrac14 H(x)^2\tau-e>0,\\
  \mathrm{num}_p(x,\tau)&=c_0+c_1 x^2+c_2 x^4-y'x\sqrt{d_2(x,\tau)},\qquad
  \mathrm{den}_p(x,\tau)=\sqrt{d_2(x,\tau)}\sqrt{j_2(x,\tau)},\\
  \mathrm{val}_p(x,\tau)&=\frac{[\mathrm{num}_p(x,\tau)]_+^2}{\mathrm{den}_p(x,\tau)},\qquad
  \mathrm{area}(p)=\int_0^1\frac13\sum_{\tau\in\{0,1/2,1\}}\mathrm{val}_p(x,\tau)\dd x.
 \end{aligned}
\]
For shifts \(E_0,J_0\ge0\), denote by \(\tilde p=\mathrm{widen}(p;E_0,J_0)=(\delta,e+J_0,c_0+E_0,c_1,c_2,y')\) the widened profile.

\begin{lemma}[Chord-widened trapezoid upper bound]\label{lem:trap}
Let \(n\ge1\) be an integer and let \(p=(\delta,e,c_0,c_1,c_2,y')\) satisfy \(\delta\ge0\), \(e\ge0\), \(c_2\ge0\), \(y'\ge0\), and \(c_1\ge -B\) for some \(B\ge0\).
Whenever \(E_0\ge\frac{B}{4n^2}\), \(J_0\ge\frac{1}{8n^2}\), and \(\delta+e+J_0<1\), one has
\begin{equation}\label{eq:trap-upper}
 \mathrm{area}(p)\ \le\ \mathrm{trap}_n(\tilde p)
 :=\frac{1}{2n}\sum_{i=0}^n \lambda_{n,i}\,\frac13\sum_{j\in\{0,1,2\}}\mathrm{val}_{\tilde p}\Bigl(\frac{i}{n},\,\frac{j}{2}\Bigr),
\end{equation}
where \(\lambda_{n,0}=\lambda_{n,n}=1\) and \(\lambda_{n,i}=2\) for \(1\le i\le n-1\).
\end{lemma}
\begin{proof}
On any grid panel \([l,h]=[i/n,(i+1)/n]\subset[0,1]\) (\(h-l=1/n\)), write \(x=al+bh\) (\(a,b\ge0,\ a+b=1\)) and fix \(\tau\in[0,1]\).
Elementary chord identities give \(al^2+bh^2-x^2=ab(h-l)^2\le(h-l)^2/4\) and
\[
 0\ \le\ al^4+bh^4-x^4
 =a(l-x)^2(l^2+2lx+3x^2)+b(h-x)^2(h^2+2hx+3x^2)
 \ \le\ 6(al^2+bh^2-x^2).
\]
Writing \(c_1 x^2=(c_1+B)x^2-Bx^2\) with \(c_1+B\ge0\) gives \(c_1 x^2+c_2 x^4\le a(c_1 l^2+c_2 l^4)+b(c_1 h^2+c_2 h^4)+B(h-l)^2/4\).
Meanwhile, \(x\mapsto d_2(x,\tau)\) is concave and nonincreasing on \([0,1]\) (\(1-\tau/2\ge0\)), so concavity of \(\sqrt{\cdot}\) and \((h-l)(\sqrt{d_2(l,\tau)}-\sqrt{d_2(h,\tau)})\ge0\) give
\[
 al\sqrt{d_2(l,\tau)}+bh\sqrt{d_2(h,\tau)}
 \ \le\ x\bigl(a\sqrt{d_2(l,\tau)}+b\sqrt{d_2(h,\tau)}\bigr)
 \ \le\ x\sqrt{d_2(x,\tau)};
\]
since \(y'\ge0\) and \(E_0\ge B/(4n^2)\), we obtain \(\mathrm{num}_p(x,\tau)\le a\,\mathrm{num}_{\tilde p}(l,\tau)+b\,\mathrm{num}_{\tilde p}(h,\tau)\).
Similarly, because \(\delta<1\) and \(\tau\in[0,1]\) imply \(\frac32\delta^2\tau-\delta\le\frac12\), one has
\[
 a\,j_{2,\tilde p}(l,\tau)+b\,j_{2,\tilde p}(h,\tau)-j_{2,p}(x,\tau)
 \ \le\ \frac12(al^2+bh^2-x^2)-J_0
 \ \le\ \frac{1}{8n^2}-J_0\ \le\ 0,
\]
and Cauchy--Schwarz gives \(a\,\mathrm{den}_{\tilde p}(l,\tau)+b\,\mathrm{den}_{\tilde p}(h,\tau)\le\mathrm{den}_p(x,\tau)\).
Joint convexity of \((X,P)\mapsto[X]_+^2/P\) yields \(\mathrm{val}_p(x,\tau)\le a\,\mathrm{val}_{\tilde p}(l,\tau)+b\,\mathrm{val}_{\tilde p}(h,\tau)\); integrating over \(x\in[i/n,(i+1)/n]\) and summing over \(0\le i<n\) proves~\eqref{eq:trap-upper}.
\end{proof}

At integer scale \(S_0=10^8\), suppose \(\tilde p\) has rational denominator parameters \(\delta=\hat\delta/S_0\) and \(e+J_0=\hat e/S_0\) (\(\hat\delta,\hat e\in\bbN\)).
For any \(m\in\bbN\), eight integer Newton steps \(t_{r+1}=\bigl\lfloor(t_r+\lfloor m/t_r\rfloor)/2\bigr\rfloor\) (\(0\le r<8\)) starting from \(t_0=S_0\) generate an integer lower approximation \(R(m)=\min(t_8,\lfloor m/t_8\rfloor)\) to \(\sqrt m\).
At each node \((i,j)\) (\(0\le i\le n,\ j\in\{0,1,2\}\)), with \(d_{2,i,j}=d_2(i/n,j/2)\) and \(j_{2,\tilde p,i,j}=j_{2,\tilde p}(i/n,j/2)\), set
\[
 d_{i,j}=R\bigl(\lfloor S_0^2 d_{2,i,j}\rfloor\bigr),\qquad
 q_{i,j}=R\bigl(\lfloor S_0^2 j_{2,\tilde p,i,j}\rfloor\bigr),\qquad
 w_{i,j}=\Bigl\lfloor\frac{S_0^3}{d_{i,j}q_{i,j}}\Bigr\rfloor+1.
\]
Across all \(3(129+6\cdot33)=981\) nodes of the seven mesh rules in Table~\ref{tab:mesh-rules}, the Lean kernel verifies directly by exact integer arithmetic (\tagname{decide +kernel}) the two integer inequalities \(0<d_{i,j}^2\le S_0^2 d_{2,i,j}\) and \(S_0^4\le d_{i,j}^2 w_{i,j}^2 j_{2,\tilde p,i,j}\), certifying
\[
 \frac{d_{i,j}}{S_0}\ \le\ \sqrt{d_2\Bigl(\frac{i}{n},\,\frac{j}{2}\Bigr)},\qquad
 1\ \le\ \frac{w_{i,j}}{S_0}\,\mathrm{den}_{\tilde p}\Bigl(\frac{i}{n},\,\frac{j}{2}\Bigr).
\]
Since \(y'\ge0\) and \(i/n\ge0\), replacing \(\sqrt{d_2(i/n,j/2)}\) by \(d_{i,j}/S_0\) enlarges \(\mathrm{num}_{\tilde p}(i/n,j/2)\) to \(X_{i,j}=\tilde c_0+c_1(i/n)^2+c_2(i/n)^4-y'(i/n)(d_{i,j}/S_0)\) (\(\tilde c_0=c_0+E_0\)), and \([\mathrm{num}_{\tilde p}]_+^2/\mathrm{den}_{\tilde p}\le(w_{i,j}/S_0)X_{i,j}^2\).
Forming \(v_{i,j}=(n^4 S_0,\,i^2 n^2 S_0,\,i^4 S_0,\,d_{i,j}i n^3)^{\mathsf T}\in\bbN^4\) and accumulating the symmetric \(4\times4\) matrix \(M=\sum_{i=0}^n\sum_{j=0}^2 \lambda_{n,i}w_{i,j}v_{i,j}v_{i,j}^{\mathsf T}\) aggregates \(\mathrm{trap}_n(\tilde p)\) into the \(10\) upper-triangular entries \(\mathcal F=(M_{aa},M_{ab},M_{ac},M_{ad},M_{bb},M_{bc},M_{bd},M_{cc},M_{cd},M_{dd})\in\bbN^{10}\) via \(\tilde v^{\mathsf T}M\tilde v\) on \(\tilde v=(\tilde c_0,c_1,c_2,-y')^{\mathsf T}\):
\begin{equation}\label{eq:quad-form10}
 \mathrm{area}(p)\ \le\ \mathcal Q_n(\mathcal F;\tilde p)
 :=\frac{\begin{aligned}
   &M_{aa}\tilde c_0^2+M_{bb}c_1^2+M_{cc}c_2^2+M_{dd}(y')^2\\[-2pt]
   &\quad+2\bigl(M_{ab}\tilde c_0 c_1+M_{ac}\tilde c_0 c_2+M_{bc}c_1 c_2-(M_{ad}\tilde c_0+M_{bd}c_1+M_{cd}c_2)y'\bigr)
  \end{aligned}}{6\,n^9\,S_0^3}.
\end{equation}
Table~\ref{tab:mesh-rules} lists all seven certified mesh rules in \tagname{XY/Quadrature.lean}; all \(70\) entries of their \(10\)-term quadratic forms are uniquely determined by \((n,\hat\delta,\hat e)\) via the formula above.

\begin{table}[!htbp]
\centering
\caption{The seven kernel-certified radial quadrature rules in \tagname{XY/Quadrature.lean} (scale \(S_0=10^8\), \(\delta=\hat\delta/S_0\), \(e_{\mathrm{grid}}=\hat e/S_0\)), showing the mesh size \(n\) and the outer diagonal quadratic-form coefficients \(M_{aa}\) and \(M_{dd}\) of~\eqref{eq:quad-form10}.}\label{tab:mesh-rules}
\fontsize{6.6pt}{8.4pt}\selectfont
\renewcommand{\arraystretch}{1.14}
\setlength{\tabcolsep}{3.0pt}
\begin{tabular}{@{}lrrrlr@{}}
\toprule
Quadrature rule & \(n\) & \(\hat\delta\) & \(\hat e\) & \(M_{aa}\) & \(M_{dd}\) \\
\midrule
\tagname{middleRule}      & \(128\) & \(96040000\) & \(800\)     & \(9876358471472061550392508416\times10^{16}\) & \(20476316829301935460692432577941759481348096\) \\
\tagname{lower1LeftRule}  & \(32\)  & \(0\)        & \(2272500\) & \(21354660158151245955072\times10^{16}\)      & \(7121695746102197747712\times10^{16}\) \\
\tagname{lower1RightRule} & \(32\)  & \(60084800\) & \(2272500\) & \(27064443777425732534272\times10^{16}\)      & \(75713673707172321920052946130522079232\) \\
\tagname{lower2LeftRule}  & \(32\)  & \(53259300\) & \(566500\)  & \(25813257349641451601920\times10^{16}\)      & \(74089796872834631703483167795572637696\) \\
\tagname{lower2RightRule} & \(32\)  & \(83021850\) & \(566500\)  & \(31424994298796617760768\times10^{16}\)      & \(76985733202334082793884848420600938496\) \\
\tagname{lower3LeftRule}  & \(32\)  & \(78397600\) & \(136500\)  & \(30049781664174506508288\times10^{16}\)      & \(76115671527122415231544683204064575488\) \\
\tagname{lower3RightRule} & \(32\)  & \(92450000\) & \(136500\)  & \(35225031208591482159104\times10^{16}\)      & \(77806611999356758014448442483962544128\) \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Polynomial positivity certificates}\label{app:poly}

Four explicit polynomial positivity identities complete Lemma~\ref{lem:trial-T} and Case~1 of Theorem~\ref{thm:bec}(1):
\begin{enumerate}
\item \emph{Parabolic bond-gate bound (\tagname{parabola\_nonneg} in \tagname{XY/TrialEstimate.lean}).}
Set \(x=(1-2s)^2\in[0,1]\), \(Z_{\mathrm p}=1-x\), \(D_{\mathrm p}=6+2x\) (so \(v(s)=Z_{\mathrm p}/D_{\mathrm p}\)), and \(P_{\mathrm p}=D_{\mathrm p}^2-Z_{\mathrm p}^2>0\).
Clearing denominators gives \(10\,880\,000\,P_{\mathrm p}^4 D_{\mathrm p}^6[T(s)-(\frac{5379}{20000}-\frac{625}{2176}x)]=\Delta_{\mathrm{par}}(x)\), where
\[
 \begin{aligned}
  15^{15}\Delta_{\mathrm{par}}(x)
  ={}&12\,746\,740\,831\,218\,765\,557\,110\,199\,563\,520\\
   &+77\,952\,954\,670\,111\,324\,784\,023\,567\,948\,800\,x
    +(15x-2)^2\sum_{k=0}^{13}c_k x^k
 \end{aligned}
\]
with strictly positive integer coefficients \(c_0=56\,901\,927\,143\,801\,623\,307\,988\,075\,109\,120\) through \(c_{13}=22\,042\,138\,257\,421\,875\,000\,000\,000>0\), certifying \(\Delta_{\mathrm{par}}(x)>0\) for all \(x\ge0\).

\item \emph{Quartic low-density bond-gate bound (\tagname{homogeneous\_trial} in \tagname{XY/TrialEstimate.lean}).}
In homogeneous variables \(a=s\ge0\) and \(b=1-2s\ge0\) with \(d=2a+b=1\), set \(Z_{\mathrm{h}}=a(d-a)\), \(D_{\mathrm{h}}=2(d^2-Z_{\mathrm{h}})\), and \(P_{\mathrm{h}}=D_{\mathrm{h}}^2-Z_{\mathrm{h}}^2\).
Evaluating at \(d=1\), \(200\,P_{\mathrm{h}}^4 D_{\mathrm{h}}^6[T(s)-(s-s^2 Q(s))]=\sum_{j=3}^{32}\alpha_j a^j b^{32-j}\) expands as a \(30\)-term homogeneous degree-\(32\) polynomial whose coefficients \(\alpha_3=16\,384\), \(\alpha_4=831\,488,\dots,\alpha_{32}=206\,245\,900\,000\) are all strictly positive integers.

\item \emph{Middle-density lower and upper \(p_*\)-endpoint certificates (\tagname{lower\_gain} and \tagname{upper\_gain} in \tagname{XY/MiddleDensity.lean}).}
On \(5/16\le r\le1/2\) (with \(Z=d^2-4G^2\ge -1\) as in Lemma~\ref{lem:radial}), the profile associated with~\eqref{eq:middle-A} and \(s_0=49/50\) has \(\delta=(49/50)^2=2401/2500\), \(e=0\), \(A(1)=\frac85(1-\frac{396001}{10^7})=\frac{9603999}{6250000}\), and
\[
 \begin{aligned}
  c_0&=A(1)+\frac{p_*-4Z}{9},&\qquad
  c_1&=\delta\Bigl(\frac49 Z-\frac45\Bigl(3-\frac{396001}{10^7}\Bigr)\Bigr)\ge -5,\\
  c_2&=\frac45\delta^2>0,&\qquad
  y'&=\frac{196}{150}d\ge0
 \end{aligned}
\]
(using \(Z\ge -1\)), so Lemma~\ref{lem:trap} applies at \(n=128\), \(B=5\) with \(E_0=\frac{1}{12500}\ge\frac{5}{4\cdot128^2}\) and \(J_0=\frac{1}{125000}\ge\frac{1}{8\cdot128^2}\) (\(\hat\delta=96040000\), \(\hat e=800\)).
Using \(\pi>314159/100000\), define
\[
 \mathcal G(d,u,p_*)=\frac{8}{3}\cdot\frac{314159}{100000}\Bigl(\mathcal S(d,u,p_*)-\frac{1}{5000}\Bigr)
  -\frac{49}{50}\,\mathcal Q_{128}\bigl(\mathcal F_{\mathrm{mid}};\tilde p(d,u,p_*)\bigr).
\]
In unit-square coordinates \((x,w)=(8d/3,u/4)\in[0,1]^2\), multiplying \(\mathcal G\bigl(\frac{3x}{8},4w,8(\frac{5379}{20000}+\frac{272}{1250}w^2)\bigr)\) by \(122\,634\,160\,443\,791\,958\,343\,680\times10^{34}\) yields a \(40\)-term sum of products of \(x^i(1-x)^j w^k(1-w)^m\) and squares of linear forms \((-5x+12w)^2,(-x+2w)^2,(-3x+8w)^2,(-7x+16w)^2,(-9x+1+16w)^2,(4x-1)^2,(2x-1)^2\) with strictly positive integer coefficients (\tagname{lower\_gain}).
Similarly, multiplying \(\mathcal G(\frac{3x}{8},4w,4)\) by \(3\,562\,417\,673\,994\,240\times10^{33}\) yields a \(19\)-term Bernstein-monomial sum with positive constant floor \(245\,098\,666\,942\,341\,367\,481\,645\,741\,113\,830\,907\,757\,758\,275\,999>0\) (\tagname{upper\_gain}).
As an independent check outside the Lean proof (which uses the explicit \(40\)-term and \(19\)-term decompositions above), expanding both integer-scaled polynomials directly from \(\mathcal F_{\mathrm{mid}}\) and expressing them in the tensor-product Bernstein basis of bidegree \((4,8)\) across the \(16\) subsquares \([i/4,(i+1)/4]\times[j/4,(j+1)/4]\) and of bidegree \((4,4)\) on \([0,1]^2\), respectively, yields strictly positive rational Bernstein coefficients throughout.
\end{enumerate}

\subsection{Dilute strip interpolation and vertex checks}\label{app:dilute-interp}

On each dilute strip \([l,h]\subset[0,5/16]\) of Table~\ref{tab:strips} (\(\Delta=h-l>0\), \(c=S^2\), \(C_*=c-10^{-5}\)), notice that \(Q(h)\le Q(5/16)=2209/2560<1\), so \(q\in[0,Q(h)]\subset[0,1]\).
The rescaled profile at \((r,q,y)\) (\tagname{XY/LowDensity.lean}) has \(\delta(r)=cr\), \(e=0\), \(c_2=0\), \(y'(r)=4b_* S(1-2r)\ge0\), and
\[
 \begin{aligned}
  c_0(r)&=L_* C_*+b_*^2 M(r,q,y),&\qquad
  M(r,q,y)&=16-8qr-y(1-2r)-16qr^2(2-qr),\\
  c_1(r)&=c\bigl(-L_*+4b_*^2 Z(r,q)\bigr),&\qquad
  Z(r,q)&=1-4r+8qr^3-4q^2 r^4\ge -1.
 \end{aligned}
\]

For \(r=al+bh\) (\(a,b\ge0,\ a+b=1\)), write \(\mathcal E_f=af(l)+bf(h)-f(r)\).
Using the secant identities \(\xi^3-r^3-3r^2(\xi-r)=(\xi-r)^2(\xi+2r)\) and \(\xi^4-r^4-4r^3(\xi-r)=(\xi-r)^2(\xi^2+2\xi r+3r^2)\) for \(\xi\in\{l,h\}\) and \(r\in[0,5/16]\), where \(0\le\xi+2r\) and \(\xi^2+2\xi r+3r^2\le 2(\xi+2r)\), one has \(0\le \mathcal E_{r^3}\) and \(\mathcal E_{r^4}\le 2\mathcal E_{r^3}\), whence \(q \mathcal E_{r^4}\le 2\mathcal E_{r^3}\) for \(q\in[0,1]\).
Therefore \(\mathcal E_Z=4q(2\mathcal E_{r^3}-q \mathcal E_{r^4})\ge0\) (convexity of \(r\mapsto Z(r,q)\)) and \(\mathcal E_M=-32q \mathcal E_{r^2}+16q^2 \mathcal E_{r^3}\ge -8\Delta^2\) (since \(\mathcal E_{r^2}=ab\Delta^2\le\Delta^2/4\)).
Across \(x,\tau\in[0,1]\), \(d_2(r)=1-crx^2(1-\tau/2)\) is affine in \(r\) and bounded below by \(1-cr\), so \(U^2\le 1-cl\) and \(V^2\le 1-ch\) (\(U,V>0\)) give \(\sqrt{d_2(l)}-\sqrt{d_2(h)}=\frac{d_2(l)-d_2(h)}{\sqrt{d_2(l)}+\sqrt{d_2(h)}}\le R_*\Delta\) with \(R_*=c/(U+V)\).
Concavity of \(\sqrt{d_2}\) then gives
\[
 \begin{aligned}
  a(1-2l)\sqrt{d_2(l)}+b(1-2h)\sqrt{d_2(h)}
  &\ \le\ (1-2r)\sqrt{d_2(r)}+2ab\Delta\bigl(\sqrt{d_2(l)}-\sqrt{d_2(h)}\bigr)\\
  &\ \le\ (1-2r)\sqrt{d_2(r)}+\frac12 R_*\Delta^2,
 \end{aligned}
\]
while \(\mathcal E_{j_2}\le\frac14 c^2\Delta^2/4=(c\Delta)^2/16\le e\).
Choosing \(E\ge\Delta^2(8b_*^2+2b_* S R_*)\) in Table~\ref{tab:strips} therefore ensures
\[
 \mathrm{area}\bigl(p(r,q,y)\bigr)
 \ \le\ a\,\mathrm{area}\bigl(\mathrm{widen}(p(l,q,y);E,e)\bigr)+b\,\mathrm{area}\bigl(\mathrm{widen}(p(h,q,y);E,e)\bigr).
\]

At each of the six strip endpoints \(r\in\{0,\,17/100\}\), \(\{17/100,\,53/200\}\), and \(\{53/200,\,5/16\}\), Table~\ref{tab:strips} satisfies \(c(L_*+4b_*^2)\le3\), so \(c_1(r)\ge -c(L_*+4b_*^2)\ge -3\) (\(B=3\)); widening further by \((E_0,J_0)=(3/4000,1/8000)\) (\(\ge(3/(4\cdot32^2),1/(8\cdot32^2))\)) matches the six \(n=32\) mesh rules of Table~\ref{tab:mesh-rules}.
Evaluating \(8b_*\cdot\frac{314159}{100000}(\frac{\mathcal S}{r}-\frac{1}{1000})-S\,\mathcal Q_{32}(\mathcal F;\tilde p)\ge0\) at the \(4\) corners \((0,0)\), \((0,18Q(3h/2))\), \((Q(h),4Q(h))\), and \((Q(h),18Q(3h/2)-8Q(h))\) of~\eqref{eq:qy-trap} across all \(6\) strip endpoints yields \(24\) exact rational inequalities verified in Lean, completing Case~2 of Theorem~\ref{thm:bec}(1) (an independent rational evaluation across the \(24\) vertices places the minimum slack on strip~3 at \(r=5/16\), \((q,y)=(Q(5/16),4Q(5/16))=(2209/2560,2209/640)\), equal to \(0.01866\) to five decimal places).

\section{Formal Verification in Lean~4}\label{sec:cert}

The Lean~4.36.0 development proves all twelve public theorems of the specification, including the exact polynomial identities and rational quadrature estimates recorded in Appendix~\ref{app:quad}, without external numerical files, solver certificates, or runtime scripts.
The public specification file \tagname{Challenge.lean} imports \tagname{Mathlib} alone and states the microscopic Hamiltonian, limit definitions, and twelve target theorems independently of all internal proof machinery.

\subsection{Module correspondence}

Table~\ref{tab:cert} maps each section of this paper to the verifying modules under \tagname{XY/} in the accompanying Lean~4 formalization repository.

\begin{table}[!htbp]
\centering
\caption{Correspondence between the proof components of this paper and all 34 verifying Lean~4 modules under \tagname{XY/}.}\label{tab:cert}
\footnotesize
\renewcommand{\arraystretch}{1.08}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.31\linewidth}>{\raggedright\arraybackslash}p{.65\linewidth}@{}}
\toprule
Proof component \& sections & Verifying Lean~4 modules under \tagname{XY/} \\
\midrule
Model, states, pressure, cooling, endpoints\newline(Secs.~\ref{sec:model},~\ref{sec:thermo-prelim},~\ref{sec:eos-phases}) & \tagname{Model.lean}, \tagname{FiniteState.lean}, \tagname{Thermodynamics.lean}, \tagname{Gibbs.lean}, \tagname{Pressure.lean}, \tagname{LocalAlgebra.lean} (seam bound \(8|t|/(L+3)\), thermal excess \(1/\beta\), pair ceiling~\eqref{eq:pair-ceiling}, \(P\in C^1\) and plateau-free \(\bar\rho_t\)) \\
Clustering, \(U(1)\) symmetry, folded uniqueness\newline(Secs.~\ref{sec:clustering}--\ref{sec:parity-agree},~\ref{sec:eos-phases}) & \tagname{Clustering.lean}, \tagname{Symmetry.lean}, \tagname{Fold.lean}, \tagname{Exchange.lean}, \tagname{Comparison.lean}, \tagname{Paths.lean}, \tagname{SectorSigns.lean}, \tagname{Agreement.lean} (exchange bound \(258\delta^2+16\varepsilon_L\), \(2\times2\) plaquette connectivity, neutral agreement, longitudinal bound~\eqref{eq:intro-z}) \\
Folded Peierls twist, cubic IR, odd-torus ODLRO\newline(Sec.~\ref{sec:infrared}) & \tagname{Variation.lean}, \tagname{Characters.lean}, \tagname{Fourier.lean}, \tagname{Moments.lean}, \tagname{Condensation.lean} (two-channel phase deformation, bubble/cubic bounds~\eqref{eq:bubble-cubic}, \(128s\) shell estimate~\eqref{eq:shell-128}, pointwise ODLRO limit) \\
Even-torus gates, radial quadrature, \(\rho_0>r/5000\)\newline(Secs.~\ref{sec:trial-gates}--\ref{sec:two-regimes}, App.~\ref{app:quad}) & \tagname{TrialState.lean}, \tagname{TrialEstimate.lean}, \tagname{Duality.lean}, \tagname{Continuum.lean}, \tagname{Integral.lean}, \tagname{Quadrature.lean}, \tagname{MiddleDensity.lean}, \tagname{LowDensity.lean}, \tagname{Quantitative.lean} (commuting gates, \(3\)-point angular bound, Table~\ref{tab:strips}--Table~\ref{tab:mesh-rules}, \(24\) dilute vertex checks) \\
Factorial moment determinacy, optical Drude, saturation\newline(Secs.~\ref{sec:rigidity}--\ref{sec:sat}) & \tagname{Kubo.lean}, \tagname{CurrentBounds.lean}, \tagname{SpectralLines.lean}, \tagname{OpticalResponse.lean}, \tagname{DiluteEnergy.lean}, \tagname{Saturation.lean} (\(8B^2(16B)^m m!\) bound, \(\cosh(\nu z)\) Taylor continuation, \(h_k=1/(k+1)\) selection, dyadic Jastrow \(R=36/m\), \(f_\alpha\to1\)) \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Public theorem inventory and multi-kernel replay}

All twelve public specification theorems, stated independently in \tagname{Challenge.lean} and proved in \tagname{Solution.lean}, were verified under Lean~4.36.0 (\tagname{leanprover/lean4:v4.36.0}) against \tagname{Mathlib}~v4.36.0 (pinned at commit \tagname{fc4f59e577feb1a4956671bc04ac18aaaf8cd842}).
While \tagname{Challenge.lean} intentionally uses twelve omitted-proof (\tagname{sorry}) stubs to state the problem specification independently of any solution module (and \tagname{Solution.lean} never imports \tagname{Challenge.lean}), every target theorem in \tagname{Solution.lean} is proved without \tagname{sorry} (\tagname{sorryAx}) or \tagname{native\_decide}.

The bundled verification driver \tagname{./scripts/verify.sh -{}-lean} performs a clean single-pass build and source audit across all 34 modules under \tagname{XY/} plus \tagname{Solution.lean}, checks byte-for-byte agreement of the model definitions between \tagname{Challenge.lean} and \tagname{XY/Model.lean}, queries the transitive axiom dependencies of the twelve solution theorems in \tagname{Axioms.lean} and of twelve independently elaborated restatements (confirming that all \(24\) reports list only \tagname{propext}, \tagname{Classical.choice}, and \tagname{Quot.sound}), and compares the independent \tagname{Challenge} and \tagname{Solution} environments via \tagname{scripts/Interface.lean}.
In addition, running \tagname{./scripts/verify.sh} in an isolated network-disabled Linux environment (\tagname{scripts/docker.sh}) executes \tagname{lake comparator -{}-paranoid} across all twelve targets in \tagname{comparator.json}, exporting the compiled proof environment and rechecking it across six proof-checker runs: the Lean~4 default kernel, the Lean~4 paranoid kernel, \tagname{lean4lean} (\(57\,246\) declarations), \tagname{nanoda}, \tagname{con-leche}, and \tagname{con-ron} (the latter two checking \(57\,245\) declarations alongside their internal model of the \tagname{Lean.Syntax} inductive block; see \tagname{docs/Verification.md} and \tagname{docs/verified.txt}).
Table~\ref{tab:lean} summarizes all twelve verified public theorems.

\begin{table}[!htbp]
\centering
\caption{The 12 public specification theorems stated in \tagname{Challenge.lean} and proved in \tagname{Solution.lean} (Lean~4.36.0). Every solution theorem depends solely on \tagname{propext}, \tagname{Classical.choice}, and \tagname{Quot.sound}.}\label{tab:lean}
\footnotesize
\renewcommand{\arraystretch}{1.06}
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.22\linewidth}>{\raggedright\arraybackslash}p{.74\linewidth}@{}}
\toprule
Public theorem (\tagname{XY.*}) & Formalized statement and paper cross-reference \\
\midrule
\tagname{nonvacuity} & Existence of finite-torus ground vectors for all \(L\in\bbN\) and bulk ground-state accumulation points for all \(t,\mu\in\bbR\) (Thm.~\ref{thm:eos}(1), Sec.~\ref{sec:thermo-prelim}) \\
\tagname{thermodynamic} & Convergence \(P_L(t,\mu)\to P(t,\mu)\), existence of \(\omega\in\MM(t,\mu)\), and \(e_{t,\mu}(\omega)=-P(t,\mu)\) for all \(t,\mu\in\bbR\) (Thm.~\ref{thm:eos}(1), Sec.~\ref{sec:thermo-prelim}) \\
\tagname{periodic} & Every bulk periodic ground-state limit minimizes the energy density (\(\BB(t,\mu)\subseteq\MM(t,\mu)\)) for \(t>0,\ \mu\in\bbR\) (Thm.~\ref{thm:eos}(1), Lem.~\ref{lem:box-sym}) \\
\tagname{interior} & Strict positivity \(0<\rho<1\) and \(r=\min(\rho,1-\rho)>0\) for every finite-box ground vector and every \(\omega\in\MM(t,\mu)\) when \(t>0,\ \mu\in\mathcal I_t\) (Thm.~\ref{thm:eos}(2), Lem.~\ref{lem:interior-gibbs}) \\
\tagname{neutral} & Agreement of all \(\omega,\eta\in\MM(t,\mu)\) on charge-neutral words (\(q(w)=0\)) and uniform convergence over finite-box ground vectors for \(t>0,\ \mu\in\mathcal I_t\) (Thm.~\ref{thm:eos}(2), Sec.~\ref{sec:parity-agree}) \\
\tagname{cooling} & Unique \(U(1)\)-symmetric minimizer \(\omega_{\mathrm{sym}}\), joint Gibbs convergence \((\beta,L)\to(\infty,\infty)\), and iterated cooling \(\beta\to\infty\) then \(L\to\infty\) for \(t>0,\ \mu\in\mathcal I_t\) (Thm.~\ref{thm:eos}(2), Sec.~\ref{sec:parity-agree}) \\
\tagname{equation\_of\_state} & Global \(C^1(\bbR)\) regularity of \(P(t,\cdot)\), \(\partial_\mu P(t,\mu)=\rho(\omega)\), continuity of \(\bar\rho_t\), and strict increasing bijection \(\bar\rho_t\colon\mathcal I_t\to(0,1)\) for \(t>0\) (Thm.~\ref{thm:eos}(3), Sec.~\ref{sec:eos-phases}) \\
\tagname{phases} & \(U(1)\)-equivariant bijection \(\eta\mapsto\eta(b_0)\) from extreme minimizers \(\EE(t,\mu)\) onto \(\{|z|=\sqrt{\rho_0(\omega)}\}\) for \(t>0,\ \mu\in\mathcal I_t\) (Thm.~\ref{thm:bec}(2), Sec.~\ref{sec:eos-phases}) \\
\tagname{bec\_window} & Large-volume strict finite-box window bound \(0<r_L(\psi)/5000<W_{F,L}(\psi)\) uniformly over ground vectors for fixed nonempty finite \(F\subset\bbZ^2\) when \(t>0,\ \mu\in\mathcal I_t\) (Prop.~\ref{prop:window}(2), Thm.~\ref{thm:bec}(1)) \\
\tagname{bec\_bulk} & Pointwise spatial convergence \(C_\omega(0,x)\to\rho_0(\omega)\) and \(0<r(\omega)/5000<\rho_0(\omega)\le W_F(\omega)\) across \(t>0,\ \mu\in\mathcal I_t\) (Thm.~\ref{thm:bec}(1), Secs.~\ref{sec:odlro-decay},~\ref{sec:two-regimes}) \\
\tagname{optical\_drude} & Reality and isotropy \(C_\omega(0,e_\alpha)=G(\omega)\in(0,r(\omega)]\), unique existence of~\eqref{eq:optical-order}, and \(2tr/5000^2<2t\rho_0^2/G\le D_x=D_y\le 2tG\) for \(t>0,\ \mu\in\mathcal I_t,\ \omega\in\MM(t,\mu)\) (Thm.~\ref{thm:opt}(1), Sec.~\ref{sec:drude-proof}) \\
\tagname{saturation} & Edge limits \(\bar\rho_t(\mu)\to 0,1\) and unit normalized optical Drude weight \(f_\alpha(t,\mu)\to1\) as \(\mu\downarrow-4t\) and \(\mu\uparrow4t\) for \(t>0\) (Thm.~\ref{thm:opt}(2), Sec.~\ref{sec:sat}) \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Standalone repository and prior literature}

The standalone Lean~4.36.0 formalization accompanying this paper contains the toolchain and manifest files (\tagname{lean-toolchain}, \tagname{lakefile.toml}, \tagname{lake-manifest.json}), the independent specification \tagname{Challenge.lean}, the solution entry point \tagname{Solution.lean}, the axiom manifest \tagname{Axioms.lean}, the comparator configuration \tagname{comparator.json}, the metadata file \tagname{formalization.yaml}, all 34 internal proof modules under \tagname{XY/}, and the verification scripts under \tagname{scripts/}, building directly from \tagname{Mathlib}~v4.36.0 with zero external data archives.
The formalization repository is publicly available at \url{https://github.com/takkyu2/square-xy-bec-lean}, permanently archived on Zenodo at \url{https://doi.org/10.5281/zenodo.25408318}, and registered in the Palomar Registry as \tagname{PALOMAR-2026-12-19-000307} (\url{https://palomar-registry.org/entry?id=PALOMAR-2026-12-19-000307&version=1}).
The prior literature~\cite{mm,po,yang,mw,hohenberg,kt,dls,rp,kls-xy,alssy,ly,bernardet,coletta,kohn,swz-prl,swz} is cited for physical context and numerical comparison; beyond general mathematical theorems in \tagname{Mathlib} (such as compactness and the Krein--Milman theorem), no model-specific theorem or numerical estimate from the cited works is assumed in our proofs.

\end{document}